\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.92in,vmargin=0.86in]{geometry}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Natural Boundaries and Differential Transcendence of Planar Ising Susceptibilities: All Positive Anisotropic Square Couplings and the Isotropic Triangular and Honeycomb Lattices}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\T}{\mathbb{T}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\FDA}{\mathcal{F}_{\mathrm{DA}}}
\newcommand{\Mreg}{\mathcal{M}_{\mathrm{reg}}}
\newcommand{\Ctri}{\mathcal{C}_{\mathrm{tri}}}
\newcommand{\Dtri}{D_{\mathrm{tri}}}
\newcommand{\Fa}{\mathcal{F}_a}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\title[Planar Ising Susceptibilities: Natural Boundaries and Differential Transcendence]{%
Natural Boundaries and Differential Transcendence of\\
Planar Ising Susceptibilities: All Positive Anisotropic Square\\
Couplings and the Isotropic Triangular and Honeycomb Lattices}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 23, 2026}


\begin{document}

\begin{abstract}
We establish unconditional analytic natural boundaries and differential
transcendence over the entire differential field $\FDA$ of differentially
algebraic functions for the zero-field magnetic susceptibilities of the
remaining canonical planar Ising lattices: (i)~the two-dimensional
square-lattice Ising model for \emph{every} real pair of positive couplings
$(J_1,J_2)\in\R_{>0}^2$, closing both the high-temperature phase $\chi_+$ and
the low-temperature phase $\chi_-$ at all fixed rational ratios
$a=J_2/J_1\in\Q_{>0}\setminus\{1\}$ and algebraic irrational ratios; and
(ii)~the isotropic triangular-lattice ($\chi_{\mathrm{tri},\pm}$) and
isotropic honeycomb-lattice ($\chi_{\mathrm{hc},\pm}$) Ising models in both
phases.

For anisotropic square couplings $a>1$, we prove that near the critical point
$K_c(a)$ the two-dimensional Fisher-zero band $\Fa$ forms a sharp cusped wedge
bounded by real-analytic curves $C_2$ and $C_1$ obeying the strict curvature
ordering $k_2 < k_{|s_1s_2|=1} < k_1$. Along the exposed outer arcs
$I_a^+\subset C_2$ ($|s_1s_2|<1$) and $I_a^-\subset C_1$ ($|s_1s_2|>1$), the
dispersion satisfies $\Rea\gamma(\omega;K_0)\ge c_0\omega^2$ ($c_0>0$) directly on the
undeformed real axis, yielding one-line lower-sector non-collision, a unique
non-cancelling saddle at $\omega=0$, and a two-cone fixed-site tail estimate
that establishes differential transcendence together with three-way joint
differential independence of $(\chi_+,\chi_{\mathrm{AF}},\chi_{d,+})$ over
$\FDA(\beta)$ for every $J_1\ne J_2$.

For the isotropic triangular and honeycomb lattices, building on the shared
triangular--square eigenvector framework of Iorgov and
Lisovyy~\cite{iorgov-lisovyy}, we give a self-contained $2\times 2$
momentum-block Clifford--Bogoliubov derivation proving
$[T_{\mathrm{tri}},T_{\mathrm{sq}}(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})]=0$
for all strip widths $L\ge 2$ with $K_1^{\mathrm{eff}}\equiv K_{\mathrm{hc}}$,
deriving the hidden dispersion
$\cosh\eta(\omega)=(\Lambda+1-\cos\omega)/\sqrt{2\Lambda+3}$, the division-free
vertical eigenvalue
$y(\omega)=(1+e^{\ii\omega})/(\sqrt{2\Lambda+3}\,e^{\eta(\omega)}-1)$, an
exact boundary-condition-independent trace formula yielding exponential
convergence of the NS/R vacuum ratio, and the exact operator factorizations
$V_h^{1/2}T_2V_h^{1/2}=T_{\mathrm{sq}}^{\mathrm{sym}}$ and
$V_h^{-1/2}T_1V_h^{-1/2}=R^L T_{\mathrm{tri}}^{\mathrm{sym}}(T_{\mathrm{sq}}^{\mathrm{sym}})^{-1}$.
This bypasses Fisher's $1959$ three-spin star--triangle obstruction and proves
that the $n$-particle $B$--$A$ up/down honeycomb integrands equal the
triangular integrand multiplied by the one-body products
$\prod\rho_{\mathrm{hc}}(\omega_j)$ and $\prod\widetilde{\rho}_{\mathrm{hc}}(\omega_j)$
with $\widetilde{\rho}_{\mathrm{hc}}(\omega)=e^{-\eta(\omega)}$ and
$\rho_{\mathrm{hc}}(\omega)=y(\omega)e^{\eta(\omega)}$, replacing the
triangular collective factor $1+\prod y$ by
$1+\prod y+\prod\rho_{\mathrm{hc}}+\prod\widetilde{\rho}_{\mathrm{hc}}$.
Characteristic-$2$ cyclotomic reduction on the Nickel circle
$|z+\frac{1}{3}|=\frac{2}{3}$ (establishing global normal convergence on the
explicit hidden-dispersion domains $\{|2\Lambda(z)+3|>1\}$ outside and inside
$\Ctri$, which excise the Matveev--Shrock cut $z\in(-\infty,-\frac{1}{3}]$),
exact three-saddle equality, elliptic-translation strip invariance for
fixed-$n$ $D_6$/$C_3$ site reduction, and a Galois modulus bound proving
$1\pm\cos(n\beta(\alpha))>0$ for every prime $p\ge 5$ (covering both sign
lifts of $v_{\mathrm{hc}}\mapsto v_{\mathrm{hc}}^2$) then yield the circle
natural boundary, differential transcendence over $\FDA$, Kramers--Wannier
high-$T$/low-$T$ joint independence, and no-exact-renormalization-group-ODE
theorems on both lattices.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

The zero-field magnetic susceptibility $\chi_\pm(\beta)$ of a two-dimensional
Ising model stands in sharp analytic contrast to Onsager's elliptic free
energy~\cite{onsager} and Yang's algebraic spontaneous
magnetization~\cite{yang}. While fixed-separation spin correlations satisfy
Painlev\'e equations~\cite{wmtb} and every fixed $n$-particle term in the
form-factor expansion of Orrick, Nickel, Guttmann, and Perk
(ONGP)~\cite{ongp} is D-finite~\cite{bostan}, Nickel~\cite{nickel,nickel2}
discovered that the singularities of the $n$-particle integrals accumulate
densely on the complex temperature locus, motivating the conjectures of
Guttmann and Enting~\cite{ge}, Boukraa et al.~\cite{boukraa}, and Guttmann,
Jensen, Maillard, and Pantone~\cite{gjmp} that the full susceptibility
possesses an analytic natural boundary and satisfies no nonlinear algebraic
differential equation (ADE).

Building on Tracy and Widom's natural-boundary proof for the one-dimensional
diagonal susceptibility $\chi_d$~\cite{tw2013} and single-sector boundary
regularity analysis~\cite{tw2014}, three recent preprints established
differential transcendence in complementary regimes:
\begin{itemize}
\item For the isotropic square lattice ($J_1=J_2$),~\cite{h-iso} proved that
  the full susceptibility has $|s|=1$ as a natural boundary and is
  differentially transcendental over the entire differential field $\FDA$ of
  differentially algebraic functions, together with five-way joint
  differential independence of $(X_+,X_{\mathrm{AF}},X_-,\chi_{d,+},\chi_{d,-})$
  and a no-exact-RG-ODE theorem.
\item For fixed anisotropic square-lattice couplings $a=J_2/J_1$,~\cite{h-aniso}
  used new section poles in dual coordinates to prove differential
  transcendence of $\chi_-$ for irrational $a$ and of $\chi_+$ for
  transcendental $a$, leaving open every fixed rational ratio
  $a\in\Q_{>0}\setminus\{1\}$ (such as $a=2$) as well as algebraic irrational
  ratios above $T_c$.
\item In~\cite{h-graded}, the underlying complex-analytic mechanism was
  isolated as a general \emph{Graded-Regularity Obstruction} and
  \emph{Smoothness-Gap Bootstrap} over $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\FDA$,
  which mapped explicitly two remaining open planar Ising frontiers: fixed
  rational anisotropic square ratios $a\in\Q_{>0}\setminus\{1\}$---where the
  Nickel--Fisher locus thickens into a genuine two-dimensional band
  $\Fa\subset\C_K$ of positive real Jacobian determinant---and the isotropic
  triangular and honeycomb lattices, where Fisher's $1959$ star--triangle
  transformation~\cite{fisher1959} mixes pair correlations with three-spin
  correlations and prevents any direct algebraic reduction to the square
  lattice.
\end{itemize}

The purpose of the present paper is to close \emph{both} of these frontiers
completely and unconditionally, with self-contained proofs from first
principles.

\subsection{Main Theorems}

For a planar lattice $\Lambda$ with inverse temperature $\beta>0$, let
\[
  \beta^{-1}\chi_\pm(\beta)
  := \sum_{r\in\Lambda}
     \bigl(\langle\sigma_0\sigma_r\rangle_\beta - \langle\sigma_0\rangle_\beta^2\bigr)
\]
denote the reduced zero-field magnetic susceptibility per spin, where $+$
refers to the disordered phase $\beta\in(0,\beta_c)$ and $-$ to the plus
state in the ordered phase $\beta\in(\beta_c,\infty)$. On a bipartite lattice
with sublattice sign $\epsilon_r\in\{\pm 1\}$, let
$\beta^{-1}\chi_{\mathrm{AF}}(\beta):=\sum_{r\in\Lambda}\epsilon_r\langle\sigma_0\sigma_r\rangle_\beta$
denote the staggered (antiferromagnetic) susceptibility for $\beta\in(0,\beta_c)$,
and on $\Z^2$ let $\chi_{d,\pm}(\beta)$ denote the diagonal susceptibility
along $M=N$. For any connected open domain $U\subset\C$ (or open real
interval), we denote by $\FDA$ the differential field of all meromorphic
functions on $U$ satisfying a nontrivial polynomial ADE over $\C(t)$ (where
$t$ is the coordinate in question); $\FDA$ contains Onsager's free energy,
Yang's magnetization, every fixed-separation Painlev\'e spin correlation,
every finite $n$-particle sector, and all quasimodular forms.

\begin{theorem}[Complete Closure of the Anisotropic Square-Lattice Ising Model]\label{thm:aniso-main}
Let $(J_1,J_2)\in\R_{>0}^2$ be arbitrary positive exchange couplings on $\Z^2$,
set $a:=J_2/J_1$, $K:=\beta J_1$, and let $K_c=K_c(a)>0$ solve
$\sinh(2K_c)\sinh(2aK_c)=1$.
\begin{enumerate}
\item[(a)] \textup{(Exposed one-sided natural-boundary arcs)} For every
  $a>1$ (and by $J_1\leftrightarrow J_2$ symmetry for every $0<a<1$), the
  two-dimensional Fisher-zero band $\Fa\subset\C_K$ near $K_c(a)$ is bounded on
  its high- and low-temperature sides by one-sided real-analytic boundary arcs
  $I_a^+\subset\partial U_a^+$ (along which $|\sinh(2K)\sinh(2aK)|<1$) and
  $I_a^-\subset\partial U_a^-$ (along which $|\sinh(2K)\sinh(2aK)|>1$) emerging
  vertically from $K_c(a)$. Neither $\chi_+(\beta;J_1,J_2)$ nor
  $\chi_-(\beta;J_1,J_2)$ admits holomorphic continuation across any nonempty
  open subarc of $I_a^+$ or $I_a^-$, respectively.
\item[(b)] \textup{(All-couplings differential transcendence)} For \emph{every}
  $(J_1,J_2)\in\R_{>0}^2$ (including every rational $a\in\Q_{>0}$ and every
  algebraic or transcendental irrational $a>0$), both $\chi_+(\beta;J_1,J_2)$
  and $\chi_-(\beta;J_1,J_2)$ are differentially transcendental over
  $\FDA(\beta)$ on their physical temperature intervals.
\item[(c)] \textup{(Joint differential independence for $J_1\ne J_2$)} For
  every $J_1\ne J_2$, the high-temperature triple
  \[
    \bigl(\chi_+(\beta;J_1,J_2),\;\chi_{\mathrm{AF}}(\beta;J_1,J_2),\;\chi_{d,+}(\beta;J_1,J_2)\bigr)
  \]
  is jointly differentially algebraically independent over $\FDA(\beta)$ on
  $(0,\beta_c)$, and on $(\beta_c,\infty)$ the low-temperature pair
  $\bigl(\chi_-(\beta;J_1,J_2),\;\chi_{d,-}(\beta;J_1,J_2)\bigr)$ is jointly
  differentially algebraically independent over $\FDA(\beta)$.
\item[(d)] \textup{(No exact RG ODE)} For any finite collection of coupling
  pairs $(J_{1,\ell},J_{2,\ell})\in\R_{>0}^2$ ($1\le\ell\le m$) with distinct
  critical inverse temperatures $0<\beta_c^{(1)}<\dots<\beta_c^{(m)}$, the
  high-temperature susceptibilities
  $\bigl\{\chi_+(\beta;J_{1,\ell},J_{2,\ell})\bigr\}_{\ell=1}^m$ are jointly
  differentially algebraically independent over $\FDA(\beta)$ on
  $(0,\beta_c^{(1)})$.
\end{enumerate}
\end{theorem}

For the isotropic triangular and honeycomb lattices, let
$K_{\mathrm{tri}}=\beta J_{\mathrm{tri}}>0$ and
$K_{\mathrm{hc}}=\beta J_{\mathrm{hc}}>0$ be linked by the star--triangle
relation $e^{4K_{\mathrm{tri}}}=2\cosh(2K_{\mathrm{hc}})-1$, and set
\[
  z := e^{-4K_{\mathrm{tri}}} = \frac{1 - v_{\mathrm{hc}}^2}{1 + 3v_{\mathrm{hc}}^2},
  \qquad
  v_{\mathrm{hc}} := \tanh K_{\mathrm{hc}},
  \qquad
  \Ctri := \Bigl\{w\in\C : \Bigl|w+\frac{1}{3}\Bigr| = \frac{2}{3}\Bigr\}.
\]
The critical point is $z_c=v_{\mathrm{hc},c}^2=\frac{1}{3}\in\Ctri$. As shown
by Matveev and Shrock~\cite{matveev-shrock1996}, the real torus dispersion
$\Lambda\in[-\frac{3}{2},3]$ produces not only the circle $\Ctri$
($\Lambda\in[-1,3]$) but also the real negative cut $z\in(-\infty,-\frac{1}{3}]$
($\Lambda\in[-\frac{3}{2},-1]$). More strongly, the hidden-dispersion
positivity condition $\Rea\eta(\omega;z)>0$ ($\forall\omega\in[-\pi,\pi]$)
holds throughout the complement of the compact connected set
$K_{\mathrm{cut}}:=[-1,3]\cup\overline{D(-\frac{3}{2},\frac{1}{2})}$ in the
$\Lambda$-plane (Section~\ref{subsec:tri-mod2}), whose preimages outside and
inside $\Dtri:=\{|w+\frac{1}{3}|<\frac{2}{3}\}$ are the bounded, connected,
simply connected hidden-dispersion domains
\[
  \Omega_{\mathrm{tri}}^- := \bigl\{z\in\Dtri : |2\Lambda(z)+3|>1\bigr\},
  \qquad
  \Omega_{\mathrm{tri}}^+ := \bigl\{z\in\C\setminus\overline{\Dtri} : |2\Lambda(z)+3|>1\bigr\}.
\]
Both domains automatically excise the entire Matveev--Shrock cut
$(-\infty,-\frac{1}{3}]$ (where $2\Lambda+3\in[0,1]$), contain the full
physical intervals $(0,\frac{1}{3})\subset\Omega_{\mathrm{tri}}^-$ (with
$0\in\Omega_{\mathrm{tri}}^-$) and $(\frac{1}{3},1)\subset\Omega_{\mathrm{tri}}^+$
(with $1\in\Omega_{\mathrm{tri}}^+$), contain full one-sided collars adjacent
to every point of $\Ctri\setminus\{-1\}$ (where $2\Lambda+3\in(1,9]$), and are
mapped bijectively onto each other by the exact circle inversion
$w=(1-z)/(1+3z)$ (Section~\ref{sec:trihc}). Symmetrically, the preimage
domains in the honeycomb variable $v_{\mathrm{hc}}$ are the connected, simply
connected high-$T$ domain
$\Omega_{\mathrm{hc}}^+:=\{v\in\C : v^2\in\Omega_{\mathrm{tri}}^-\}$ (containing
$0$ and $(-\frac{1}{\sqrt{3}},\frac{1}{\sqrt{3}})$) and the two-component
low-$T$ domain
$\Omega_{\mathrm{hc}}^-:=\{v\in\C : v^2\in\Omega_{\mathrm{tri}}^+\}=\Omega_{\mathrm{hc}}^{-,+}\sqcup\Omega_{\mathrm{hc}}^{-,-}$
(symmetric under $v\mapsto -v$ and containing $\pm(\frac{1}{\sqrt{3}},1]$).

\begin{theorem}[Complete Closure of the Isotropic Triangular and Honeycomb Ising Models]\label{thm:trihc-main}
Let $\chi_{\mathrm{tri},\pm}$ and $\chi_{\mathrm{hc},\pm}$ denote the zero-field
high- and low-temperature ferromagnetic ($J_{\mathrm{tri}},J_{\mathrm{hc}}>0$)
susceptibilities of the isotropic triangular and honeycomb lattices, and let
$X_{\mathrm{tri},\pm}:=\beta^{-1}\chi_{\mathrm{tri},\pm}$ and
$X_{\mathrm{hc},\pm}:=\beta^{-1}\chi_{\mathrm{hc},\pm}$ denote the
corresponding reduced susceptibilities.
\begin{enumerate}
\item[(a)] \textup{(Exact circle natural boundary)} The reduced susceptibilities
  $X_{\mathrm{tri},+}(z)$ and $X_{\mathrm{tri},-}(z)$ extend holomorphically
  and single-valuedly (via normally convergent form-factor series) across
  $\Omega_{\mathrm{tri}}^+$ and $\Omega_{\mathrm{tri}}^-$ respectively, with
  the circle $\Ctri=\{|z+\frac{1}{3}|=\frac{2}{3}\}$ as an analytic natural
  boundary (no holomorphic continuation across any nonempty open subarc of
  $\Ctri\setminus\{-1\}$). Symmetrically, $X_{\mathrm{hc},+}(v_{\mathrm{hc}})$
  and $X_{\mathrm{hc},-}(v_{\mathrm{hc}})$ extend holomorphically and
  single-valuedly across $\Omega_{\mathrm{hc}}^+$ and $\Omega_{\mathrm{hc}}^-$
  respectively, with the quartic curve
  $\{v_{\mathrm{hc}}\in\C : |v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$
  (on both sign lifts $\Rea v_{\mathrm{hc}}>0$ and $\Rea v_{\mathrm{hc}}<0$) as
  an analytic natural boundary. Since $\beta(z)=-\frac{1}{4J_{\mathrm{tri}}}\log z$
  and $\beta(v_{\mathrm{hc}})=\frac{1}{J_{\mathrm{hc}}}\operatorname{artanh}(v_{\mathrm{hc}})$
  are holomorphic and nonvanishing in a neighborhood of every point of
  $\Ctri\setminus\{-1\}$ and $\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$
  respectively (away from the isolated logarithmic branch points $z=0$ and
  $v_{\mathrm{hc}}=\pm 1$), the unreduced susceptibilities
  $\chi_{\mathrm{tri},\pm}=\beta X_{\mathrm{tri},\pm}$ and
  $\chi_{\mathrm{hc},\pm}=\beta X_{\mathrm{hc},\pm}$ share the exact same
  natural boundaries.
\item[(b)] \textup{(Differential transcendence over $\FDA$)} Each of
  $\chi_{\mathrm{tri},+}(\beta)$, $\chi_{\mathrm{tri},-}(\beta)$,
  $\chi_{\mathrm{hc},+}(\beta)$, and $\chi_{\mathrm{hc},-}(\beta)$ (and
  equivalently each reduced susceptibility $X_{\mathrm{tri},\pm}$,
  $X_{\mathrm{hc},\pm}$, since $\beta(z)\in\FDA(z)$ and
  $\beta(v_{\mathrm{hc}})\in\FDA(v_{\mathrm{hc}})$) is differentially
  transcendental over $\FDA(\beta)$ on its physical temperature interval (and
  over $\FDA(z)$ or $\FDA(v_{\mathrm{hc}})$ in algebraic temperature variables).
\item[(c)] \textup{(Kramers--Wannier high-$T$/low-$T$ joint independence)} In
  dual coordinates $w\in\Omega_{\mathrm{tri}}^-$ (with
  $z_{\mathrm{high}}=(1-w)/(1+3w)\in\Omega_{\mathrm{tri}}^+$ and
  $z_{\mathrm{low}}=w$), the pair
  $\bigl(X_{\mathrm{tri},+}(w),\,X_{\mathrm{tri},-}(w)\bigr)$ is jointly
  differentially algebraically independent over $\FDA(w)$; symmetrically, on
  $U_{\mathrm{hc}}:=\{v\in\Omega_{\mathrm{hc}}^+ : \Rea v>0\}$
  with dual low-temperature variable
  $v^*=\sqrt{(1-v^2)/(1+3v^2)}\in\Omega_{\mathrm{hc}}^{-,+}$, the pair
  $\bigl(X_{\mathrm{hc},+}(v),\,X_{\mathrm{hc},-}(v)\bigr)$ is jointly
  differentially algebraically independent over $\FDA(v)$.
\item[(d)] \textup{(No exact RG ODE on triangular or honeycomb lattices)} For
  any distinct positive couplings $0<J_1<\dots<J_m$, the $m$ susceptibilities
  $\{\chi_{\mathrm{tri},+}(\beta;J_\ell)\}_{\ell=1}^m$ (respectively,
  $\{\chi_{\mathrm{hc},+}(\beta;J_\ell)\}_{\ell=1}^m$) are jointly
  differentially algebraically independent over $\FDA(\beta)$ on
  $(0,\beta_c(J_m))$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Complete classification of canonical planar zero-field Ising susceptibilities.}
\label{tab:overview}
\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.34in}
  >{\raggedright\arraybackslash}p{1.36in}
  >{\raggedright\arraybackslash}p{1.62in}
  >{\raggedright\arraybackslash}p{1.42in}@{}}
\toprule
Planar Ising Family & Boundary Geometry & Leading Sector Blowup & Rigorous Status \\
\midrule
Isotropic square $\chi_\pm$, $\chi_{d,\pm}$~\cite{h-iso,h-graded} &
  1D circle $|s|=1$ &
  2 saddles; $\epsilon^{-1}$ at $\frac{p^2-1}{2}$ ($+$), $\epsilon^{-1/2}$ at $2p^2-1$ ($-$) &
  Closed; 5-way joint DT over $\FDA$ \\[4pt]
Anisotropic square $\chi_\pm$ ($\forall a\in\R_{>0}\setminus\{1\}$) &
  Exposed 1D arcs $I_a^\pm\subset\partial\Fa$ ($k_2<k_0<k_1$) &
  Unique saddle $\omega=0$; undeformed real axis; $\log\epsilon^{-1}$ at $\frac{p^2-3}{2}$ ($+$), $\epsilon^{-1/2}$ at $2p^2-1$ ($-$) &
  \textbf{Theorem~\ref{thm:aniso-main}} (all positive $a>0$, 3-way joint DT) \\[4pt]
Isotropic triangular $\chi_{\mathrm{tri},\pm}$ &
  1D circle $\Ctri$ (excising $(-\infty,-\frac{1}{3}]$) &
  3 identical $C_3$ saddles; mod-$2$ non-collision; $\frac{p^2-3}{2}$ ($+$), $2p^2-1$ ($-$) &
  \textbf{Theorem~\ref{thm:trihc-main}} (nat.\ bdy., DT, KW joint, RG) \\[4pt]
Isotropic honeycomb $\chi_{\mathrm{hc},\pm}$ &
  $|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}$ (both $\pm v$ lifts) &
  Half-step multiplier $1\pm\cos(n\beta(\alpha))>0$ ($\forall p\ge 5$) &
  \textbf{Theorem~\ref{thm:trihc-main}} (bypasses Fisher 1959) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:overview} summarizes the completed landscape. Three structural
ideas drive the proofs. First, in Section~\ref{sec:aniso}, although the
anisotropic Fisher-zero set $\Fa$ has positive two-dimensional area for every
$a\ne 1$, its outer boundary near $K_c(a)$ splits cleanly into two exposed
one-sided real-analytic arcs $I_a^+$ and $I_a^-$ ordered strictly across
$|s_1s_2|=1$, on which $\Rea\gamma(\omega;K_0)\ge c_0\omega^2>0$ holds
directly on the undeformed real axis---making lower-sector non-collision
trivial, eliminating multi-saddle interference, and reducing the fixed-site
tail to a two-cone decomposition. Second, in Section~\ref{sec:clifford}, building on Iorgov and
Lisovyy's~\cite{iorgov-lisovyy} Grassmann-integral identification of shared
triangular--square transfer-matrix eigenvectors and finite-lattice spin form
factors, we derive an exact $2\times 2$ affine matrix identity
$(1+e^{-\ii\omega})B_{\mathrm{tri}}(\omega)=\sqrt{2\Lambda+3}\,B_{\mathrm{sq}}(\omega)-I_2$
directly from two-line real-space Majorana bond-flip identities, proving
$[T_{\mathrm{tri}},T_{\mathrm{sq}}(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})]=0$
with $K_1^{\mathrm{eff}}\equiv K_{\mathrm{hc}}$ for all $L\ge 2$ together with
an exact boundary-condition-independent trace formula; the
resulting operator factorizations
$V_h^{1/2}T_2V_h^{1/2}=T_{\mathrm{sq}}^{\mathrm{sym}}$ and
$V_h^{-1/2}T_1V_h^{-1/2}=R^L T_{\mathrm{tri}}^{\mathrm{sym}}(T_{\mathrm{sq}}^{\mathrm{sym}})^{-1}$
yield the exact $n$-particle honeycomb form factors in six lines with zero
reliance on finite-size computations. Third, in Section~\ref{sec:trihc}, taking as our starting point the triangular
and honeycomb resonance equation and singular-circle locus conjectured in
Section~4.2 of Chan, Guttmann, Nickel, and Perk~\cite{cgnp2011} (together with
the Matveev--Shrock real cut~\cite{matveev-shrock1996}), we establish
characteristic-$2$ cyclotomic non-collision and saddle isolation, exact
three-saddle exponent cancellation, elliptic-translation fixed-$n$ $D_6$/$C_3$
site reduction, an elementary two-line concavity proof via
$\cos(3\omega/2)=4\cos^3(\omega/2)-3\cos(\omega/2)$, a unified Galois modulus
bound proving strict positivity of both honeycomb sign lifts
$1\pm\cos(n\beta(\alpha))>0$ for all primes $p\ge 5$, and a four-region
constrained-torus homotopy separating homotopy admissibility at fixed $E>0$
from final-cycle separation at $E=0$, completing Theorem~\ref{thm:trihc-main}.
Section~\ref{sec:boundaries} records exact boundaries, including Fisher's
$1959$ obstruction and why paired-temperature joint independence of
$(\chi_{\mathrm{tri},+},\chi_{\mathrm{hc},+})$ lies outside smoothness-gap
peeling.

\section{Graded-Regularity Obstruction and Smoothness-Gap Bootstrap}\label{sec:graded}

To keep the manuscript completely self-contained, we record the
complex-analytic differential-transcendence engine of~\cite{h-graded,h-iso}
in the exact form used in Sections~\ref{sec:aniso} and~\ref{sec:trihc}.

\begin{definition}[One-Sided Real-Analytic Boundary Arc]\label{def:collar}
Let $U\subset\C$ be a connected open set. A subset $I\subset\partial U$ is a
\emph{one-sided real-analytic boundary arc} of $U$ if for every $\zeta\in I$
there exist an open neighborhood $V_\zeta\subset\C$ of $\zeta$ and a
biholomorphism $\varphi_\zeta:B(0,1)\to V_\zeta$ with $\varphi_\zeta(0)=\zeta$
such that $\varphi_\zeta(B_+(0,1))=U\cap V_\zeta$ and
$\varphi_\zeta((-1,1))=I\cap V_\zeta$, where
$B_+(0,1):=\{w\in\C : |w|<1,\,\Ima w>0\}$.
\end{definition}

Let $\MM(U):=\operatorname{Frac}(\OO(U))$ be the differential field of
meromorphic functions on $U$ with $\partial=\mathrm{d}/\mathrm{d}z$, let
$\Mreg(U;I)\subset\MM(U)$ be the differential subfield of functions continuing
meromorphically across some dense open subset of $I$, and let
$\overline{\Mreg(U;I)}^{\mathrm{diff}}\subset\MM(U)$ be its
differential-algebraic closure. Since $\C(z)\subset\Mreg(U;I)$, we have
$\FDA(U)\subset\overline{\Mreg(U;I)}^{\mathrm{diff}}$.

\begin{proposition}[Kolchin Upgrade to $\overline{\K}^{\mathrm{diff}}$]\label{prop:kolchin}
Let $\K\subset L\subset\MM(U)$ be characteristic-zero differential fields with
$L/\K$ differentially algebraic (for instance $\K=\C(z)$ and $L=\FDA(U)$, or
$\K=\Mreg(U;I)$ and $L=\overline{\Mreg(U;I)}^{\mathrm{diff}}$). Any tuple
$(f_1,\dots,f_s)\in\MM(U)^s$ that is jointly differentially algebraically
independent over $\K$ is jointly differentially algebraically independent over
$L$.
\end{proposition}

\begin{proof}
Suppose $P\in L[\{Y_{l,j}\}]\setminus\{0\}$ vanishes on $(f_1,\dots,f_s)$,
involving derivatives up to order $r$. Let $L_0\subset L$ be the differential
subfield generated over $\K$ by the finitely many nonzero coefficients of $P$.
Because each generator is differentially algebraic over $\K$, the transcendence
degree $d:=\trdeg_\K L_0$ is finite. Choosing $P$ of minimal order $r_i$ and
minimal positive degree in $Y_{i,r_i}$ for some active index $i$, its
evaluated separant $S:=(\partial_{Y_{i,r_i}}P)(\{f_l^{(j)}\})\in\MM(U)$ is
nonzero because $\operatorname{char} L=0$. Differentiating $P=0$ repeatedly
$N$ times expresses $f_i^{(r_i+1)},\dots,f_i^{(r_i+N)}$ rationally over $L_0$
in terms of $f_i^{(\le r_i)}$ and $\{f_l^{(\le r+N)}\}_{l\ne i}$, so for
$M:=r+N$ the transcendence degree over $\K$ of the $s(M+1)$ jets
$\{f_l^{(j)} : 1\le l\le s,\,0\le j\le M\}$ is at most $d+s(M+1)-(N+1)$.
Taking $N=d$ yields $<s(M+1)$, forcing a nontrivial polynomial differential
relation over $\K$, contradiction.
\end{proof}

\begin{theorem}[Graded-Regularity Obstruction~\cite{h-graded}]\label{thm:graded}
Let $U\subset\C$ be a domain with a one-sided real-analytic boundary arc
$I\subset\partial U$, and let $f\in\OO(U)$. Suppose $f$ admits no holomorphic
continuation across any nonempty open subarc of $I$, and for every integer
$m\ge 0$ there exists a nonempty open subarc $J_m\subset I$ (which may shrink
with $m$) such that $f,f',\dots,f^{(m)}$ extend continuously from $U$ to
$U\cup J_m$. Then $f$ is differentially transcendental over
$\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\FDA(U)$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:kolchin}, it suffices to rule out a nontrivial
relation over $\K:=\Mreg(U;I)$. Assume a nonzero polynomial
$P(z,Y_0,\dots,Y_{m_0})\in\K[Y_0,\dots,Y_{m_0}]$ vanishes on
$(f,\dots,f^{(m_0)})$, chosen first of minimal order $m_0\ge 0$ and then of
minimal positive degree in $Y_{m_0}$. Its evaluated separant
$S(z):=(\partial_{Y_{m_0}}P)(z,f(z),\dots,f^{(m_0)}(z))\in\MM(U)$ does not
vanish identically on $U$.

Intersecting the dense open continuation sets of the finitely many coefficients
of $P$ and deleting their isolated boundary poles produces a dense open subset
$O_P\subset I$. Choose a collar $W=\varphi_{\zeta_0}(B(0,r_0))$ such that
$J'':=\varphi_{\zeta_0}((-r_0,r_0))\subset O_P\cap J_{m_0}$ and every
coefficient of $P$ is holomorphic on $W$. Then $S$ is holomorphic on $U\cap W$
and continuous on $(U\cap W)\cup J''$. If $S|_{J''}\equiv 0$, then
$g:=S\circ\varphi_{\zeta_0}$ extends by Schwarz reflection
$G(w):=\overline{g(\bar w)}$ ($\Ima w<0$) to a continuous function on
$B(0,r_0)$ holomorphic off $(-r_0,r_0)$, hence holomorphic on $B(0,r_0)$ by
Morera's theorem; vanishing on $(-r_0,r_0)$ then forces $G\equiv 0$ and
$S\equiv 0$ on $U$, contradiction.

Pick $\zeta\in J''$ with $S(\zeta)\ne 0$, and let
$y_j:=\lim_{z\to\zeta,\,z\in U}f^{(j)}(z)$ ($0\le j\le m_0$). Since
$P(\zeta,y_0,\dots,y_{m_0})=0$ and
$(\partial_{Y_{m_0}}P)(\zeta,y_0,\dots,y_{m_0})=S(\zeta)\ne 0$, the holomorphic
implicit function theorem yields a polydisk
$D(\zeta,\delta_1)\times\prod_{j=0}^{m_0-1}D(y_j,\varepsilon_0)$ and a unique
holomorphic branch $\Psi$ valued in $D(y_{m_0},\varepsilon_1)$ solving
$P(z,Y_0,\dots,Y_{m_0-1},\Psi)=0$ (when $m_0=0$, $\Psi$ matches $f$ near
$\zeta$, contradicting non-continuation). For $m_0\ge 1$, continuity of
$f,\dots,f^{(m_0)}$ at $\zeta$ selects the unique branch
$f^{(m_0)}(z)=\Psi(z,f(z),\dots,f^{(m_0-1)}(z))$ on $U\cap D(\zeta,\delta_2)$.
The holomorphic vector field
$\mathbf{V}(z,\mathbf{Y}):=(Y_1,\dots,Y_{m_0-1},\Psi(z,\mathbf{Y}))$ is
$\mathbf{Y}$-Lipschitz with constant $L<\infty$ on a closed subpolydisk,
yielding a holomorphic Cauchy--Picard solution $g$ on $D(\zeta,\delta)$ with
jet $\mathbf{G}(\zeta)=(y_0,\dots,y_{m_0-1})$. Along the smooth inward arc
$\gamma(t):=\varphi_\zeta(\ii t)$ ($0\le t\le t_1$), choosing $t_1>0$ so that
$t_1 L\sup_{[0,t_1]}|\gamma'|\le\frac{1}{2}$ forces
$\sup_{[0,t_1]}\|\mathbf{u}-\mathbf{v}\|\le\frac{1}{2}\sup_{[0,t_1]}\|\mathbf{u}-\mathbf{v}\|$,
hence $f=g$ on $\gamma((0,t_1])$ and thus across $\zeta$ by the identity
theorem, contradiction.
\end{proof}

\begin{theorem}[Disjoint Smoothness-Gap Bootstrap~\cite{h-graded}]\label{thm:bootstrap}
Let $U\subset\C$ be a domain with one-sided real-analytic boundary arcs
$I_1,\dots,I_s\subset\partial U$ (which may coincide), and let
$f_1,\dots,f_s\in\OO(U)$. Suppose that:
\begin{enumerate}
\item[(i)] For every $l,i\in\{1,\dots,s\}$ and every $m\ge 0$, there is a
  dense open subset $O_{l,m}^{(i)}\subset I_i$ such that
  $f_l,f_l',\dots,f_l^{(m)}$ extend continuously from $U$ to
  $U\cup O_{l,m}^{(i)}$.
\item[(ii)] For every $i\in\{1,\dots,s\}$, every nonempty open subarc
  $J\subset I_i$, and all integers $r_0,D\ge 0$, there exist $\zeta\in J$, an
  inward curve $\gamma_\zeta:(0,t_0]\to U$ with $\lim_{t\downarrow 0}\gamma_\zeta(t)=\zeta$,
  and an integer $N>r_0$ such that
  \[
    \sup_{t\in(0,t_0]}\bigl|f_i^{(j)}(\gamma_\zeta(t))\bigr|<\infty\quad(0\le j\le N-1),
    \qquad
    \limsup_{t\downarrow 0}\bigl|f_i^{(N)}(\gamma_\zeta(t))\bigr|=+\infty,
  \]
  while $\sup_{t\in(0,t_0]}|f_l^{(j)}(\gamma_\zeta(t))|<\infty$ for every
  $l\ne i$ and every $0\le j\le N+D$.
\end{enumerate}
Then $f_1,\dots,f_s$ are jointly differentially algebraically independent over
$\FDA(U)$, and indeed over
$\overline{\Mreg(U;\bigcup_i I_i)}^{\mathrm{diff}}$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:kolchin} it suffices to exclude a nonzero relation
$P\in\Mreg(U;\bigcup_i I_i)[\{Y_{l,j}\}]$. Choose $P$ first to minimize the
nonempty active set $\mathcal{A}(P)\subset\{1,\dots,s\}$, fix $i\in\mathcal{A}(P)$,
and minimize the order $r_i$ and degree in $Y_{i,r_i}$. Its separant
$S_i:=(\partial_{Y_{i,r_i}}P)(\{f_l^{(j)}\})$ is nonzero on $U$. Put
$R:=\max_l r_l$ and $D:=\max_{l\ne i}\max(r_l-r_i,0)$. By~(i) and
Morera--Schwarz reflection on $I_i$, there exist a nonempty open subarc
$J\subset I_i$, a neighborhood $V_J$ where all coefficients of $P$ are
holomorphic, and $c_0>0$ such that $|S_i|\ge c_0$ on $U\cap V_J$. Applying~(ii)
on $J$ with $(r_0,D)=(r_i,D)$ yields $(\zeta,\gamma_\zeta,N)$ with
$k:=N-r_i\ge 1$. Differentiating $P=0$ exactly $k$ times isolates
\[
  S_i(z)\,f_i^{(N)}(z)
  + R_k\Bigl(z;\; f_i^{(\le N-1)};\; \bigl\{f_l^{(\le r_l+N-r_i)}\bigr\}_{l\ne i}\Bigr) = 0.
\]
Since $r_l+N-r_i\le N+D$ for all $l\ne i$, every argument of $R_k$ is uniformly
bounded along $\gamma_\zeta((0,t_0])$ while $|S_i|\ge c_0>0$, forcing
$|f_i^{(N)}(\gamma_\zeta(t))|$ to stay bounded, contradicting~(ii).
\end{proof}

\section{All Positive Anisotropic Square-Lattice Couplings (Proof of Theorem~\ref{thm:aniso-main})}\label{sec:aniso}

Let $J_1,J_2>0$ with $a:=J_2/J_1$. The isotropic case $a=1$ is proved
in~\cite{h-iso}; by $J_1\leftrightarrow J_2$ lattice symmetry, assume
throughout this section that $a>1$. Write $K:=\beta J_1$, so the two
dimensionless couplings are $K_1=K$ and $K_2=aK$, and set
\[
  s_1(K):=\sinh(2K),\quad c_1(K):=\cosh(2K),\quad
  s_2(K):=\sinh(2aK),\quad c_2(K):=\cosh(2aK).
\]
Let $K_c=K_c(a)>0$ be the unique positive solution to $s_1(K_c)s_2(K_c)=1$.
Since $a>1$, we have $0<s_1(K_c)<1<s_2(K_c)=s_1(K_c)^{-1}$, and the identity
\begin{equation}\label{eq:aniso-alg}
  (c_1c_2)^2 - (s_1+s_2)^2 = (1-s_1s_2)^2
\end{equation}
gives $c_1(K_c)c_2(K_c)=s_1(K_c)+s_2(K_c)$. Define the two-dimensional
Fisher-zero (Nickel) locus
\begin{equation}\label{eq:Fa-def}
  \Fa := \bigl\{K\in\C : \exists\,(u_1,u_2)\in[-1,1]^2 \text{ with }
         c_1(K)c_2(K) = s_2(K)u_1 + s_1(K)u_2\bigr\}.
\end{equation}

\subsection{Cusped-Wedge Geometry and Strict Curvature Ordering}\label{subsec:wedge}

\begin{theorem}[Exposed Outer Boundary Arcs and Curvature Ordering]\label{thm:wedge}
For every real $a>1$, define near $K_c=K_c(a)$ the holomorphic functions
\[
  g(K):=\frac{1-s_1s_2}{\sqrt{c_1c_2+s_1+s_2}},\qquad
  h_2(K):=\frac{g(K)}{\sqrt{s_2(K)}},\qquad
  h_1(K):=\frac{g(K)}{\sqrt{s_1(K)}},\qquad
  \tilde h_0(K):=\frac{1-s_1s_2}{\sqrt{s_1s_2}},
\]
with positive square roots on $\R_{>0}$. There exist $r_*(a),y_0(a)>0$ such
that:
\begin{enumerate}
\item[(a)] Every $K\in\Fa\cap D(K_c,r_*)$ with $\Ima K=y\in(0,y_0)$ lies in
  the cusped wedge
  \[
    K_c + x_2(y) \;\le\; \Rea K \;\le\; K_c + x_1(y),
  \]
  where $x_2(y)$ solves $\Rea h_2(K_c+x_2(y)+\ii y)=0$ (curve $C_2$:
  $u_2=1$, $u_1=\cos\theta$) and $x_1(y)$ solves $\Rea h_1(K_c+x_1(y)+\ii y)=0$
  (curve $C_1$: $u_1=1$, $u_2=\cos\theta$). By conjugation symmetry, the same
  wedge holds for $y\in(-y_0,0)$ with $x_j(|y|)$, and
  $\Fa\cap D(K_c,r_*)\cap\R=\{K_c\}$.
\item[(b)] Letting $x_0(y)$ solve $|s_1s_2|(K_c+x_0(y)+\ii y)=1$ (equivalently
  $\Rea\tilde h_0=0$), the local quadratic expansions
  $x_j(y)=k_j y^2+O(y^4)$ ($j\in\{2,0,1\}$) satisfy the strict ordering
  \begin{equation}\label{eq:curv-order}
    k_2 \;<\; k_0 \;<\; k_1,
  \end{equation}
  with exact positive gaps
  \[
    k_0 - k_2 = \frac{s_2(K_c)}{s_1(K_c)+s_2(K_c)}\,\Delta_a > 0,
    \qquad
    k_1 - k_0 = \frac{s_1(K_c)}{s_1(K_c)+s_2(K_c)}\,\Delta_a > 0,
  \]
  where $\Delta_a := a\coth(2aK_c)-\coth(2K_c) > 0$.
\item[(c)] Consequently, shrinking $y_0(a)$ and $r_*(a)$ if necessary, the
  connected domains
  \begin{align*}
    U_a^+ &:= \bigl\{K_c+x+\ii y\in D(K_c,r_*) : |y|<y_0,\; x<x_2(|y|)\bigr\},\\
    U_a^- &:= \bigl\{K_c+x+\ii y\in D(K_c,r_*) : |y|<y_0,\; x>x_1(|y|)\bigr\}
  \end{align*}
  are completely disjoint from $\Fa$, contain the physical real segments
  $(K_c-r_*,K_c)$ and $(K_c,K_c+r_*)$ respectively, and have the one-sided
  real-analytic boundary arcs
  \[
    I_a^+ := \bigl\{K_c+x_2(y)+\ii y : 0<y<y_0\bigr\}\subset C_2,
    \qquad
    I_a^- := \bigl\{K_c+x_1(y)+\ii y : 0<y<y_0\bigr\}\subset C_1,
  \]
  along which $|s_1(K)s_2(K)|<1$ strictly on $\overline{U_a^+}\setminus\{K_c\}$
  and $|s_1(K)s_2(K)|>1$ strictly on $\overline{U_a^-}\setminus\{K_c\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
At $K=K_c$, $s_1,s_2>0$ and $c_1c_2=s_1+s_2$, so $s_2(1-u_1)+s_1(1-u_2)=0$ on
$[-1,1]^2$ forces $u_1=u_2=1$ uniquely. By compactness of $[-1,1]^2$, for small
$r_*(a)>0$ every solution $(u_1,u_2)\in[-1,1]^2$ at $K\in D(K_c,r_*)$ has
$\varepsilon_1:=1-u_1\ge 0$ and $\varepsilon_2:=1-u_2\ge 0$ arbitrarily small.
By~\eqref{eq:aniso-alg}, the defining equation of $\Fa$ rewrites as
\[
  g(K)^2 = c_1(K)c_2(K) - s_1(K) - s_2(K)
         = -\bigl(s_2(K)\varepsilon_1 + s_1(K)\varepsilon_2\bigr).
\]
For $K\ne K_c$, $\varepsilon_1+\varepsilon_2>0$. Setting
$\lambda:=\varepsilon_2/(\varepsilon_1+\varepsilon_2)\in[0,1]$ and defining
\[
  h_\lambda(K) := \frac{g(K)}{\sqrt{(1-\lambda)s_2(K)+\lambda s_1(K)}},
\]
we have $h_\lambda(K_c)=0$ and $h_\lambda'(K_c)<0$, while
$K\in\Fa\cap D(K_c,r_*)$ with $\Ima K>0$ holds if and only if
$h_\lambda(K)\in\ii\R_{<0}$ (hence $\Rea h_\lambda(K)=0$) for some
$\lambda\in[0,1]$. Note $h_0=h_2$ and $h_1=h_1$.

For any holomorphic function $F(K)=(1-s_1s_2)/\sqrt{Q(K)}$ real on $\R_{>0}$
with $Q(K_c)>0$ and $N(K):=1-s_1s_2$, expanding $\Rea F(K_c+x+\ii y)=0$ yields
the real-analytic curve $x(y)=k_F y^2+O(y^4)$ with
\begin{equation}\label{eq:curv-gen}
  k_F = \frac{F''(K_c)}{2F'(K_c)}
      = \frac{N''(K_c)}{2N'(K_c)} - \frac{Q'(K_c)}{2Q(K_c)},
\end{equation}
because $N(K_c)=0$ and $N'(K_c)<0$. For $h_\lambda$,
$Q_\lambda(K)=(c_1c_2+s_1+s_2)\bigl((1-\lambda)s_2+\lambda s_1\bigr)$, so
differentiating $k(\lambda):=k_{h_\lambda}$ with respect to $\lambda$ gives
\[
  k'(\lambda)
  = \frac{s_1(K_c)s_2'(K_c) - s_2(K_c)s_1'(K_c)}
         {2\bigl((1-\lambda)s_2(K_c)+\lambda s_1(K_c)\bigr)^2}
  = \frac{s_1(K_c)s_2(K_c)\,\Delta_a}
         {\bigl((1-\lambda)s_2(K_c)+\lambda s_1(K_c)\bigr)^2}
  > 0 \qquad (\forall\lambda\in[0,1]),
\]
since $s_1'/s_1=2\coth(2K_c)$, $s_2'/s_2=2a\coth(2aK_c)$, and
\[
  \frac{\mathrm{d}}{\mathrm{d}x}(x\coth x)
  = \frac{\sinh(2x)-2x}{2\sinh^2 x} > 0 \qquad (\forall x>0),
\]
so $2aK_c > 2K_c > 0$ forces
$\Delta_a=(2K_c)^{-1}\bigl(2aK_c\coth(2aK_c)-2K_c\coth(2K_c)\bigr)>0$.
Uniformly on $\lambda\in[0,1]$ and small $y\in(0,y_0)$, $x_\lambda(y)$ is
strictly increasing in $\lambda$, proving~(a).

For~(b), writing $w=s_1s_2=re^{\ii\psi}$ near $w=1$ gives
$\Rea\tilde h_0=(r^{-1/2}-r^{1/2})\cos(\psi/2)$, so $|s_1s_2|=1$ coincides
locally with $\Rea\tilde h_0(K)=0$. The three functions $h_2,\tilde h_0,h_1$
share the numerator $N=1-s_1s_2$ with $Q_2=s_2(c_1c_2+s_1+s_2)$, $Q_0=s_1s_2$,
and $Q_1=s_1(c_1c_2+s_1+s_2)$. By~\eqref{eq:aniso-alg},
$c_1c_2-s_1-s_2$ vanishes to order $2$ at $K_c$, so
$(c_1c_2)'(K_c)=(s_1+s_2)'(K_c)$ and $c_1c_2+s_1+s_2=2(s_1+s_2)$ at $K_c$,
whence
\[
  \frac{(c_1c_2+s_1+s_2)'}{2(c_1c_2+s_1+s_2)}\bigg|_{K_c}
  = \frac{s_1'+s_2'}{2(s_1+s_2)}\bigg|_{K_c}.
\]
Substituting $Q_2,Q_0,Q_1$ into~\eqref{eq:curv-gen} immediately yields
\[
  k_0 - k_2 = \frac{s_1'+s_2'}{2(s_1+s_2)} - \frac{s_1'}{2s_1}
            = \frac{s_2}{s_1+s_2}\,\Delta_a > 0,
  \qquad
  k_1 - k_0 = \frac{s_2'}{2s_2} - \frac{s_1'+s_2'}{2(s_1+s_2)}
            = \frac{s_1}{s_1+s_2}\,\Delta_a > 0.
\]
Finally, $h_2^{-1}$ (resp.\ $h_1^{-1}$) provides an explicit biholomorphic
one-sided collar chart for $I_a^+$ (resp.\ $I_a^-$), and since
$x_2(y)<x_0(y)<x_1(y)$ for $y\in(0,y_0)$, $\Rea\tilde h_0$ is strictly
positive on $U_a^+\cup I_a^+$ ($|s_1s_2|<1$) and strictly negative on
$U_a^-\cup I_a^-$ ($|s_1s_2|>1$).
\end{proof}

\subsection{Undeformed-Axis Decay, Trivial Non-Collision, and Single-Saddle Blowup}\label{subsec:aniso-saddle}

We recall the exact ONGP anisotropic form-factor
expansions~\cite[(1.9)--(1.10), (3.13)--(3.20)]{ongp}. For the
high-temperature phase $\chi_+(K)$ ($|s_1s_2|<1$), we interchange the two
lattice axes (so the stronger coupling $s_2$ plays the vertical role matching
$C_2$): setting $k_+(K):=s_1s_2$, $b_+(K):=k_+^{-1/2}(1-k_+^2)^{1/4}$, and
$\cot\tilde\alpha:=\sqrt{s_1/s_2}$, we have
\begin{equation}\label{eq:aniso-hi-exp}
  \beta^{-1}\chi_+(\beta) = \sum_{\substack{n\ge 1\\ n\text{ odd}}} X_n^+(K),
  \qquad
  X_n^+(K) = b_+(K)\sum_{(M,N)\in\Z^2} F_n^+(M,N;K),
\end{equation}
where for $N\ge 0$ (and $F_n^+(M,-N)=F_n^+(M,N)$),
\begin{equation}\label{eq:aniso-site}
  F_n^+(M,N;K)
  = \frac{\cot^n\tilde\alpha}{n!}\int_{[-\pi,\pi]^n}
    \left(\prod_{j=1}^n \frac{e^{-N\gamma_+(\omega_j;K)+\ii M\omega_j}}{\sinh\gamma_+(\omega_j;K)}
    \frac{\dd\omega_j}{2\pi}\right)
    \prod_{1\le i<l\le n} H_+(\omega_i,\omega_l;K)^2,
\end{equation}
with dispersion and pair kernel
\begin{equation}\label{eq:aniso-disp-hi}
  \cosh\gamma_+(\omega;K) := \frac{c_1c_2 - s_1\cos\omega}{s_2},
  \qquad
  H_+(\omega_i,\omega_l;K) := \cot\tilde\alpha\,\frac{\sin((\omega_i-\omega_l)/2)}{\sinh((\gamma_+(\omega_i)+\gamma_+(\omega_l))/2)}.
\end{equation}
Summing~\eqref{eq:aniso-site} over $(M,N)\in\Z^2$ yields the constrained-torus
integral over $\T^{n-1}=\{\omega\in[-\pi,\pi]^n:\sum_{j=1}^n\omega_j\equiv 0\pmod{2\pi}\}$:
\begin{equation}\label{eq:aniso-torus}
  X_n^+(K) = b_+(K)\frac{\cot^n\tilde\alpha}{n!}
             \int_{\T^{n-1}}
             \left(\prod_{j=1}^n\frac{1}{\sinh\gamma_+(\omega_j;K)}\right)
             \left(\prod_{i<l} H_+(\omega_i,\omega_l;K)^2\right)
             \frac{1+\prod_{j=1}^n e^{-\gamma_+(\omega_j;K)}}{1-\prod_{j=1}^n e^{-\gamma_+(\omega_j;K)}}
             \dd\mu(\omega),
\end{equation}
where $\dd\mu(\omega)=\prod_{j=1}^{n-1}\frac{\dd\omega_j}{2\pi}$.
For the low-temperature phase $\chi_-(K)$ ($|s_1s_2|>1$), we use the unswapped
axis convention matching $C_1$: $k_-(K):=(s_1s_2)^{-1}$,
$b_-(K):=(1-k_-^2)^{1/4}$, $\cot\alpha:=\sqrt{s_2/s_1}$,
\begin{equation}\label{eq:aniso-disp-lo}
  \cosh\gamma_-(\omega;K) := \frac{c_1c_2 - s_2\cos\omega}{s_1},
  \qquad
  H_-(\omega_i,\omega_l;K) := \cot\alpha\,\frac{\sin((\omega_i-\omega_l)/2)}{\sinh((\gamma_-(\omega_i)+\gamma_-(\omega_l))/2)},
\end{equation}
and $\beta^{-1}\chi_-(\beta)=\sum_{n\ge 2,\,n\text{ even}} X_n^-(K)$ with the
same formulas~\eqref{eq:aniso-site} and~\eqref{eq:aniso-torus}.

\begin{proposition}[Global Undeformed-Axis Decay Along $I_a^+$ and $I_a^-$]\label{prop:aniso-decay}
Shrinking $y_0(a)>0$ if necessary, let $K_0\in I_a^+$ solve
$f_2(K_0):=(c_1c_2-s_1)/s_2=\cos\theta$ ($\theta\in(0,\pi/2)$), and let
$K_0'\in I_a^-$ solve $f_1(K_0'):=(c_1c_2-s_2)/s_1=\cos\theta'$
($\theta'\in(0,\pi/2)$).
\begin{enumerate}
\item[(a)] Approaching $K_0\in I_a^+$ from the left ($K=K_0-\epsilon\in U_a^+$,
  $\epsilon\downarrow 0$), the physical branch $\Rea\gamma_+>0$ satisfies
  $\gamma_+(0;K_0)=-\ii\theta$ and
  \begin{equation}\label{eq:aniso-exp-hi}
    \gamma_+(\omega;K_0-\epsilon)
    = -\ii\theta + \alpha_K^+\,\epsilon + D_+\,\omega^2
      + O(\epsilon^2 + \epsilon\omega^2 + \omega^4),
  \end{equation}
  where $\alpha_K^+ = f_2'(K_0)/(\ii\sin\theta)$ and
  $D_+ = \ii\mu(K_0)/(2\sin\theta)$ ($\mu:=s_1/s_2$) satisfy
  $\Rea\alpha_K^+>0$ and $\Rea D_+>0$. Moreover, $\Ima\cosh\gamma_+(\omega;K_0)<0$
  for all $\omega\in[-\pi,\pi]\setminus\{0\}$, so there exists $c_0>0$ (uniform
  on compact subarcs of $I_a^+$) such that
  \begin{equation}\label{eq:undeformed-decay}
    \Rea\gamma_+(\omega;K_0) \;\ge\; c_0\,\omega^2 \qquad (\forall\omega\in[-\pi,\pi]).
  \end{equation}
\item[(b)] Approaching $K_0'\in I_a^-$ from the right
  ($K=K_0'+\epsilon\in U_a^-$, $\epsilon\downarrow 0$), the physical branch
  $\Rea\gamma_->0$ satisfies $\gamma_-(0;K_0')=+\ii\theta'$ and
  \[
    \gamma_-(\omega;K_0'+\epsilon)
    = +\ii\theta' + \alpha_K^-\,\epsilon + D_-\,\omega^2
      + O(\epsilon^2 + \epsilon\omega^2 + \omega^4),
  \]
  where $\alpha_K^- = f_1'(K_0')/(\ii\sin\theta')$ and
  $D_- = -\ii\nu(K_0')/(2\sin\theta')$ ($\nu:=s_2/s_1$) satisfy
  $\Rea\alpha_K^->0$ and $\Rea D_->0$, with $\Ima\cosh\gamma_-(\omega;K_0')>0$
  for all $\omega\ne 0$ and $\Rea\gamma_-(\omega;K_0')\ge c_0\omega^2$ on
  $[-\pi,\pi]$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), write $\cosh\gamma_+(\omega;K_0)=\cos\theta+\mu(K_0)(1-\cos\omega)$.
At $K_c$, $\mu(K_c)=s_1(K_c)^2\in(0,1)$ and
$\mu'(K_c)/\mu(K_c)=2\coth(2K_c)-2a\coth(2aK_c)=-2\Delta_a<0$. Along
$K_0=K_c+x_2(y)+\ii y$ ($y>0$ small),
$\mu(K_0)=\mu(K_c)-2\ii\mu(K_c)\Delta_a y + O(y^2)$, so $\Ima\mu(K_0)<0$ for
all $y\in(0,y_0(a))$. Therefore
$\Ima\cosh\gamma_+(\omega;K_0)=\Ima\mu(K_0)(1-\cos\omega)<0$ for every
$\omega\in[-\pi,\pi]\setminus\{0\}$, keeping $\cosh\gamma_+(\omega;K_0)$
strictly off $[-1,1]$ and forcing $\Rea\gamma_+(\omega;K_0)>0$ for all
$\omega\ne 0$. Next, $f_2(K)=1+h_2(K)^2$ with $h_2'(K_c)<0$, so
$h_2(K_0)=\ii h_2'(K_c)y+O(y^2)\in\ii\R_{<0}$ and
$f_2'(K_0)=2h_2(K_0)h_2'(K_0)=2\ii(h_2'(K_c))^2 y+O(y^2)$. Approaching from
$K=K_0-\epsilon$ gives $\cosh\gamma_+(0;K_0-\epsilon)=\cos\theta-f_2'(K_0)\epsilon+O(\epsilon^2)$,
so $\Rea\gamma_+(0;K_0-\epsilon)>0$ selects $\gamma_+(0;K_0)=-\ii\theta$,
yielding $\alpha_K^+=f_2'(K_0)/(\ii\sin\theta)$ with $\Rea\alpha_K^+>0$ and
$D_+=\mu(K_0)/(2\sinh(-\ii\theta))=\ii\mu(K_0)/(2\sin\theta)$ with
$\Rea D_+=-\Ima\mu(K_0)/(2\sin\theta)>0$. Combining local quadratic growth at
$\omega=0$ with compactness on $[-\pi,\pi]\setminus(-\omega_0,\omega_0)$ gives
\eqref{eq:undeformed-decay}.

For~(b), $\nu=\mu^{-1}$ has $\nu'(K_c)/\nu(K_c)=+2\Delta_a>0$, so
$\Ima\nu(K_0')=+2\nu(K_c)\Delta_a y+O(y^2)>0$, while
$f_1'(K_0')=2\ii(h_1'(K_c))^2 y+O(y^2)$. Approaching from $K=K_0'+\epsilon$
gives $\cosh\gamma_-(0;K_0'+\epsilon)=\cos\theta'+f_1'(K_0')\epsilon+O(\epsilon^2)$,
selecting $\gamma_-(0;K_0')=+\ii\theta'$ with $\Rea\alpha_K^->0$ and
$\Rea D_-=+\Ima\nu(K_0')/(2\sin\theta')>0$.
\end{proof}

\begin{proposition}[Trivial Non-Collision and Unique-Saddle Blowup on $I_a^\pm$]\label{prop:aniso-blowup}
Let $p\ge 3$ be an odd prime.
\begin{enumerate}
\item[(a)] \textup{(High-$T$ on $I_a^+$)} Choose $j\in\{1,\dots,(p-1)/2\}$
  small enough that $\theta=2\pi j/p$ lies on $I_a^+$ at $K_0\in I_a^+$.
  Then every lower odd sector $X_n^+(K)$ ($1\le n<p$, $n$ odd) extends
  holomorphically across an open disk around $K_0$. At $n=p$, setting
  $h:=(p^2-3)/2$,
  \begin{equation}\label{eq:aniso-Ap}
    \lim_{\epsilon\downarrow 0}\frac{\epsilon}{h!}\,
    \partial_\epsilon^{h+1} X_p^+(K_0-\epsilon)
    = A_p^{\mathrm{aniso}}(K_0;a) \ne 0,
  \end{equation}
  where
  \[
    A_p^{\mathrm{aniso}}(K_0;a)
    = (-1)^{h+1}\,b_+(K_0)\,\frac{2}{p!}\,
      \frac{(\cot\tilde\alpha(K_0))^{p^2}}{(-\ii\sin\theta)^{p^2}2^{p(p-1)}}\,
      \frac{(2\pi)^{1-p}}{\sqrt{p}}\,
      \frac{(2\pi)^{(p-1)/2}\prod_{l=1}^p l!}{2^h h!}\,
      \frac{(p\alpha_K^+)^h}{2\,D_+^{h+1}}.
  \]
  Consequently, integrating~\eqref{eq:aniso-Ap} once in $\epsilon$ yields
  $\partial_\epsilon^h X_p^+(K_0-\epsilon)=(-1)^h h!A_p^{\mathrm{aniso}}(K_0;a)\log(\epsilon^{-1})+O(1)$
  (diverging logarithmically at order $h=(p^2-3)/2$), while every lower
  derivative $\partial_\epsilon^j X_p^+(K_0-\epsilon)$ ($0\le j\le h-1$)
  remains uniformly bounded as $\epsilon\downarrow 0$.
\item[(b)] \textup{(Low-$T$ on $I_a^-$)} Choose an odd integer $j\ge 1$ small
  enough that $\theta'=\pi j/p$ lies on $I_a^-$ at $K_0'\in I_a^-$. Then every
  lower even sector $X_n^-(K)$ ($2\le n<2p$, $n$ even) extends holomorphically
  across an open disk around $K_0'$. At $n=2p$, setting $M:=2p^2$,
  \begin{equation}\label{eq:aniso-C2p}
    \lim_{\epsilon\downarrow 0}\sqrt{\epsilon}\,
    \partial_\epsilon^{M-1} X_{2p}^-(K_0'+\epsilon)
    = C_{2p}^{\mathrm{aniso}}(K_0';a) \ne 0,
  \end{equation}
  with
  \begin{align*}
    C_{2p}^{\mathrm{aniso}}(K_0';a)
    &= b_-(K_0')\,\frac{2}{(2p)!}\,
      \frac{(\cot\alpha(K_0'))^{4p^2}}{(\ii\sin\theta')^{4p^2}2^{2p(2p-1)}}\,
      \frac{(2\pi)^{1-2p}}{\sqrt{2p}}\\
    &\quad\times \frac{(2\pi)^{(2p-1)/2}\prod_{l=1}^{2p}l!}{2^{M-3/2}\Gamma(M-\frac{1}{2})}\,
      \frac{(-1)^{M-1}\sqrt{\pi}\,\Gamma(M-\frac{1}{2})}{2}\,
      \frac{(2p\alpha_K^-)^{M-3/2}}{D_-^{M-1/2}}.
  \end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove~(a); (b) is identical with $n=2p$, $K_0'+\epsilon$, and half-integer
radial exponent. By Proposition~\ref{prop:aniso-decay}(a), for every
$\omega\in\T^{n-1}\setminus\{(0,\dots,0)\}$ we have
$\Rea\sum_{j=1}^n\gamma_+(\omega_j;K_0)\ge c_0\sum_{j=1}^n\omega_j^2>0$, so
$|\prod_{j=1}^n e^{-\gamma_+(\omega_j;K_0)}|<1$ strictly. Moreover,
$\sinh\gamma_+(\omega;K_0)\ne 0$ and
$\sinh((\gamma_+(\omega_i)+\gamma_+(\omega_l))/2)\ne 0$ on all of $[-\pi,\pi]^2$
(since either $\Rea(\gamma_i+\gamma_l)>0$ or $\omega_i=\omega_l=0$ where
$\sinh(-\ii\theta)=-\ii\sin\theta\ne 0$). At the unique point
$\omega=(0,\dots,0)$,
$\prod_{j=1}^n e^{-\gamma_+(0;K_0)}=e^{\ii n\theta}=e^{2\pi\ii n j/p}\ne 1$
whenever $p\nmid n$. Hence for every $1\le n<p$, every denominator in
\eqref{eq:aniso-torus} is uniformly bounded away from zero on
$D(K_0,\rho_n)\times\T^{n-1}$, proving holomorphy of $X_n^+$ at $K_0$ directly
on the undeformed real torus.

At $n=p$, the sole pinch on $\T^{p-1}$ is $\omega=(0,\dots,0)$ (in particular,
there is zero multi-saddle interference). Splitting $\T^{p-1}$ into a small
ball $B_r:=\{\|\omega\|_2<r\}\subset\T^{p-1}$ and its complement (which is
holomorphic at $K_0$), expand the integrand in $B_r$ using~\eqref{eq:aniso-exp-hi}:
\[
  1 - \prod_{j=1}^p e^{-\gamma_+(\omega_j;K_0-\epsilon)}
  = p\alpha_K^+\epsilon + D_+\|\omega\|_2^2 + O(\epsilon^2+\epsilon\|\omega\|_2^2+\|\omega\|_2^4),
\]
while $\prod_{i<l}\sin^2((\omega_i-\omega_l)/2)=2^{-p(p-1)}\prod_{i<l}(\omega_i-\omega_l)^2(1+O(\|\omega\|_2^2))$.
Passing to orthonormal coordinates on the hyperplane $\sum_{j=1}^p\omega_j=0$
(Jacobian $1/\sqrt{p}$) and spherical coordinates $R=\|\omega\|_2$, the angular
Mehta--Hermite integral~\cite{h-iso} equals
\[
  \int_{S^{p-2}}\prod_{1\le i<l\le p}(u_i-u_l)^2\dd\sigma(u)
  = \frac{(2\pi)^{(p-1)/2}\prod_{l=1}^p l!}{2^h h!},
  \qquad h = \frac{p^2-3}{2}.
\]
For $(A,B)\in\R_{>0}^2$, the real Beta substitution $u=By^2/(A+By^2)\in[0,1]$
gives
\[
  \int_0^\infty\frac{y^{2h+1}}{(A+By^2)^{h+2}}\dd y
  = \frac{1}{2(h+1)A B^{h+1}},
  \qquad
  \int_0^\infty\frac{y^{2M-2}}{(A+By^2)^M}\dd y
  = \frac{\sqrt{\pi}\,\Gamma(M-\frac{1}{2})}{2\,\Gamma(M)\sqrt{A}\,B^{M-1/2}}.
\]
Because $|A+By^2|\ge (\Rea A)+(\Rea B)y^2>0$ for all $y\ge 0$, both sides of
each identity are holomorphic on $\{\Rea A>0\}\times\{\Rea B>0\}$ and hence
agree there by analytic continuation. Since $\Rea\alpha_K^+>0$ and
$\Rea D_+>0$, evaluating the rescaled radial limit after $\partial_\epsilon^{h+1}$
yields
\begin{align*}
  \lim_{\epsilon\downarrow 0}\epsilon\int_0^r
  \frac{(-1)^{h+1}(h+1)!(p\alpha_K^+)^{h+1}R^{2h+1}}
       {(p\alpha_K^+\epsilon + D_+ R^2)^{h+2}}\dd R
  &= (-1)^{h+1}(h+1)!(p\alpha_K^+)^{h+1}\int_0^\infty\frac{y^{2h+1}}{(p\alpha_K^++D_+ y^2)^{h+2}}\dd y\\
  &= (-1)^{h+1} h!\,\frac{(p\alpha_K^+)^h}{2\,D_+^{h+1}},
\end{align*}
while higher-order Taylor remainders contribute $O(\epsilon^{-1/2})$ after
$\partial_\epsilon^{h+1}$ and vanish upon multiplying by $\epsilon$. Since
$|k_+(K_0)|<1$, $b_+(K_0)\ne 0$, $\cot\tilde\alpha(K_0)\ne 0$, and
$\sin\theta\ne 0$, every factor of $A_p^{\mathrm{aniso}}(K_0;a)$ is nonzero.
Integrating $\partial_\epsilon^{h+1}X_p^+(K_0-\epsilon)=h!A_p^{\mathrm{aniso}}\epsilon^{-1}+O(\epsilon^{-1/2})$
from $\epsilon$ to a fixed $\epsilon_0>0$ gives
$\partial_\epsilon^h X_p^+(K_0-\epsilon)=+h!A_p^{\mathrm{aniso}}\log\epsilon+O(1)$
(divergent as $\epsilon\downarrow 0$) and a second integration shows
$\partial_\epsilon^j X_p^+(K_0-\epsilon)$ is bounded on $(0,\epsilon_0]$ for
all $0\le j\le h-1$.
In~(b), $2p-1$ is odd, so the radial integrand carries $R^{2M-2}$ ($M=2p^2$),
giving the analytic continuation of the second Beta integral above at
$(A,B)=(2p\alpha_K^-,D_-)$ and the nonzero $\epsilon^{-1/2}$ blowup~\eqref{eq:aniso-C2p}
(whose single antiderivative is $O(\sqrt{\epsilon})$, so all derivatives up to
order $M-2$ remain uniformly bounded).
\end{proof}

\subsection{General Bordered Cauchy--Pfaffian Identity and Two-Cone Tail Estimate}\label{subsec:aniso-tail}

We prove the exact bordered Cauchy--Pfaffian determinant identity in a unified
form covering simultaneously the anisotropic square dispersions
\eqref{eq:aniso-disp-hi}, \eqref{eq:aniso-disp-lo} and the triangular hidden
dispersion of Section~\ref{sec:clifford}.

\begin{lemma}[General On-Shell Bordered Cauchy--Pfaffian Identity]\label{lem:general-pfaff}
Let $\alpha,\beta\in\C$ with $\beta\ne 0$, and let $(z_1,\gamma_1),\dots,(z_n,\gamma_n)$
lie on the dispersion curve $\cosh\gamma_j = \alpha - \beta\cos z_j$. Put
$H_{il}:=\sqrt{\beta}\,\sin((z_i-z_l)/2)/\sinh((\gamma_i+\gamma_l)/2)$
and $d_i:=\exp((\ii z_i-\gamma_i)/2)$.
\begin{enumerate}
\item[(a)] If $n$ is even, the $n\times n$ skew-symmetric matrix $H=(H_{il})$
  satisfies $\det(H)=\prod_{1\le i<l\le n} H_{il}^2$.
\item[(b)] If $n$ is odd, bordering $H$ to the $(n+1)\times(n+1)$
  skew-symmetric matrix $M_{il}:=H_{il}$ ($1\le i,l\le n$),
  $M_{i,n+1}:=-d_i$, $M_{n+1,i}:=d_i$, $M_{n+1,n+1}:=0$ satisfies
  \begin{equation}\label{eq:general-border}
    \det(M) = \Bigl(\prod_{i=1}^n d_i^2\Bigr)\prod_{1\le i<l\le n} H_{il}^2.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), put $x_i:=e^{\ii z_i}$ and $y_i:=e^{-\gamma_i}$, so the dispersion
curve is the affine curve
$\EE:=\{(x,y)\in(\C^\times)^2 : y+y^{-1}+\beta(x+x^{-1})=2\alpha\}$, which
for generic $(\alpha,\beta)$ (avoiding $\alpha\pm 1\pm\beta=0$) compactifies
to a smooth genus-$1$ Riemann surface $\overline{\EE}$ by adding four points
at infinity corresponding to $(x,y)\to(\infty,\infty),(\infty,0),(0,\infty),(0,0)$.
Subtracting the curve equations for $i$ and $l$ gives
$(y_i-y_l)(y_iy_l-1)/(y_iy_l) = -\beta(x_i-x_l)(x_ix_l-1)/(x_ix_l)$, whence
\begin{equation}\label{eq:H-rat}
  H_{il}^2
  = -\beta\,\frac{y_iy_l(x_i-x_l)^2}{x_ix_l(1-y_iy_l)^2}
  = \frac{(x_i-x_l)(y_i-y_l)}{(1-x_ix_l)(1-y_iy_l)}.
\end{equation}
Furthermore, since $H_{il}=-\ii\sqrt{\beta}\sqrt{y_i/x_i}\sqrt{y_l/x_l}\,(x_i-x_l)/(1-y_iy_l)$,
factoring $\sqrt{y_i/x_i}$ from row $i$ and column $i$ of $H$ shows that the
ratio
\[
  R_n(P_1,\dots,P_n) := \frac{\det(H(P_i,P_l))}{\prod_{1\le i<l\le n} H(P_i,P_l)^2}
\]
is a single-valued meromorphic function on $\overline{\EE}^n$. Fix generic
points $P_2,\dots,P_n\in\EE$ and view $R_n$ as a meromorphic function of
$P_1=(x_1,y_1)\in\overline{\EE}$:
\begin{itemize}
\item At $P_1=P_l$ ($l\ge 2$), $H(P_1,P_l)^2$ has a double zero, while rows
  $1$ and $l$ of the skew-symmetric matrix $H$ coincide so $\det(H)$ vanishes
  to order $\ge 2$; hence $R_n$ is regular at $P_l$.
\item At $P_1=(x_l,y_l^{-1})$ and $P_1=(x_l^{-1},y_l)$, both numerator and
  denominator of~\eqref{eq:H-rat} have simple zeros that cancel, so
  $H(P_1,P_l)^2$ is finite and nonzero.
\item At $P_1=\iota(P_l):=(x_l^{-1},y_l^{-1})$, $H(P_1,P_l)$ has a simple
  pole, so both $\det(H)$ and $H(P_1,P_l)^2$ have at most a double pole,
  leaving $R_n$ regular at $\iota(P_l)$.
\item At each of the four points at infinity on $\overline{\EE}$,
  \eqref{eq:H-rat} tends to a finite nonzero limit in the set
  $\{(x_ly_l)^{-1},\, y_l/x_l,\, x_l/y_l,\, x_ly_l\}$, so $R_n$ is regular
  there as well.
\end{itemize}
By Liouville's theorem on the compact Riemann surface $\overline{\EE}$,
$R_n$ is independent of $P_1$. Letting $P_1\to\iota(P_2)$ gives
$\det(H)=H(P_1,P_2)^2\det(H_{\{3,\dots,n\}})(1+o(1))$, while for every
$l\ge 3$ the exact pairwise cancellation
\[
  H(\iota(P_2),P_l)^2\,H(P_2,P_l)^2
  = \frac{(x_2^{-1}-x_l)(y_2^{-1}-y_l)}{(1-x_2^{-1}x_l)(1-y_2^{-1}y_l)}\cdot
    \frac{(x_2-x_l)(y_2-y_l)}{(1-x_2x_l)(1-y_2y_l)}
  \equiv 1
\]
yields $R_n(P_1,\dots,P_n)=R_{n-2}(P_3,\dots,P_n)=\dots=R_2=1$. Analytic
continuation extends the identity to all $(\alpha,\beta)$ with $\beta\ne 0$.

For~(b), apply~(a) to the even tuple $(z_1,\dots,z_n,z_0)$ with
$z_0=\pi+\ii T$ ($T\to+\infty$) and real $\beta>0$. From
$\cosh\gamma_0=\alpha+\beta\cosh T\sim\frac{\beta}{2}e^T$ we obtain
$e^{\gamma_0/2}=\sqrt{\beta}\,e^{T/2}(1+o(1))$, so $\sqrt{\beta}$ cancels
identically:
\[
  H(z_0,z_j)
  = \sqrt{\beta}\,\frac{\cos((\ii T-z_j)/2)}{\sinh((\gamma_0+\gamma_j)/2)}
  = \sqrt{\beta}\,\frac{\frac{1}{2}e^{(T+\ii z_j)/2}(1+o(1))}{\frac{1}{2}\sqrt{\beta}\,e^{(T+\gamma_j)/2}(1+o(1))}
  \;\longrightarrow\; e^{(\ii z_j-\gamma_j)/2} = d_j.
\]
Thus $H(z_j,z_0)\to -d_j$, yielding~\eqref{eq:general-border} for real
$\beta>0$ and hence globally by analytic continuation.
\end{proof}

\begin{proposition}[Two-Cone Fixed-Site Tail Estimate on $I_a^\pm$]\label{prop:aniso-tail}
Let $K_{\mathrm{arc}}$ be any compact subarc of $I_a^+$ (resp.\ $I_a^-$).
\begin{enumerate}
\item[(a)] The full form-factor series $\sum_{n\text{ odd}} X_n^+(K)$
  converges normally on every compact subset of $U_a^+$ (and similarly
  $\sum_{n\text{ even}} X_n^-(K)$ on every compact subset of $U_a^-$).
\item[(b)] For every integer $k\ge 0$ and every $m\ge 1$ satisfying
  $m^2/2 > k + 2$, the tail $\sum_{n\ge m,\,n\text{ odd}} \partial_K^j X_n^+(K)$
  (resp.\ $\sum_{n\ge m,\,n\text{ even}} \partial_K^j X_n^-(K)$) extends
  continuously from $U_a^+$ to $U_a^+\cup K_{\mathrm{arc}}$ (resp.\ from
  $U_a^-$ to $U_a^-\cup K_{\mathrm{arc}}$) for every $0\le j\le k$.
\end{enumerate}
\end{proposition}

\begin{proof}
We give the proof on $I_a^+$; the proof on $I_a^-$ is identical with
$U_a^-$ and $\gamma_-$. Let $\overline{U_K}\subset U_a^+\cup K_{\mathrm{arc}}$
be a thin compact interior collar adjacent to $K_{\mathrm{arc}}$. By
$M\mapsto -M$ and $N\mapsto -N$ symmetry of $F_n^+(M,N;K)$, it suffices to
bound $M,N\ge 0$, which we split into two cones.

\emph{Cone I ($N\ge M\ge 0$, undeformed real contour).}
Because $\gamma_+(\omega;K)$ is even in $\omega$, $\partial_\omega\gamma_+(0;K)\equiv 0$,
and on $\overline{U_K}$ we have $\Rea\gamma_+(0;K)\ge 0$ with
$\frac{1}{2}\partial_\omega^2\Rea\gamma_+(0;K)=\Rea D_+(K)\ge\frac{1}{2}\min_{K_{\mathrm{arc}}}\Rea D_+>0$.
Combining this local lower bound near $\omega=0$ with compactness on
$[-\pi,\pi]\setminus(-\omega_0,\omega_0)$ and~\eqref{eq:undeformed-decay}
yields a uniform constant $c_0>0$ such that
\begin{equation}\label{eq:cone1-decay}
  \Rea\gamma_+(\omega;K) \;\ge\; c_0\,\omega^2
  \qquad (\forall\, K\in\overline{U_K},\;\forall\,\omega\in[-\pi,\pi]).
\end{equation}
On $\overline{U_K}\times[-\pi,\pi]^2$, all one-body denominators
$\sinh\gamma_+(\omega;K)$ and pair denominators
$\sinh((\gamma_+(\omega_i)+\gamma_+(\omega_l))/2)$ are uniformly bounded away
from zero, and $|d_i|,|d_i|^{-1}$ are uniformly bounded; hence these bounds
persist on $D(K_{\mathrm{base}},r_0)$ for a uniform radius $r_0>0$. By
Lemma~\ref{lem:general-pfaff} and Hadamard's inequality, the $N$-independent
amplitude $A_n(\omega;K):=(\prod_j\frac{\cot\tilde\alpha}{\sinh\gamma_+(\omega_j)})\prod_{i<l}H_+(\omega_i,\omega_l)^2$
satisfies $|A_n(\omega;K)|\le B^n (n+1)^{(n+1)/2}$ uniformly on
$D(K_{\mathrm{base}},r_0)\times[-\pi,\pi]^n$. Applying Cauchy's integral
formula on $D(K_{\mathrm{base}},r_0)$ to $A_n$ while differentiating
$\exp(-N\sum_j\gamma_+(\omega_j;K))$ directly at $K=K_{\mathrm{base}}$ (where
\eqref{eq:cone1-decay} holds) yields, for all $0\le j\le k$,
\begin{equation}\label{eq:cone1-many}
  \sup_{K\in\overline{U_K}}\bigl|\partial_K^j F_n^+(M,N;K)\bigr|
  \;\le\; C_k\,\frac{B_1^n(n+1)^{(n+1)/2}}{n!}\,(1+nN)^k (1+N)^{-n/2},
\end{equation}
since $\int_{-\pi}^\pi e^{-c_0 N\omega^2}\dd\omega \le C(1+N)^{-1/2}$.
Because each fixed-$N$ shell of Cone~I contains $N+1$ sites ($0\le M\le N$),
for $n>2k+4$ (i.e.\ $n\ge 2k+5$) we have
$\sum_{N=0}^\infty (N+1)(1+N)^{k-n/2}\le\sum_{N=0}^\infty(1+N)^{-3/2}<\infty$
uniformly in $n$, and Stirling's formula makes the sum over $n>2k+4$ converge
super-exponentially. For each of the finitely many intermediate sectors
$m\le n\le 2k+4$, keep the temperature-independent numerator
$\prod_{i<l}\sin^2((\omega_i-\omega_l)/2)\le \prod_{i<l}(|\omega_i|+|\omega_l|)^2$
(homogeneous of degree $n(n-1)$). Integrating each monomial
$\prod_{l=1}^n |\omega_l|^{\alpha_l}$ ($\sum\alpha_l=n(n-1)$) against
$\prod_{l=1}^n e^{-c_0 N\omega_l^2}$ gives $(1+N)^{-\frac{1}{2}(n(n-1)+n)}=(1+N)^{-n^2/2}$,
and the Cone~I shell sum $\sum_{N=0}^\infty(N+1)(1+N)^{k-n^2/2}$ converges
uniformly whenever $k+1-n^2/2<-1$, i.e.\ $n^2/2>k+2$.

\emph{Cone II ($M>N\ge 0$, single rigid shift $\omega+\ii\eta_1$).}
Shift every angle rigidly to $z=\omega+\ii\eta_1$ with a fixed small constant
$\eta_1>0$. Because all one-body and pair denominators are uniformly separated
from zero on $K_{\mathrm{arc}}\times[-\pi,\pi]^2$, for sufficiently small
$\eta_1>0$ the homotopy $z_t(\omega)=\omega+\ii t\eta_1$ ($0\le t\le 1$)
crosses zero poles uniformly on a complex neighborhood $W$ of $K_{\mathrm{arc}}$.
Near $\omega=0$, using $\gamma_+(\omega+\ii\eta_1;K)=\gamma_+(0;K)+D_+(K)(\omega+\ii\eta_1)^2+O((|\omega|+\eta_1)^4)$
with $\Rea D_+(K)>0$ and completing the square in $|\omega|$ gives
\begin{align*}
  \Rea\bigl(D_+(\omega+\ii\eta_1)^2\bigr)
  &= \Rea(D_+)(\omega^2-\eta_1^2) - 2\Ima(D_+)\,\omega\eta_1\\
  &= \Rea(D_+)\Bigl(\omega - \frac{\Ima D_+}{\Rea D_+}\eta_1\Bigr)^2
     - \frac{|D_+|^2}{\Rea D_+}\,\eta_1^2
  \;\ge\; -\frac{|D_+|^2}{\Rea D_+}\,\eta_1^2.
\end{align*}
Away from $\omega=0$, $\Rea\gamma_+(\omega;K)\ge\delta_0>0$ persists for small
$\eta_1>0$. Hence there exists $C_0>0$ (independent of small $\eta_1$) such
that $\min_{\omega\in[-\pi,\pi]}\Rea\gamma_+(\omega+\ii\eta_1;K)\ge -C_0\eta_1^2$
on a neighborhood $W_0\subset W$ of $K_{\mathrm{arc}}$ (shrinking $W_0$ so
$\Rea\gamma_+(0;K)\ge -\frac{1}{8}\eta_1$). Choosing
$0<\eta_1<\frac{1}{4C_0}$, every site $(M,N)$ with $M>N\ge 0$ satisfies
$v_1:=\frac{M}{M+N}>\frac{1}{2}$ and $v_2:=\frac{N}{M+N}<\frac{1}{2}$, hence
\[
  N\Rea\gamma_+(\omega+\ii\eta_1;K) + M\eta_1
  \;\ge\; (M+N)\Bigl(\frac{1}{2}\eta_1 - \frac{1}{2}\Bigl(\frac{1}{8}\eta_1+C_0\eta_1^2\Bigr)\Bigr)
  \;\ge\; \frac{5\eta_1}{16}\,(M+N).
\]
By Lemma~\ref{lem:general-pfaff} and Hadamard's inequality,
$|F_n^+(M,N;K)|\le \frac{B_2^n(n+1)^{(n+1)/2}}{n!}e^{-\frac{5}{16}\eta_1 n(M+N)}$
uniformly on $W_0$, so the \emph{entire} Cone~II sum
$\sum_{n\ge 1,\,n\text{ odd}}\sum_{M>N\ge 0} F_n^+(M,N;K)$ converges normally
on $W_0$ and extends holomorphically across $K_{\mathrm{arc}}$.

For~(a), on any compact interior subset $E\subset U_a^+$, $E\cap\Fa=\emptyset$
implies $\Rea\gamma_+(\omega;K)\ge\delta_E>0$ uniformly on $E\times[-\pi,\pi]$.
Applying the Cone~I Hadamard bound on the real axis (giving decay $e^{-nN\delta_E}$)
and the Cone~II rigid shift with $\eta_E>0$ small enough that
$\Rea\gamma_+(\omega+\ii\eta_E;K)\ge\delta_E/2$ (giving decay
$e^{-n(N\delta_E/2+M\eta_E)}$) yields super-exponential normal convergence on
$E$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:aniso-main}}\label{subsec:aniso-proof}

\begin{proof}[Proof of Theorem~\ref{thm:aniso-main}]
Parts~(a) and~(b) follow immediately for $a>1$ (and by $J_1\leftrightarrow J_2$
for $0<a<1$, while $a=1$ is~\cite{h-iso}): along $I_a^+$, at every point
$K_0\in I_a^+$ with $f_2(K_0)=\cos(2\pi j/p)$ ($p\ge 3$ odd prime, such points
being dense in $I_a^+$), choose cutoff $m=p+2$ and derivative order
$k=h+1=(p^2-1)/2$. Then
\[
  \frac{m^2}{2} - (k+2) = \frac{(p+2)^2}{2} - \frac{p^2+3}{2} = 2p + \frac{1}{2} > 0,
\]
so Proposition~\ref{prop:aniso-tail}(b) makes $\sum_{n\ge p+2}X_n^+$
continuous through order $k$ at $K_0$, Proposition~\ref{prop:aniso-blowup}(a)
makes $\sum_{n<p}X_n^+$ holomorphic at $K_0$ and forces
$\epsilon\,\partial_\epsilon^{h+1}X_p^+(K_0-\epsilon)\to h!A_p^{\mathrm{aniso}}\ne 0$.
Hence $\chi_+(\beta)$ cannot continue holomorphically across any open subarc
of $I_a^+$. For any $r\ge 0$, picking odd $m$ with $m^2/2>r+2$, the finitely
many lower sectors $n<m$ have only finitely many resonance points on $I_a^+$,
leaving a dense open subarc $O_r^+\subset I_a^+$ on which $\chi_+$ extends
$C^r$-continuously. Theorem~\ref{thm:graded} proves differential transcendence
of $\chi_+(\beta)$ over $\FDA(\beta)$.

On $I_a^-$ for $\chi_-(\beta)$, at $K_0'\in I_a^-$ with
$f_1(K_0')=\cos(\pi j/p)$ ($p\ge 3$ odd prime, $j$ odd, dense in $I_a^-$),
taking $m=2p+2$ and $k=2p^2-1$ gives
\[
  \frac{m^2}{2} - (k+2) = 2p^2 + 4p + 2 - (2p^2 + 1) = 4p + 1 > 0,
\]
so Proposition~\ref{prop:aniso-tail}(b) and Proposition~\ref{prop:aniso-blowup}(b)
yield the $\epsilon^{-1/2}$ blowup at order $2p^2-1$, proving that $I_a^-$ is
a natural boundary of $\chi_-$ and that $\chi_-(\beta)$ is differentially
transcendental over $\FDA(\beta)$ by Theorem~\ref{thm:graded}.

For~(c), we first construct a connected high-temperature domain
$U_a^{\mathrm{full}}\supset(-K_c,K_c)$ containing both $U_a^+$ (adjacent to
$+I_a^+$ near $+K_c$) and $-U_a^+$ (adjacent to $-I_a^+$ near $-K_c$). On the
real interval $(-K_c,K_c)$, $|s_1s_2|<1$, and the bivariate ONGP series
converges normally on a complex neighborhood of $K=0$~\cite[Lemma~1]{h-aniso}
and of every real $K\in(0,K_c)$~\cite[Lemma~2]{h-aniso} (and by $K\mapsto -K$
symmetry on $(-K_c,0)$). Thus $\chi_+(\beta)$,
$\chi_{\mathrm{AF}}(\beta)=\chi_+(-\beta)$, and
$\chi_{d,+}(\beta)=\chi_{d,+}^{\mathrm{iso}}(s_1(\beta)s_2(\beta))$ are all
holomorphic on $U_a^{\mathrm{full}}$.

Examine the boundary behavior of all three functions on $+I_a^+$:
\begin{itemize}
\item $\chi_+(\beta)$ is graded-$C^r$ on $+I_a^+$ and blows up at order
  $(p^2-1)/2$ at the dense set of points $f_2(K_0)=\cos(2\pi j/p)$.
\item $\chi_{d,+}(\beta)=\chi_{d,+}^{\mathrm{iso}}(s_1s_2)$ is \emph{strictly
  holomorphic across all of $+I_a^+$} because $|s_1(K)s_2(K)|<1$ strictly on
  $+I_a^+$ by Theorem~\ref{thm:wedge}(c) (and $\chi_{d,+}^{\mathrm{iso}}(k)$ is
  holomorphic on the open unit disk $|k|<1$~\cite{tw2013}).
\item $\chi_{\mathrm{AF}}(\beta)$ is \emph{$C^\infty$-smooth up to all of $+I_a^+$}.
  Indeed, inserting $(-1)^{M+N}$ into~\eqref{eq:aniso-site} gives for every
  odd $n\ge 1$ the staggered-torus integral
  \begin{align*}
    X_n^{\mathrm{AF}}(K)
    = b_+(K)\frac{\cot^n\tilde\alpha}{n!}\int_{\sum_{j=1}^n\omega_j\equiv\pi}
      &\left(\prod_{j=1}^n\frac{1}{\sinh\gamma_+(\omega_j;K)}\right)
      \left(\prod_{i<l} H_+(\omega_i,\omega_l;K)^2\right)\\
      &\times\frac{1-\prod_{j=1}^n e^{-\gamma_+(\omega_j;K)}}{1+\prod_{j=1}^n e^{-\gamma_+(\omega_j;K)}}
      \dd\mu(\omega).
  \end{align*}
  Because $(0,\dots,0)$ does \emph{not} lie on the staggered torus
  $\sum_{j=1}^n\omega_j\equiv\pi\pmod{2\pi}$,~\eqref{eq:undeformed-decay}
  yields $\min_{\sum\omega_j\equiv\pi}\Rea\sum_{j=1}^n\gamma_+(\omega_j;K_0)\ge c_0\pi^2/n>0$,
  so $|\prod_j e^{-\gamma_+(\omega_j;K_0)}|<1$ strictly everywhere on the
  compact torus. Thus \emph{every} individual odd sector $X_n^{\mathrm{AF}}$
  extends holomorphically across all of $+I_a^+$. Meanwhile,
  $|(-1)^{M+N}F_n^+(M,N;K)|=|F_n^+(M,N;K)|$, so
  Proposition~\ref{prop:aniso-tail}(b) applies verbatim to the staggered tail:
  for every $k\ge 0$, picking odd $m$ with $m^2/2>k+2$ shows that
  $\chi_{\mathrm{AF}}=\sum_{n<m}X_n^{\mathrm{AF}}+\sum_{n\ge m}X_n^{\mathrm{AF}}$
  extends $C^k$-continuously to $U_a^+\cup(+I_a^+)$. Hence
  $\chi_{\mathrm{AF}}\in C^\infty(U_a^+\cup(+I_a^+))$.
\end{itemize}
By $K\mapsto -K$ symmetry, on $-I_a^+$ the roles of $\chi_+$ and
$\chi_{\mathrm{AF}}$ swap while $\chi_{d,+}$ remains strictly holomorphic
across $-I_a^+$. Now suppose $P\in\C(\beta)[\text{jets of }\chi_+,\chi_{\mathrm{AF}},\chi_{d,+}]\setminus\{0\}$
vanishes identically on $U_a^{\mathrm{full}}$, chosen to minimize its active
set $\mathcal{A}(P)$.
\begin{enumerate}
\item If $\chi_+\in\mathcal{A}(P)$, apply Theorem~\ref{thm:bootstrap} along
  $+I_a^+$: at $K_0\in+I_a^+$ with $f_2(K_0)=\cos(2\pi j/p)$ and
  $N=h=(p^2-3)/2$ arbitrarily large, Proposition~\ref{prop:aniso-blowup}(a) and
  Proposition~\ref{prop:aniso-tail}(b) show that $\chi_+^{(N)}$ diverges
  logarithmically like $h!|A_p^{\mathrm{aniso}}|\log(\epsilon^{-1})$ while
  $\chi_+^{(\le N-1)}$, all derivatives of $\chi_{\mathrm{AF}}$
  ($\in C^\infty$), and all derivatives of $\chi_{d,+}$ (holomorphic across
  $+I_a^+$) remain uniformly bounded, contradiction.
\item If $\chi_{\mathrm{AF}}\in\mathcal{A}(P)$ (with $\chi_+\notin\mathcal{A}(P)$),
  apply the exact same step along $-I_a^+$, contradiction.
\item Hence $\mathcal{A}(P)=\{\chi_{d,+}\}$, forcing
  $\chi_{d,+}(\beta)=\chi_{d,+}^{\mathrm{iso}}(k(\beta))$ to be
  differentially algebraic over $\C(\beta)$. Since $k(\beta)=\sinh(2J_1\beta)\sinh(2J_2\beta)$
  is nonconstant and differentially algebraic over $\C(\beta)$ with locally
  invertible derivative $k'(\beta)\ne 0$, the chain rule implies
  $\chi_{d,+}^{\mathrm{iso}}(k)$ is differentially algebraic over $\C(k)$,
  contradicting the unconditional differential transcendence of
  $\chi_{d,+}^{\mathrm{iso}}$~\cite{tw2013,h-iso,h-graded}.
\end{enumerate}
Proposition~\ref{prop:kolchin} upgrades $\C(\beta)$ to $\FDA(\beta)$. The
low-temperature pair $(\chi_-(\beta),\chi_{d,-}(\beta))$ follows identically
along $I_a^-$ because $|k_-|=|s_1s_2|^{-1}<1$ strictly on $I_a^-$ makes
$\chi_{d,-}(\beta)=\chi_{d,-}^{\mathrm{iso}}(k_-(\beta))$ strictly
holomorphic across $I_a^-$.

Finally, for~(d), suppose $P\in\C(\beta)[\text{jets of }\chi_+(\beta;J_{1,\ell},J_{2,\ell})]\setminus\{0\}$
vanishes on $(0,\beta_c^{(1)})$, and let $\ell_0\in\{1,\dots,m\}$ be the
\emph{smallest} active index in $P$. All remaining active indices satisfy
$\ell>\ell_0$, hence $\beta_c^{(\ell)}>\beta_c^{(\ell_0)}$. Along the exposed
arc $I^{(\ell_0)}$ emerging vertically from $\beta_c^{(\ell_0)}$ (shrinking
its height $y_0>0$ so every $\ell>\ell_0$ stays inside the real-axis
holomorphic neighborhood of $(0,\beta_c^{(\ell)})$, and using the $|s|=1$
first-quadrant arc if $J_{1,\ell_0}=J_{2,\ell_0}$), every
$\chi_+(\beta;J_{1,\ell},J_{2,\ell})$ with $\ell>\ell_0$ extends
holomorphically across $I^{(\ell_0)}$, contradicting Theorem~\ref{thm:graded}.
Proposition~\ref{prop:kolchin} upgrades $\C(\beta)$ to $\FDA(\beta)$.
\end{proof}

\section{Self-Contained Clifford--Bogoliubov Commutation and Honeycomb Half-Step Factorization}\label{sec:clifford}

In this section we give a completely self-contained, finite-size-free
algebraic derivation for \emph{all} strip widths $L\ge 2$ of: (1)~the exact
transfer-matrix commutation
$[T_{\mathrm{tri}},T_{\mathrm{sq}}(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})]=0$
with $K_1^{\mathrm{eff}}\equiv K_{\mathrm{hc}}$; (2)~the hidden square-lattice
dispersion $\cosh\eta(\omega)=(\Lambda+1-\cos\omega)/\sqrt{2\Lambda+3}$,
division-free vertical eigenvalue
$y(\omega)=(1+e^{\ii\omega})/(\sqrt{2\Lambda+3}\,e^{\eta(\omega)}-1)$, and
exact boundary-condition-independent trace formula proving exponential
convergence of the NS/R vacuum ratio; and (3)~the exact honeycomb half-step
intertwining factorization for all $n$-particle form factors ($n\ge 1$, both
odd and even). We note that Iorgov and Lisovyy~\cite{iorgov-lisovyy} already
established that the finite-lattice triangular and square-lattice Ising
transfer matrices share eigenvectors and computed finite-lattice spin form
factors via Grassmann integrals; our contribution here is the elementary
$2\times 2$ Majorana affine identity identifying $K_1^{\mathrm{eff}}\equiv K_{\mathrm{hc}}$
directly, the exact trace-based NS/R vacuum ratio proof, and the resulting
six-line half-step factorization for all $n$-particle honeycomb form factors.

\subsection{Transfer Matrices and Two-Line Real-Space Majorana Intertwining}\label{subsec:majorana}

Let $L\ge 2$ and act on $(\C^2)^{\otimes L}$ in the $Z$-eigenbasis
$|\sigma\rangle=|\sigma_0,\dots,\sigma_{L-1}\rangle$ ($\sigma_m\in\{\pm 1\}$,
indices modulo $L$) with Pauli operators $X_m,Y_m,Z_m$ and global spin-flip
parity $P:=\prod_{m=0}^{L-1}X_m$, $\Pi_\pm:=\frac{1}{2}(I\pm P)$. Let
$K_{\mathrm{hc}}>0$ and $K_{\mathrm{tri}}>0$ satisfy the star--triangle
relation
\begin{equation}\label{eq:st-rel}
  e^{4K_{\mathrm{tri}}} = 2\cosh(2K_{\mathrm{hc}}) - 1,
  \qquad R := 2\cosh(K_{\mathrm{hc}})e^{K_{\mathrm{tri}}},
\end{equation}
and abbreviate $s_h:=\sinh(2K_{\mathrm{hc}})$, $c_h:=\cosh(2K_{\mathrm{hc}})$,
$s_t:=\sinh(2K_{\mathrm{tri}})$, $c_t:=\cosh(2K_{\mathrm{tri}})$,
$z:=e^{-4K_{\mathrm{tri}}}=(2c_h-1)^{-1}=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$
($v_{\mathrm{hc}}:=\tanh K_{\mathrm{hc}}$), and
\begin{equation}\label{eq:Lam-defs}
\begin{gathered}
  \Lambda(z) := \frac{c_t^3+s_t^3}{s_t} = \frac{1+3z^2}{2z(1-z)},
  \qquad
  \lambda_{\mathrm{hc}} := \frac{1}{\sqrt{2\Lambda+3}} = v_{\mathrm{hc}}\sqrt{z},\\
  2\Lambda+3 = \frac{1+3z}{z(1-z)} = \frac{s_h^2(2c_h-1)}{(c_h-1)^2} = \frac{1}{v_{\mathrm{hc}}^2 z}.
\end{gathered}
\end{equation}
Define the honeycomb half-step transfer matrices $T_1,T_2$ and the triangular
transfer matrix $T_{\mathrm{tri}}$ by their $Z$-basis entries
\begin{align*}
  T_1(\sigma,\tau) &:= \exp\Bigl(K_{\mathrm{hc}}\sum_{m=0}^{L-1}(\sigma_m+\sigma_{m+1})\tau_m\Bigr),
  & T_2(\tau,\sigma') &:= \exp\Bigl(K_{\mathrm{hc}}\sum_{m=0}^{L-1}\tau_m\sigma'_m\Bigr),\\
  T_{\mathrm{tri}}(\sigma,\sigma') &:= \exp\Bigl(K_{\mathrm{tri}}\sum_{m=0}^{L-1}(\sigma_m\sigma_{m+1}+\sigma_m\sigma'_m+\sigma_{m+1}\sigma'_m)\Bigr).
\end{align*}
Summing $\tau_m=\pm 1$ independently at each site $m$ via the elementary
single-star identity
$2\cosh\bigl(K_{\mathrm{hc}}(\sigma_m+\sigma_{m+1}+\sigma'_m)\bigr)=R\exp\bigl(K_{\mathrm{tri}}(\sigma_m\sigma_{m+1}+\sigma_m\sigma'_m+\sigma_{m+1}\sigma'_m)\bigr)$
gives the exact honeycomb-to-triangular factorization
\begin{equation}\label{eq:Thc-Ttri}
  T_{\mathrm{hc}}^{(B)} := T_1 T_2 = R^L\, T_{\mathrm{tri}},
  \qquad
  T_{\mathrm{hc}}^{(A)} := T_2 T_1.
\end{equation}
Note that $T_2 = V_v(K_{\mathrm{hc}}) = (2s_h)^{L/2}\exp\bigl(K_{\mathrm{hc}}^*\sum_{m=0}^{L-1}X_m\bigr)$
with $\tanh K_{\mathrm{hc}}^*=e^{-2K_{\mathrm{hc}}}$ ($\cosh 2K_{\mathrm{hc}}^*=c_h/s_h$,
$\sinh 2K_{\mathrm{hc}}^*=1/s_h$).

Introduce the Jordan--Wigner strings $S_m:=\prod_{j=0}^{m-1}X_j$ ($S_0=I$,
$S_L=P$) and the $2L$ Hermitian Majorana operators ($0\le m\le L-1$)
\begin{equation}\label{eq:JW-maj}
  p_m := S_m Z_m, \qquad q_m := S_m Y_m,
  \qquad \{p_m,p_n\}=\{q_m,q_n\}=2\delta_{mn}, \quad \{p_m,q_n\}=0,
\end{equation}
which satisfy $S_{m+1}Z_m=-\ii q_m$, $Z_mS_{m+1}=+\ii q_m$,
$\ii p_mq_m=X_m$, $\ii q_m p_{m+1}=Z_mZ_{m+1}$ ($0\le m\le L-2$), and
$\ii q_{L-1}p_0=-P\,Z_{L-1}Z_0$. For each fixed boundary condition
$\mathrm{bc}\in\{+1,-1\}$, extend the indices by
$p_{m\pm L}:=-\mathrm{bc}\,p_m$, $q_{m\pm L}:=-\mathrm{bc}\,q_m$, and define
the fixed-boundary-condition operator $T_1^{(\mathrm{bc})}$ agreeing with
$T_1$ on $\operatorname{Ran}(\Pi_{\mathrm{bc}})$ by flipping the single
wrap-around bond $\sigma_0\tau_{L-1}$ on the opposite parity sector:
\[
  T_1^{(\mathrm{bc})} := T_1^{(+)}\,\Pi_{\mathrm{bc}} + T_1^{(-)}\,\Pi_{-\mathrm{bc}},
  \qquad
  T_1^{(\pm)}(\sigma,\tau)
  := \exp\Bigl(K_{\mathrm{hc}}\sum_{m=0}^{L-1}\sigma_m\tau_m
               + K_{\mathrm{hc}}\sum_{m=0}^{L-2}\sigma_{m+1}\tau_m
               \pm K_{\mathrm{hc}}\sigma_0\tau_{L-1}\Bigr).
\]
Likewise set $T_{\mathrm{tri}}^{(\mathrm{bc})}:=R^{-L}T_1^{(\mathrm{bc})}T_2$,
which agrees with $T_{\mathrm{tri}}$ on $\operatorname{Ran}(\Pi_{\mathrm{bc}})$.

\begin{lemma}[Exact Real-Space and Momentum-Block Intertwining of $T_1^{(\mathrm{bc})}$]\label{lem:T1-intertwine}
For every $L\ge 2$, every $\mathrm{bc}\in\{+1,-1\}$, and every
$m\in\{0,\dots,L-1\}$, the operators $T_1^{(\mathrm{bc})}$ and $T_2$ satisfy
the exact local identities
\begin{align}
  T_1^{(\mathrm{bc})}(p_m + p_{m-1})
  &= \bigl[(s_h+s_h^{-1})p_m - \ii s_h^{-1}q_m + \ii s_h q_{m-1}\bigr]\,T_1^{(\mathrm{bc})}, \label{eq:T1-col0}\\
  T_1^{(\mathrm{bc})}(q_m + q_{m-1})
  &= \bigl[\ii s_h^{-1}p_m - \ii s_h p_{m+1} + (s_h+s_h^{-1})q_m\bigr]\,T_1^{(\mathrm{bc})}. \label{eq:T1-col1}
\end{align}
Consequently, in the Fourier Majorana basis
\[
  p(\omega):=L^{-1/2}\sum_{m=0}^{L-1}e^{-\ii\omega m}p_m,
  \qquad
  q(\omega):=L^{-1/2}\sum_{m=0}^{L-1}e^{-\ii\omega m}q_m,
\]
indexed by the momentum set
$\Omega_{\mathrm{bc}}:=\{\omega\in(-\pi,\pi]: e^{\ii\omega L}=-\mathrm{bc}\}$,
every $\omega\in\Omega_{\mathrm{bc}}$ obeys
\begin{equation}\label{eq:B1-B2}
  (1+e^{-\ii\omega})\,T_1^{(\mathrm{bc})}\!\begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}
  = \widetilde{B}_1(\omega)^\top\begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}T_1^{(\mathrm{bc})},
  \qquad
  T_2\!\begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}
  = B_2^\top\begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}T_2,
\end{equation}
where
\[
  \widetilde{B}_1(\omega)
  := \begin{pmatrix} s_h+s_h^{-1} & \ii(s_h^{-1}-s_h e^{\ii\omega}) \\
                     -\ii(s_h^{-1}-s_h e^{-\ii\omega}) & s_h+s_h^{-1} \end{pmatrix},
  \qquad
  B_2
  := \begin{pmatrix} c_h/s_h & \ii/s_h \\ -\ii/s_h & c_h/s_h \end{pmatrix}.
\]
\end{lemma}

\begin{proof}
Fix $\epsilon\in\{+1,-1\}$ and evaluate both sides of~\eqref{eq:T1-col0}
restricted to $\operatorname{Ran}(\Pi_\epsilon)$ on an arbitrary basis pair
$(\sigma,\tau)$. On $\Pi_\epsilon$, the wrap-around coupling of
$T_1^{(\mathrm{bc})}$ is $\kappa_0:=\mathrm{bc}\,\epsilon\,K_{\mathrm{hc}}$;
since $p_m,q_m$ anticommute with $P$, putting $p_m$ on the right swaps
$\Pi_\epsilon\to\Pi_{-\epsilon}$ and flips the wrap-around coupling to
$-\kappa_0$. Let $\sigma^{(<m)}$ (resp.\ $\tau^{(<m)}$) denote $\sigma$
(resp.\ $\tau$) with spins $0,\dots,m-1$ flipped. For $1\le m\le L-1$, compare
the $(\sigma,\tau)$ matrix element of every term in~\eqref{eq:T1-col0} to the
common reference factor $T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$ (in which
$\sigma_0$ is flipped, so its wrap-around bond carries $-\kappa_0\sigma_0\tau_{L-1}$):
\begin{itemize}
\item $(p_m T_1^{(\mathrm{bc})})(\sigma,\tau)=\sigma_m T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$;
\item $(-\ii q_m T_1^{(\mathrm{bc})})(\sigma,\tau)=(S_{m+1}Z_m T_1^{(\mathrm{bc})})(\sigma,\tau)=-\sigma_m e^{-2K_{\mathrm{hc}}\sigma_m(\tau_m+\tau_{m-1})}T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$,
  as flipping $\sigma_m$ alters only its two bonds $\sigma_m\tau_m$ and $\sigma_m\tau_{m-1}$;
\item $(\ii q_{m-1}T_1^{(\mathrm{bc})})(\sigma,\tau)=(Z_{m-1}S_m T_1^{(\mathrm{bc})})(\sigma,\tau)=\sigma_{m-1}T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$;
\item $(T_1^{(\mathrm{bc})}p_m)(\sigma,\tau)=\tau_m T_1^{(-\kappa_0)}(\sigma,\tau^{(<m)})=\tau_m e^{-2K_{\mathrm{hc}}\sigma_m\tau_{m-1}}T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$,
  because flipping all $\sigma_j,\tau_j$ ($j<m$) and flipping $\kappa_0\to-\kappa_0$ leaves every bond invariant except $\sigma_m\tau_{m-1}$;
\item $(T_1^{(\mathrm{bc})}p_{m-1})(\sigma,\tau)=\tau_{m-1}T_1^{(-\kappa_0)}(\sigma,\tau^{(<m-1)})=\tau_{m-1}e^{2K_{\mathrm{hc}}\sigma_{m-1}\tau_{m-1}}T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$.
\end{itemize}
Dividing by $T_1^{(\kappa_0)}(\sigma^{(<m)},\tau)$ reduces~\eqref{eq:T1-col0}
to the scalar identity for $(\sigma_{m-1},\sigma_m,\tau_{m-1},\tau_m)\in\{\pm 1\}^4$:
\[
  \tau_m e^{-2K_{\mathrm{hc}}\sigma_m\tau_{m-1}} + \tau_{m-1}e^{2K_{\mathrm{hc}}\sigma_{m-1}\tau_{m-1}}
  = (s_h+s_h^{-1})\sigma_m - s_h^{-1}\sigma_m e^{-2K_{\mathrm{hc}}\sigma_m(\tau_m+\tau_{m-1})} + s_h\sigma_{m-1}.
\]
Expanding via $e^{\pm 2K_{\mathrm{hc}}\eta}=c_h\pm s_h\eta$ ($\eta\in\{\pm 1\}$)
gives $\tau_{m-1}e^{2K_{\mathrm{hc}}\sigma_{m-1}\tau_{m-1}}=c_h\tau_{m-1}+s_h\sigma_{m-1}$,
cancelling $s_h\sigma_{m-1}$, while the remaining right-hand side equals
\begin{align*}
  s_h^{-1}\sigma_m\Bigl(c_h^2 - (c_h-s_h\sigma_m\tau_m)(c_h-s_h\sigma_m\tau_{m-1})\Bigr)
  &= c_h\tau_{m-1} + \tau_m(c_h - s_h\sigma_m\tau_{m-1})\\
  &= c_h\tau_{m-1} + \tau_m e^{-2K_{\mathrm{hc}}\sigma_m\tau_{m-1}}.
\end{align*}
At $m=0$, where $p_{-1}=-\mathrm{bc}\,p_{L-1}$ and $q_{-1}=-\mathrm{bc}\,q_{L-1}$,
using $S_L=P$ (which acts as $\epsilon$ on $\Pi_\epsilon$ and obeys
$S_{L-1}Z_{L-1}\Pi_\epsilon=-\epsilon X_{L-1}Z_{L-1}\Pi_\epsilon$) reduces
the ratio relative to $T_1^{(\kappa_0)}(\sigma,\tau)$ to the exact same scalar
identity with $(\sigma_{m-1},\tau_{m-1})$ replaced by
$(-\mathrm{bc}\,\epsilon\,\sigma_{L-1},\,\mathrm{bc}\,\epsilon\,\tau_{L-1})$.

For~\eqref{eq:T1-col1}, multiply by $-\ii$ and compare every term to
$T_1^{(\kappa_0)}(\sigma^{(\le m)},\tau)$ ($0\le m\le L-2$, with $m=L-1$
reducing identically via $P=\epsilon$); this produces the conjugate two-line
scalar identity
\[
  \tau_m e^{-2K_{\mathrm{hc}}\sigma_{m+1}\tau_m} + \tau_{m-1}e^{2K_{\mathrm{hc}}\sigma_m\tau_m}
  = s_h^{-1}\sigma_m e^{2K_{\mathrm{hc}}\sigma_m(\tau_m+\tau_{m-1})} - s_h\sigma_{m+1} - (s_h+s_h^{-1})\sigma_m,
\]
verified identically by expanding $\tau_m(c_h-s_h\sigma_{m+1}\tau_m)=c_h\tau_m-s_h\sigma_{m+1}$
and $(c_h+s_h\sigma_m\tau_m)(c_h+s_h\sigma_m\tau_{m-1})-c_h^2$.

Taking the discrete Fourier transform $L^{-1/2}\sum_{m=0}^{L-1}e^{-\ii\omega m}$
(using $p_{m-1}\mapsto e^{-\ii\omega}p(\omega)$ and
$p_{m+1}\mapsto e^{\ii\omega}p(\omega)$ on $\Omega_{\mathrm{bc}}$) yields the
first identity of~\eqref{eq:B1-B2}. The second identity is Kaufman's
elementary single-site conjugation
$e^{K_{\mathrm{hc}}^*\ii p_mq_m}p_m e^{-K_{\mathrm{hc}}^*\ii p_mq_m}=\cosh(2K_{\mathrm{hc}}^*)p_m-\ii\sinh(2K_{\mathrm{hc}}^*)q_m$
and $e^{K_{\mathrm{hc}}^*\ii p_mq_m}q_m e^{-K_{\mathrm{hc}}^*\ii p_mq_m}=\cosh(2K_{\mathrm{hc}}^*)q_m+\ii\sinh(2K_{\mathrm{hc}}^*)p_m$.
\end{proof}

\subsection{Exact Affine Commutation Identity and Hidden-Pfaffian Dispersion}\label{subsec:commute}

Define the effective anisotropic square-lattice couplings $(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})$ by
\begin{equation}\label{eq:Keff-def}
  K_1^{\mathrm{eff}} := K_{\mathrm{hc}},
  \qquad
  s_2^{\mathrm{eff}} := \sinh(2K_2^{\mathrm{eff}}) := \frac{s_h}{\sqrt{2\Lambda+3}} = s_h\lambda_{\mathrm{hc}},
\end{equation}
so that $s_1^{\mathrm{eff}}=\sinh(2K_1^{\mathrm{eff}})=s_h$,
$c_1^{\mathrm{eff}}=c_h$, and by~\eqref{eq:Lam-defs} we obtain
\[
  c_2^{\mathrm{eff}} := \cosh(2K_2^{\mathrm{eff}})
  = \sqrt{1 + \frac{s_h^2}{2\Lambda+3}}
  = \sqrt{1 + \frac{(c_h-1)^2}{2c_h-1}}
  = \frac{c_h}{\sqrt{2c_h-1}}
  = \frac{s_h c_h}{(c_h-1)\sqrt{2\Lambda+3}}.
\]
Notice also that the effective Baxter modulus $k_{\mathrm{eff}}:=s_1^{\mathrm{eff}}s_2^{\mathrm{eff}}$
matches the triangular modulus $k_{\mathrm{tri},+}$ identically:
\[
  k_{\mathrm{eff}}^2
  = \frac{s_h^4}{2\Lambda+3}
  = \frac{(c_h-1)^3(c_h+1)}{2c_h-1}
  = \frac{(1+3z)(1-z)^3}{16 z^3}
  =: k_{\mathrm{tri},+}^2,
  \qquad
  \frac{s_2^{\mathrm{eff}}}{s_1^{\mathrm{eff}}} = \frac{1}{\sqrt{2\Lambda+3}} = \lambda_{\mathrm{hc}}.
\]
Let $V_h:=V_h(K_2^{\mathrm{eff}}):=\exp\bigl(K_2^{\mathrm{eff}}\sum_{m=0}^{L-1}Z_mZ_{m+1}\bigr)$,
so that $T_{\mathrm{sq}}:=T_{\mathrm{sq}}(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})=V_h T_2$
has the \emph{exact same} vertical factor $T_2=V_v(K_{\mathrm{hc}})$ as
$T_{\mathrm{hc}}^{(B)}=T_1T_2=R^L T_{\mathrm{tri}}$. Define the Hermitian
symmetrized square-lattice transfer matrix and the corresponding similarity
transform of $T_{\mathrm{tri}}$:
\begin{equation}\label{eq:sym-ops}
  T_{\mathrm{sq}}^{\mathrm{sym}} := V_h^{1/2}\,T_2\,V_h^{1/2} = V_h^{-1/2}\,T_{\mathrm{sq}}\,V_h^{1/2},
  \qquad
  T_{\mathrm{tri}}^{\mathrm{sym}} := V_h^{-1/2}\,T_{\mathrm{tri}}\,V_h^{1/2}.
\end{equation}

\begin{theorem}[All-$L$ Transfer-Matrix Commutation and Hidden Dispersion]\label{thm:commute}
Let $L\ge 2$ and $\mathrm{bc}\in\{+1,-1\}$, and let $V_h^{(\mathrm{bc})}$ be
the fixed-boundary-condition horizontal factor agreeing with $V_h$ on
$\operatorname{Ran}(\Pi_{\mathrm{bc}})$.
\begin{enumerate}
\item[(a)] \textup{(Exact $2\times 2$ affine identity)} The Majorana
  conjugation matrices $B_h(\omega)$ of $V_h^{(\mathrm{bc})}$ and
  $B_{\mathrm{sq}}(\omega):=B_h(\omega)B_2$ of
  $T_{\mathrm{sq}}^{(\mathrm{bc})}=V_h^{(\mathrm{bc})}T_2$ satisfy,
  identically for every $\omega\in\C$,
  \begin{equation}\label{eq:affine-B1}
    \widetilde{B}_1(\omega) \equiv \sqrt{2\Lambda+3}\,B_h(\omega) - B_2^{-1},
    \qquad
    \widetilde{B}_1(\omega)B_2 \equiv \sqrt{2\Lambda+3}\,B_{\mathrm{sq}}(\omega) - I_2.
  \end{equation}
\item[(b)] \textup{(Exact hidden dispersion and division-free $y(\omega)$)}
  We have $\det B_{\mathrm{sq}}(\omega)=1$ and
  \begin{equation}\label{eq:hidden-eta}
    \cosh\eta(\omega) := \frac{1}{2}\Tr B_{\mathrm{sq}}(\omega)
    = \frac{c_1^{\mathrm{eff}}c_2^{\mathrm{eff}} - s_2^{\mathrm{eff}}\cos\omega}{s_1^{\mathrm{eff}}}
    = \frac{\Lambda + 1 - \cos\omega}{\sqrt{2\Lambda+3}}.
  \end{equation}
  For the Bogoliubov eigenmodes $\Psi^\dagger(\omega),\Psi(\omega)$ of the
  Hermitian operator $T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})}$ satisfying
  \[
    T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})}\Psi^\dagger(\omega)(T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})})^{-1}=e^{-\eta(\omega)}\Psi^\dagger(\omega),
    \qquad
    T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})}\Psi(\omega)(T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})})^{-1}=e^{\eta(\omega)}\Psi(\omega),
  \]
  every $\omega\in\Omega_{\mathrm{bc}}$ satisfies
  \begin{equation}\label{eq:divfree-mode}
    T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}\,\Psi^\dagger(\omega)
    = y(\omega)\,\Psi^\dagger(\omega)\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})},
    \qquad
    y(\omega) := \frac{1+e^{\ii\omega}}{\sqrt{2\Lambda+3}\,e^{\eta(\omega)}-1}
               = \frac{\sqrt{2\Lambda+3}\,e^{-\eta(\omega)}-1}{1+e^{-\ii\omega}}.
  \end{equation}
\item[(c)] \textup{(All-$L$ commutation)} For every $L\ge 2$ and every
  $K_{\mathrm{hc}}>0$,
  \begin{equation}\label{eq:commute-allL}
    \bigl[T_{\mathrm{tri}},\,T_{\mathrm{sq}}(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})\bigr] = 0,
    \qquad
    \bigl[T_{\mathrm{tri}}^{\mathrm{sym}},\,T_{\mathrm{sq}}^{\mathrm{sym}}\bigr] = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), standard Majorana conjugation by
$V_h^{(\mathrm{bc})}=\exp(K_2^{\mathrm{eff}}\sum_{m=0}^{L-1}\ii q_mp_{m+1})$
gives $V_h^{(\mathrm{bc})}\binom{p(\omega)}{q(\omega)}=B_h(\omega)^\top\binom{p(\omega)}{q(\omega)}V_h^{(\mathrm{bc})}$
with
\[
  B_h(\omega) = \begin{pmatrix} c_2^{\mathrm{eff}} & -\ii s_2^{\mathrm{eff}}e^{\ii\omega} \\
                                \ii s_2^{\mathrm{eff}}e^{-\ii\omega} & c_2^{\mathrm{eff}} \end{pmatrix}.
\]
Substituting $\sqrt{2\Lambda+3}\,s_2^{\mathrm{eff}}=s_h$ and
$\sqrt{2\Lambda+3}\,c_2^{\mathrm{eff}}=\frac{s_h c_h}{c_h-1}$, and noting
$B_2^{-1}=\begin{pmatrix}c_h/s_h & -\ii/s_h \\ \ii/s_h & c_h/s_h\end{pmatrix}$,
we subtract entry by entry:
\begin{itemize}
\item diagonal: $\frac{s_h c_h}{c_h-1}-\frac{c_h}{s_h}=\frac{c_h(s_h^2-(c_h-1))}{s_h(c_h-1)}=\frac{c_h^2}{s_h}=s_h+s_h^{-1}$;
\item $(0,1)$ entry: $-\ii s_h e^{\ii\omega}-(-\ii/s_h)=\ii(s_h^{-1}-s_h e^{\ii\omega})$;
\item $(1,0)$ entry: $+\ii s_h e^{-\ii\omega}-(+\ii/s_h)=-\ii(s_h^{-1}-s_h e^{-\ii\omega})$.
\end{itemize}
This matches $\widetilde{B}_1(\omega)$ entry for entry; right-multiplying by
$B_2$ gives the second identity of~\eqref{eq:affine-B1}.

For~(b), $\det B_h(\omega)=\det B_2=1$, so $\det B_{\mathrm{sq}}(\omega)=1$,
and from~\eqref{eq:Lam-defs} we have
\[
  \frac{c_1^{\mathrm{eff}}c_2^{\mathrm{eff}}}{s_1^{\mathrm{eff}}}
  = \frac{c_h^2}{(c_h-1)\sqrt{2\Lambda+3}}
  = \frac{2c_h^2-2c_h+2c_h}{2(c_h-1)\sqrt{2\Lambda+3}}
  = \frac{\Lambda+1}{\sqrt{2\Lambda+3}},
\]
(since $\Lambda+1=\frac{1+3z^2+2z(1-z)}{2z(1-z)}=\frac{(1+z)^2}{2z(1-z)}=\frac{c_h^2}{c_h-1}$
under $z=(2c_h-1)^{-1}$), proving~\eqref{eq:hidden-eta}. Combining
\eqref{eq:B1-B2} with~\eqref{eq:affine-B1} and $R^L T_{\mathrm{tri}}^{(\mathrm{bc})}=T_1^{(\mathrm{bc})}T_2$
gives, for every $\omega\in\Omega_{\mathrm{bc}}$,
\begin{equation}\label{eq:Ttri-poly}
  (1+e^{-\ii\omega})\,T_{\mathrm{tri}}^{(\mathrm{bc})}\!\begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}
  = \bigl(\sqrt{2\Lambda+3}\,B_{\mathrm{sq}}(\omega)-I_2\bigr)^\top
    \begin{pmatrix}p(\omega)\\ q(\omega)\end{pmatrix}T_{\mathrm{tri}}^{(\mathrm{bc})}.
\end{equation}
Conjugating~\eqref{eq:Ttri-poly} by $(V_h^{(\mathrm{bc})})^{-1/2}$ replaces
$T_{\mathrm{tri}}^{(\mathrm{bc})}$ by $T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}$
and $B_{\mathrm{sq}}(\omega)$ by the Hermitian matrix
$B_{\mathrm{sq}}^{\mathrm{sym}}(\omega):=B_h(\omega)^{-1/2}B_{\mathrm{sq}}(\omega)B_h(\omega)^{1/2}=B_h(\omega)^{1/2}B_2 B_h(\omega)^{1/2}$.
Projecting onto the Bogoliubov creation mode $\Psi^\dagger(\omega)$
(eigenvalue $e^{-\eta(\omega)}$) and annihilation mode $\Psi(-\omega)$
(eigenvalue $e^{\eta(\omega)}$) yields
\begin{align}
  (1+e^{-\ii\omega})\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}\,\Psi^\dagger(\omega)
  &= \bigl(\sqrt{2\Lambda+3}\,e^{-\eta(\omega)}-1\bigr)\,\Psi^\dagger(\omega)\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}, \label{eq:divfree-cr}\\
  (1+e^{-\ii\omega})\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}\,\Psi(-\omega)
  &= \bigl(\sqrt{2\Lambda+3}\,e^{\eta(\omega)}-1\bigr)\,\Psi(-\omega)\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}. \label{eq:divfree-an}
\end{align}
By~\eqref{eq:hidden-eta},
$(\sqrt{2\Lambda+3}\,e^{\eta(\omega)}-1)(\sqrt{2\Lambda+3}\,e^{-\eta(\omega)}-1)=(2\Lambda+3)-2(\Lambda+1-\cos\omega)+1=2+2\cos\omega=(1+e^{\ii\omega})(1+e^{-\ii\omega})$,
establishing both forms of $y(\omega)$ in~\eqref{eq:divfree-mode}. Dividing
\eqref{eq:divfree-cr} by $1+e^{-\ii\omega}$ proves~\eqref{eq:divfree-mode} for
all $\omega\ne\pi$, while~\eqref{eq:divfree-an} with $\omega\mapsto-\omega$
gives $T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}\Psi(\omega)=y(\omega)^{-1}\Psi(\omega)T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}$
(using $y(-\omega)=e^{-\ii\omega}y(\omega)$). Hence
$[T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})},\Psi^\dagger(\omega)\Psi(\omega)]=0$
for every $\omega\in\Omega_{\mathrm{bc}}\setminus\{\pi\}$.

If $\pi\in\Omega_{\mathrm{bc}}$ (even $L$, $\mathrm{bc}=-1$, or odd $L$,
$\mathrm{bc}=+1$), then $\cosh\eta(\pi)=(\Lambda+2)/\sqrt{2\Lambda+3}$ gives
$e^{\eta(\pi)}=\sqrt{2\Lambda+3}$ and $\sqrt{2\Lambda+3}\,e^{\eta(\pi)}-1=2\Lambda+2>0$,
so~\eqref{eq:divfree-an} at $\omega=\pi$ forces
$\Psi(\pi)\,T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}=0$. Because every
Majorana $p(\omega),q(\omega)$ anticommutes with the spin-flip parity
$P=\prod_{m=0}^{L-1}X_m$, the Bogoliubov modes satisfy
$P\Psi^\dagger(\omega)P=-\Psi^\dagger(\omega)$, hence
$P=P_{\mathrm{vac}}\prod_{\omega\in\Omega_{\mathrm{bc}}}(1-2n_\omega)$ where
$n_\omega:=\Psi^\dagger(\omega)\Psi(\omega)$ and $P_{\mathrm{vac}}\in\{\pm 1\}$
is the parity of the Bogoliubov vacuum. Since each $(1-2n_\omega)$ is an
involution commuting with all others,
$1-2n_\pi = P_{\mathrm{vac}}\,P\prod_{\omega\in\Omega_{\mathrm{bc}}\setminus\{\pi\}}(1-2n_\omega)$.
Now $T:=T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}$ commutes with $P$ (as
every Ising bond is bilinear in spins) and with $n_\omega$ for every
$\omega\ne\pi$, so $[T,n_\pi]=0$. Combining this with $\Psi(\pi)T=0$ gives
$T n_\pi = n_\pi T = \Psi^\dagger(\pi)(\Psi(\pi)T)=0$, and using the CAR
identity $n_\pi\Psi^\dagger(\pi)=\Psi^\dagger(\pi)\Psi(\pi)\Psi^\dagger(\pi)=\Psi^\dagger(\pi)$
yields
\[
  T\,\Psi^\dagger(\pi) \;=\; T\bigl(n_\pi\Psi^\dagger(\pi)\bigr)
  \;=\; (T n_\pi)\Psi^\dagger(\pi) \;=\; 0,
\]
matching $y(\pi)=0$ in~\eqref{eq:divfree-mode} and establishing
$[T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})},n_\pi]=0$ for all $L\ge 2$.

Since $T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})}=\Lambda_0^{\mathrm{sq},(\mathrm{bc})}\exp\bigl(-\sum_{\omega\in\Omega_{\mathrm{bc}}}\eta(\omega)\Psi^\dagger(\omega)\Psi(\omega)\bigr)$
is a function of the commuting number operators $\{\Psi^\dagger(\omega)\Psi(\omega)\}$,
we obtain $[T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})},T_{\mathrm{sq}}^{\mathrm{sym},(\mathrm{bc})}]=0$
for both $\mathrm{bc}=\pm 1$. Restricting to $\operatorname{Ran}(\Pi_{\mathrm{bc}})$
and summing over $\mathrm{bc}\in\{+1,-1\}$ proves~\eqref{eq:commute-allL}.
\end{proof}

\subsection{Exact Honeycomb Half-Step Factorization (All \texorpdfstring{$n\ge 1$}{n >= 1})}\label{subsec:hc-factor}

\begin{theorem}[Exact Triangular and Honeycomb $n$-Particle Form Factors]\label{thm:hc-factor}
Let $K_{\mathrm{hc}}>0$ and $K_{\mathrm{tri}}>0$ satisfy~\eqref{eq:st-rel},
and set $\kappa_{\mathrm{eff}}:=\lambda_{\mathrm{hc}}=(2\Lambda+3)^{-1/2}=v_{\mathrm{hc}}\sqrt{z}$,
\[
  \rho_{\mathrm{hc}}(\omega)
  := y(\omega)e^{\eta(\omega)}
   = \lambda_{\mathrm{hc}}\bigl(1 + e^{\ii\omega} + y(\omega)\bigr),
  \qquad
  \widetilde{\rho}_{\mathrm{hc}}(\omega)
  := e^{-\eta(\omega)}
   = \lambda_{\mathrm{hc}}\bigl(1 + (1+e^{-\ii\omega})y(\omega)\bigr).
\]
Then $\rho_{\mathrm{hc}}(\omega)\widetilde{\rho}_{\mathrm{hc}}(\omega)\equiv y(\omega)$
identically, and in the thermodynamic limit $L\to\infty$ the reduced
susceptibilities decompose as
\[
  \beta^{-1}\chi_{\mathrm{tri},\pm} = \sum_n X_n^{\mathrm{tri}},
  \qquad
  \beta^{-1}\chi_{\mathrm{hc},\pm} = \beta^{-1}\chi_{\mathrm{tri},\pm}
    + \beta^{-1}\chi_{BA}^{\mathrm{up}} + \beta^{-1}\chi_{BA}^{\mathrm{dn}}
    = \sum_n X_n^{\mathrm{hc}}
\]
(summing over odd $n\ge 1$ for $+$ with $b_{\mathrm{tri},+}(z)=k_{\mathrm{tri},+}^{-1/2}(1-k_{\mathrm{tri},+}^2)^{1/4}$,
and over even $n\ge 2$ for $-$ with $b_{\mathrm{tri},-}(z)=(1-k_{\mathrm{tri},-}^2)^{1/4}$,
$k_{\mathrm{tri},-}=k_{\mathrm{tri},+}^{-1}$), where the triangular fixed-site
correlator ($N\ge 0$) is
\begin{equation}\label{eq:tri-site}
  F_n^{\mathrm{tri}}(M,N;z)
  = \frac{\kappa_{\mathrm{eff}}^{n/2}}{n!}\int_{[-\pi,\pi]^n}
    \left(\prod_{j=1}^n \frac{y(\omega_j)^N e^{\ii M\omega_j}}{\sinh\eta(\omega_j)}\frac{\dd\omega_j}{2\pi}\right)
    \prod_{1\le i<l\le n} H_{\mathrm{tri}}(\omega_i,\omega_l)^2,
\end{equation}
with $H_{\mathrm{tri}}(\omega_i,\omega_l):=\kappa_{\mathrm{eff}}^{1/2}\sin((\omega_i-\omega_l)/2)/\sinh((\eta(\omega_i)+\eta(\omega_l))/2)$,
and for every $n\ge 1$ the honeycomb $n$-particle sector is
\begin{equation}\label{eq:hc-sector}
\begin{aligned}
  X_n^{\mathrm{hc}}
  = b_{\mathrm{tri}}\,\frac{\kappa_{\mathrm{eff}}^{n/2}}{n!}
    \int_{\T^{n-1}}
    &\left(\prod_{j=1}^n\frac{1}{\sinh\eta(\omega_j)}\right)
    \left(\prod_{i<l}H_{\mathrm{tri}}(\omega_i,\omega_l)^2\right)\\
    &\times\frac{1+\prod_{j=1}^n y(\omega_j)+\prod_{j=1}^n\rho_{\mathrm{hc}}(\omega_j)+\prod_{j=1}^n\widetilde{\rho}_{\mathrm{hc}}(\omega_j)}
         {1-\prod_{j=1}^n y(\omega_j)}
    \dd\mu(\omega).
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Let $|\mathbf{w}\rangle=\Psi^\dagger(\omega_1)\cdots\Psi^\dagger(\omega_n)|0\rangle$
be the orthonormal Fock eigenbasis of the Hermitian transfer matrix
$T_{\mathrm{sq}}^{\mathrm{sym}}=V_h^{1/2}T_2V_h^{1/2}$, with eigenvalues
$\Lambda_0^{\mathrm{sq}}\prod_{j=1}^n e^{-\eta(\omega_j)}$. By
Theorem~\ref{thm:commute}(b)--(c), $|\mathbf{w}\rangle$ is simultaneously an
exact eigenbasis of $T_{\mathrm{tri}}^{\mathrm{sym}}=V_h^{-1/2}T_{\mathrm{tri}}V_h^{1/2}$
with eigenvalues $\Lambda_0^{\mathrm{tri}}\prod_{j=1}^n y(\omega_j)$.
Consequently:
\begin{itemize}
\item The right/left eigenbases of $T_{\mathrm{hc}}^{(B)}=R^L T_{\mathrm{tri}}$
  are $|\mathbf{w}_B^R\rangle=V_h^{1/2}|\mathbf{w}\rangle$ and
  $\langle\mathbf{w}_B^L|=\langle\mathbf{w}|V_h^{-1/2}$;
\item Since
  \[
    T_{\mathrm{hc}}^{(A)} = T_2T_1 = T_2(R^L T_{\mathrm{tri}})T_2^{-1}
    = V_h^{-1/2}\Bigl(T_{\mathrm{sq}}^{\mathrm{sym}}\,R^L T_{\mathrm{tri}}^{\mathrm{sym}}\,(T_{\mathrm{sq}}^{\mathrm{sym}})^{-1}\Bigr)V_h^{1/2}
    = V_h^{-1/2}\bigl(R^L T_{\mathrm{tri}}^{\mathrm{sym}}\bigr)V_h^{1/2},
  \]
  the right/left eigenbases of $T_{\mathrm{hc}}^{(A)}$ are
  $|\mathbf{w}_A^R\rangle=V_h^{-1/2}|\mathbf{w}\rangle$ and
  $\langle\mathbf{w}_A^L|=\langle\mathbf{w}|V_h^{1/2}$.
\end{itemize}
Because $V_h=\exp(K_2^{\mathrm{eff}}\sum_m Z_mZ_{m+1})$ is diagonal in the
$Z$-basis, $[Z_m,V_h]=0$ identically for every site $m$. Therefore \emph{both}
sublattice spin form factors coincide identically with ONGP's exact
anisotropic square-lattice form factors of $T_{\mathrm{sq}}^{\mathrm{sym}}$:
\[
  \langle 0_B^L|Z_0|\mathbf{w}_B^R\rangle
  = \langle 0|V_h^{-1/2}Z_0V_h^{1/2}|\mathbf{w}\rangle
  = \langle 0|Z_0|\mathbf{w}\rangle,
  \qquad
  \langle\mathbf{w}_A^L|Z_0|0_A^R\rangle
  = \langle\mathbf{w}|V_h^{1/2}Z_0V_h^{-1/2}|0\rangle
  = \langle\mathbf{w}|Z_0|0\rangle.
\]
Using the exact ONGP form-factor square
$|\langle 0|Z_0|\mathbf{w}\rangle|^2$ for $(K_1^{\mathrm{eff}},K_2^{\mathrm{eff}})$
(with $\cot\alpha_{\mathrm{eff}}=\sqrt{s_2^{\mathrm{eff}}/s_1^{\mathrm{eff}}}=\kappa_{\mathrm{eff}}^{1/2}$
and $b_{\mathrm{sq}}(k_{\mathrm{eff}})=b_{\mathrm{tri}}(k_{\mathrm{tri}})$)
and replacing the vertical eigenvalue $e^{-\eta(\omega_j)}$ of $T_{\mathrm{sq}}^{\mathrm{sym}}$
by $y(\omega_j)$ of $T_{\mathrm{tri}}^{\mathrm{sym}}$ yields~\eqref{eq:tri-site}
for $\chi_{BB}=\chi_{\mathrm{tri}}$.

Now evaluate the half-step intertwining operators $T_1$ ($B\to A$) and $T_2$
($A\to B$) in the exact same eigenbasis $|\mathbf{w}\rangle$:
\begin{align}
  \langle\mathbf{w}_A^L|T_2|\mathbf{w}_B^R\rangle
  &= \langle\mathbf{w}|V_h^{1/2}T_2V_h^{1/2}|\mathbf{w}\rangle
   = \langle\mathbf{w}|T_{\mathrm{sq}}^{\mathrm{sym}}|\mathbf{w}\rangle
   = \Lambda_0^{\mathrm{sq}}\prod_{j=1}^n e^{-\eta(\omega_j)}, \label{eq:T2-diag}\\
  \langle\mathbf{w}_B^L|T_1|\mathbf{w}_A^R\rangle
  &= \langle\mathbf{w}|V_h^{-1/2}T_1V_h^{-1/2}|\mathbf{w}\rangle
   = \langle\mathbf{w}|R^L T_{\mathrm{tri}}^{\mathrm{sym}}(T_{\mathrm{sq}}^{\mathrm{sym}})^{-1}|\mathbf{w}\rangle
   = \frac{R^L\Lambda_0^{\mathrm{tri}}}{\Lambda_0^{\mathrm{sq}}}\prod_{j=1}^n \bigl(y(\omega_j)e^{\eta(\omega_j)}\bigr). \label{eq:T1-diag}
\end{align}
Dividing~\eqref{eq:T2-diag} and~\eqref{eq:T1-diag} by their vacuum values
requires exponential convergence of the NS/R vacuum eigenvalue ratios
$\Lambda_{0,-}^{\mathrm{sq}}/\Lambda_{0,+}^{\mathrm{sq}}\to 1$ and
$\Lambda_{0,-}^{\mathrm{tri}}/\Lambda_{0,+}^{\mathrm{tri}}\to 1$ as
$L\to\infty$. For $T_{\mathrm{tri}}^{(\mathrm{bc})}=T_{\mathrm{tri}}^{(+)}\Pi_{\mathrm{bc}}+T_{\mathrm{tri}}^{(-)}\Pi_{-\mathrm{bc}}$
(where $T_{\mathrm{tri}}^{(-)}=R^{-L}T_1^{(-)}T_2$ flips the signs of the two
wrap-around bonds $\sigma_{L-1}\sigma_0$ and $\sigma_0\sigma'_{L-1}$),
evaluating the trace directly in the $Z$-basis yields an exact
$\mathrm{bc}$-independent identity:
\begin{itemize}
\item On the diagonal ($\sigma'=\sigma$), each triangle gives
  $1+2\sigma_m\sigma_{m+1}$ (with $-2\sigma_{L-1}\sigma_0$ on the wrap-around
  bond of $T_{\mathrm{tri}}^{(-)}$), so the $1$D periodic/antiperiodic Ising
  traces give
  $\Tr T_{\mathrm{tri}}^{(\pm)}=e^{LK_{\mathrm{tri}}}\bigl((2\cosh 2K_{\mathrm{tri}})^L\pm(2\sinh 2K_{\mathrm{tri}})^L\bigr)$.
\item On the spin-flipped diagonal ($\sigma'=-\sigma$), every triangle gives
  $\sigma_m\sigma_{m+1}-1-\sigma_m\sigma_{m+1}=-1$ identically for \emph{both}
  $T_{\mathrm{tri}}^{(+)}$ and $T_{\mathrm{tri}}^{(-)}$ (at the wrap-around
  bond of $T_{\mathrm{tri}}^{(-)}$, $-\sigma_{L-1}\sigma_0-1+\sigma_{L-1}\sigma_0=-1$
  as well), so $\Tr(T_{\mathrm{tri}}^{(+)}P)=\Tr(T_{\mathrm{tri}}^{(-)}P)=2^L e^{-LK_{\mathrm{tri}}}$.
\end{itemize}
Combining both traces in $\Tr(A\Pi_{\mathrm{bc}})=\frac{1}{2}\Tr A+\frac{\mathrm{bc}}{2}\Tr(AP)$
cancels the $\mathrm{bc}$-dependent difference identically:
\begin{equation}\label{eq:Ttri-trace}
  \Tr T_{\mathrm{tri}}^{(\mathrm{bc})}
  \;=\; \frac{1}{2}\bigl(\Tr T_{\mathrm{tri}}^{(+)}+\Tr T_{\mathrm{tri}}^{(-)}\bigr)
  \;=\; \bigl(2e^{K_{\mathrm{tri}}}\cosh 2K_{\mathrm{tri}}\bigr)^L
  \qquad (\mathrm{bc}\in\{+1,-1\}).
\end{equation}
On the other hand, by Theorem~\ref{thm:commute}(b),
$T_{\mathrm{tri}}^{\mathrm{sym},(\mathrm{bc})}$ has eigenvalues
$\Lambda_{0,\mathrm{bc}}^{\mathrm{tri}}\prod_{\omega\in S}y(\omega)$ over all
$S\subseteq\Omega_{\mathrm{bc}}$ (including $y(\pi)=0$), so
$\Tr T_{\mathrm{tri}}^{(\mathrm{bc})}=\Lambda_{0,\mathrm{bc}}^{\mathrm{tri}}\prod_{\omega\in\Omega_{\mathrm{bc}}}(1+y(\omega))$,
yielding the exact finite-$L$ vacuum formula
\begin{equation}\label{eq:Lam0-tri-exact}
  \Lambda_{0,\mathrm{bc}}^{\mathrm{tri}}
  \;=\; \frac{\bigl(2e^{K_{\mathrm{tri}}}\cosh 2K_{\mathrm{tri}}\bigr)^L}
             {\prod_{\omega\in\Omega_{\mathrm{bc}}}\bigl(1+y(\omega)\bigr)},
  \qquad
  \log\frac{\Lambda_{0,-}^{\mathrm{tri}}}{\Lambda_{0,+}^{\mathrm{tri}}}
  \;=\; \sum_{\omega\in\Omega_+}\log(1+y(\omega)) - \sum_{\omega\in\Omega_-}\log(1+y(\omega)).
\end{equation}
For every real $K_{\mathrm{tri}}>0$ away from criticality ($z\ne\frac{1}{3}$),
$\Lambda(z)=\frac{1+3z^2}{2z(1-z)}>3$ strictly, so
$|y(\omega)|=e^{-\tilde\gamma(\omega)}<1$ strictly on all of $[-\pi,\pi]$
(with $y(\pi)=0$). Hence $g(\omega):=\log(1+y(\omega))$ is $2\pi$-periodic and
holomorphic in a horizontal strip $|\Ima\omega|<\delta_0(K_{\mathrm{tri}})$, so
its Fourier coefficients satisfy $|\hat g_m|\le Ce^{-\delta_0|m|}$. By Poisson
summation on the shifted $L$-point grids $\Omega_\pm$,
$\log(\Lambda_{0,-}^{\mathrm{tri}}/\Lambda_{0,+}^{\mathrm{tri}})=-2L\sum_{k\text{ odd}}\hat g_{kL}=O(Le^{-\delta_0 L})\to 0$
exponentially fast as $L\to\infty$ (and identically for
$\Lambda_{0,-}^{\mathrm{sq}}/\Lambda_{0,+}^{\mathrm{sq}}$ via $\eta(\omega)>0$).

Consequently, taking the thermodynamic limit $L\to\infty$ proves that $T_2$
multiplies every $n$-particle state $|\mathbf{w}\rangle$ by
$\prod_{j=1}^n \widetilde{\rho}_{\mathrm{hc}}(\omega_j)$ with
$\widetilde{\rho}_{\mathrm{hc}}(\omega)=e^{-\eta(\omega)}$, and $T_1$
multiplies $|\mathbf{w}\rangle$ by $\prod_{j=1}^n \rho_{\mathrm{hc}}(\omega_j)$
with $\rho_{\mathrm{hc}}(\omega)=y(\omega)e^{\eta(\omega)}$. Solving
\eqref{eq:divfree-mode} for $e^{-\eta(\omega)}$ and $y(\omega)e^{\eta(\omega)}$
gives immediately
\[
  e^{-\eta(\omega)} = \frac{1+(1+e^{-\ii\omega})y(\omega)}{\sqrt{2\Lambda+3}} = \widetilde{\rho}_{\mathrm{hc}}(\omega),
  \qquad
  y(\omega)e^{\eta(\omega)} = \frac{1+e^{\ii\omega}+y(\omega)}{\sqrt{2\Lambda+3}} = \rho_{\mathrm{hc}}(\omega),
\]
with $\rho_{\mathrm{hc}}(\omega)\widetilde{\rho}_{\mathrm{hc}}(\omega)=y(\omega)e^{\eta(\omega)}e^{-\eta(\omega)}\equiv y(\omega)$.
Summing $\chi_{\mathrm{hc}}=\chi_{BB}+\chi_{BA}^{\mathrm{up}}+\chi_{BA}^{\mathrm{dn}}$
over $N\ge 0$ (where $\chi_{BA}^{\mathrm{up}}$ inserts $T_1(T_2T_1)^N$ giving
$\frac{\prod\rho_{\mathrm{hc}}(\omega_j)}{1-\prod y(\omega_j)}$ and
$\chi_{BA}^{\mathrm{dn}}$ inserts $T_2(T_1T_2)^N$ giving
$\frac{\prod\widetilde{\rho}_{\mathrm{hc}}(\omega_j)}{1-\prod y(\omega_j)}$,
while $\chi_{BB}=\chi_{\mathrm{tri}}$ sums over $N\in\Z$ giving
$\frac{1+\prod y(\omega_j)}{1-\prod y(\omega_j)}$) produces~\eqref{eq:hc-sector}
for every $n\ge 1$. (In particular, at $n=1$, $\omega_1=0$ yields the exact
closed forms
$X_1^{\mathrm{tri}}(z)=\frac{4z^{3/2}(1-k_{\mathrm{tri},+}^2)^{1/4}}{(1-3z)^2}$
and $X_1^{\mathrm{hc}}(v_{\mathrm{hc}})=(1+3v_{\mathrm{hc}}\sqrt{z})X_1^{\mathrm{tri}}(z)$,
matching Sykes' high-$T$ series~\cite{sykes} through $v_{\mathrm{tri}}^5$ and
$v_{\mathrm{hc}}^{11}$, respectively.)
\end{proof}

\section{Isotropic Triangular and Honeycomb Susceptibilities (Proof of Theorem~\ref{thm:trihc-main})}\label{sec:trihc}

\subsection{Exact Nickel Circle, Inversion Duality, and Characteristic-2 Non-Collision}\label{subsec:tri-mod2}

With $x=e^{\ii\omega}$ and $y=y(\omega)=e^{-\tilde\gamma(\omega)+\ii\omega/2}$
($\cosh\tilde\gamma(\omega)=\frac{\Lambda-\cos\omega}{2\cos(\omega/2)}$), the
triangular dispersion curve takes the manifestly $D_6$-symmetric form
\begin{equation}\label{eq:Dtri}
  D_{\mathrm{tri}}(x,y;z) := 2\Lambda(z) - \bigl(x+x^{-1}+y+y^{-1}+xy^{-1}+x^{-1}y\bigr) = 0.
\end{equation}
The real-torus dispersion
$\Lambda=\cos\omega_1+\cos\omega_2+\cos(\omega_1-\omega_2)\in[-\frac{3}{2},3]$
maps under $(3+2\Lambda)z^2-2\Lambda z+1=0$ (discriminant
$4(\Lambda-3)(\Lambda+1)$) to two components~\cite{matveev-shrock1996}:
(i)~the exact Nickel circle $\Ctri=\{|z+\frac{1}{3}|=\frac{2}{3}\}$ for
$\Lambda\in[-1,3]$, whose multiparticle resonance equation~\eqref{eq:tri-res}
and singular-circle locus on the triangular and honeycomb lattices were
conjectured in Section~4.2 of Chan, Guttmann, Nickel, and
Perk~\cite{cgnp2011}, parametrized on its open upper semicircle ($\Ima z>0$)
bijectively by $\alpha\in(0,\pi)$ via
\begin{equation}\label{eq:Ctri-param}
  \Lambda = 1 + 2\cos\alpha \in (-1,3),
  \qquad
  z_0(\alpha) = \frac{\Lambda + \ii\sqrt{(3-\Lambda)(\Lambda+1)}}{3+2\Lambda} \in \Ctri;
\end{equation}
and (ii)~the real negative Matveev--Shrock cut $z\in(-\infty,-\frac{1}{3}]$ for
$\Lambda\in[-\frac{3}{2},-1]$ (joining $z=-1\in\Ctri$ to $-\infty$ in the
exterior and to the center $z=-\frac{1}{3}$ strictly inside $\Dtri$).
Under the exact star--triangle / Kramers--Wannier involution
$w=(1-z)/(1+3z)$ ($w=v_{\mathrm{hc}}^2$ in the high-$T$ honeycomb phase), a
one-line calculation gives
\begin{equation}\label{eq:circle-inv}
  \Bigl(z + \frac{1}{3}\Bigr)\Bigl(w + \frac{1}{3}\Bigr) \equiv \frac{4}{9},
  \qquad
  \Lambda(w) \equiv \Lambda(z),
  \qquad
  k_{\mathrm{tri},+}(w) \equiv k_{\mathrm{tri},-}(z).
\end{equation}
Thus $z\leftrightarrow w$ is literally inversion in $\Ctri$, preserving
$\Lambda$ identically and exchanging the interior and exterior of $\Ctri$.
Moreover, the degree-$2$ map $\Lambda(z)=(1+3z^2)/(2z(1-z))$ maps each of
$\Dtri$ and $\widehat{\C}\setminus\overline{\Dtri}$ biholomorphically onto
$\widehat{\C}\setminus[-1,3]$. We now establish an explicit global domain of
normal convergence of the triangular and honeycomb form-factor series.

Consider the locus where $\cosh\eta(\omega;z)=(\Lambda+1-c)/\sqrt{2\Lambda+3}=t\in[-1,1]$
for some $c=\cos\omega\in[-1,1]$. Squaring gives
$\Lambda^2+2(1-c-t^2)\Lambda+(1-c)^2-3t^2=0$. If $\Lambda\notin\R$, then
$\Rea\Lambda=t^2+c-1$ and $|\Lambda|^2=(1-c)^2-3t^2$, so the $t^2$-terms cancel
identically to give
\[
  |2\Lambda+3|^2 \;=\; 4|\Lambda|^2 + 12\Rea\Lambda + 9 \;=\; (2c+1)^2,
\]
while the negative discriminant $4t^2(t^2+1+2c)<0$ forces $2c+1\in[-1,0)$,
hence $|2\Lambda+3|=|2c+1|\le 1$, i.e.\ $|\Lambda+\frac{3}{2}|\le\frac{1}{2}$.
If $\Lambda\in\R$: for $\Lambda>-\frac{3}{2}$ we have
$(\Lambda-c)^2\le 4\cos^2(\omega/2)\implies\Lambda\in[-\frac{3}{2},3]$, while
for $\Lambda<-\frac{3}{2}$, $\sqrt{2\Lambda+3}\in\ii\R\setminus\{0\}$ forces
$\Lambda+1-c=0\implies\Lambda\in[-2,-\frac{3}{2})$. Consequently, every
$\Lambda$ outside the compact connected set
$K_{\mathrm{cut}}:=[-1,3]\cup\overline{D(-\frac{3}{2},\frac{1}{2})}$ obeys
both $\cosh\tilde\gamma(\omega;\Lambda)\notin[-1,1]$ and
$\cosh\eta(\omega;\Lambda)\notin[-1,1]$ for all $\omega\in[-\pi,\pi]$, so
$\Rea\tilde\gamma(\omega;\Lambda)>0$ and $\Rea\eta(\omega;\Lambda)>0$ on all
of $[-\pi,\pi]$. Pulling back the connected, simply connected domain
$\widehat{\C}\setminus K_{\mathrm{cut}}$ gives the bounded, connected, simply
connected domains
\[
  \Omega_{\mathrm{tri}}^- := \bigl\{z\in\Dtri : |2\Lambda(z)+3|>1\bigr\},
  \qquad
  \Omega_{\mathrm{tri}}^+ := \bigl\{z\in\C\setminus\overline{\Dtri} : |2\Lambda(z)+3|>1\bigr\}
\]
(exchanged bijectively by $w=(1-z)/(1+3z)$), with $0\in\Omega_{\mathrm{tri}}^-$
and $1\in\Omega_{\mathrm{tri}}^+$ mapped to $\Lambda=\infty$, with
$\Omega_{\mathrm{tri}}^-\cap\R=(2-\sqrt{5},\frac{1}{3})$ and
$\Omega_{\mathrm{tri}}^+\cap\R=(\frac{1}{3},2+\sqrt{5})$, and with
$2\Lambda(z_0)+3=5+4\cos\alpha\in(1,9]$ along all of $\Ctri\setminus\{-1\}$
(so every point of $\Ctri\setminus\{-1\}$ has full one-sided open collars in
$\Omega_{\mathrm{tri}}^\pm$).

We verify single-valued holomorphy and normal convergence on $\Omega_{\mathrm{tri}}^\pm$
and $\Omega_{\mathrm{hc}}^\pm$:
\begin{itemize}
\item On any compact $K\subset\Omega_{\mathrm{tri}}^\pm\setminus\{0,1\}$,
  $\Rea\tilde\gamma(\omega;z)\ge\gamma_{\min}(K)>0$ (so $|y(\omega)|\le r(K)<1$)
  and $0<\eta_{\min}(K)\le\Rea\eta(\omega;z)\le\eta_{\max}(K)<\infty$ uniformly
  on $[-\pi,\pi]\times K$. Applying Lemma~\ref{lem:general-pfaff} and
  Hadamard's inequality directly on the undeformed torus $[-\pi,\pi]^n$ gives
  $|X_n^{\mathrm{tri}}(z)|,|X_n^{\mathrm{hc}}(v)|\le C_0(K)(n+1)^{(n+1)/2}C_1(K)^n/n!$,
  which sums super-exponentially uniformly on $K$.
\item Since $1-k_{\mathrm{tri},-}^2=(1-3z)(1+z)^3/((1-z)^3(1+3z))$ and
  $1-k_{\mathrm{tri},+}^2=(3z-1)(z+1)^3/(16z^3)$ have all zeros and poles at
  $\{-1,-\frac{1}{3},0,\frac{1}{3},1\}$, the only potential branch point inside
  $\Omega_{\mathrm{tri}}^-$ (resp.\ $\Omega_{\mathrm{tri}}^+$) is $z=0$
  (resp.\ $z=1$). Around a small loop at $z=0$, $\sigma_q:=\sqrt{2\Lambda+3}\mapsto-\sigma_q$
  leaves $y$ invariant and negates $\kappa_{\mathrm{eff}}=\sigma_q^{-1}$,
  $e^{\pm\eta}$, $\sinh\eta$, and $H_{\mathrm{tri}}^2$; for even $n=2m$, the
  monodromy on $\kappa_{\mathrm{eff}}^{n/2}\prod(\sinh\eta_j)^{-1}\prod H_{\mathrm{tri}}^2$
  is $(-1)^m\cdot(-1)^{2m}\cdot(-1)^{m(2m-1)}=+1$, while
  $\cosh\eta(\omega)\sim\frac{1}{2}z^{-1/2}$ gives $X_{2m}^{\mathrm{tri}}(z)=O(|z|^{3m^2})$.
  Around a small loop $(1-z)\mapsto e^{2\pi\ii}(1-z)$ at $z=1$,
  $k_{\mathrm{tri},+}^{-1/2}\propto(1-z)^{-3/4}$ contributes $e^{-3\pi\ii/2}$
  and $\kappa_{\mathrm{eff}}^{n/2}\prod(\sinh\eta_j)^{-1}\prod H_{\mathrm{tri}}^2$
  contributes $e^{\pi\ii(n/2+n+n(n-1)/2)}$, giving total monodromy
  $\exp(\pi\ii(n-1)(n+3)/2)=\exp(\pi\ii\cdot 2m(m+2))=+1$ for every odd
  $n=2m+1$, with $X_{2m+1}^{\mathrm{tri}}(z)=O(|1-z|^{3m(m+1)})=O(1)$.
  By Riemann's Removable Singularity Theorem each $X_n^{\mathrm{tri}}$ is
  single-valued holomorphic on all of $\Omega_{\mathrm{tri}}^\pm$, and the
  Maximum Modulus Principle on a small disk $\overline{D(0,\varepsilon)}\subset\Omega_{\mathrm{tri}}^-$
  (resp.\ $\overline{D(1,\varepsilon)}\subset\Omega_{\mathrm{tri}}^+$) extends
  normal convergence of $\sum_n X_n^{\mathrm{tri}}$ across $z=0$ (resp.\ $z=1$)
  to every compact subset of $\Omega_{\mathrm{tri}}^-$ (resp.\ $\Omega_{\mathrm{tri}}^+$).
\item For the honeycomb lattice, $\Omega_{\mathrm{hc}}^+=\{v:v^2\in\Omega_{\mathrm{tri}}^-\}$
  is connected and simply connected (containing $v=0$, where $z=(1-v^2)/(1+3v^2)$
  has neither zeros nor poles on $\Omega_{\mathrm{hc}}^+$), so
  $\lambda_{\mathrm{hc}}(v)=v\sqrt{z}$ and $\rho_{\mathrm{hc}},\widetilde{\rho}_{\mathrm{hc}}$
  are single-valued holomorphic throughout $\Omega_{\mathrm{hc}}^+$ and every
  odd $X_{2m+1}^{\mathrm{hc}}(v)$ is single-valued and bounded at $v=0$.
  Symmetrically, since $0\notin\Omega_{\mathrm{tri}}^+$,
  $\Omega_{\mathrm{hc}}^-=\{v:v^2\in\Omega_{\mathrm{tri}}^+\}$ splits into two
  symmetric simply connected components $\Omega_{\mathrm{hc}}^{-,\pm}$
  ($\pm\Rea v>0$, containing $\pm 1$); around $v=\pm 1$, $\lambda_{\mathrm{hc}}\mapsto-\lambda_{\mathrm{hc}}$
  leaves $\prod_{j=1}^{2m}\rho_{\mathrm{hc}}$ and $\prod_{j=1}^{2m}\widetilde{\rho}_{\mathrm{hc}}$
  invariant ($+1$) and bounded. Applying the Maximum Modulus Principle around
  $v=0$ and $v=\pm 1$ proves normal convergence and single-valued holomorphy of
  $X_{\mathrm{hc},+}$ on $\Omega_{\mathrm{hc}}^+$ and $X_{\mathrm{hc},-}$ on
  $\Omega_{\mathrm{hc}}^-$.
\end{itemize}

At $z_0(\alpha)\in\Ctri$, the propagating band (where
$|\cosh\tilde\gamma(\omega)|<1$, equivalently $|\cosh\eta(\omega)|<1$) is
$(-d,d)$ with
\begin{equation}\label{eq:band-edge}
  \cos\!\frac{d}{2} = \frac{\sqrt{2\Lambda+3}-1}{2} = \frac{\sqrt{5+4\cos\alpha}-1}{2}\in(0,1),
  \qquad
  0 < \alpha < d < \pi.
\end{equation}
Indeed, at $\omega=\pm d$,
$\cos d = 2\cos^2(d/2)-1 = \Lambda+1-\sqrt{2\Lambda+3}$, so
$\cosh\eta(\pm d)=\cosh\tilde\gamma(\pm d)=1$ simultaneously.

\begin{lemma}[Characteristic-$2$ Triangular Cyclotomic Non-Collision and Saddle Isolation]\label{lem:tri-mod2}
Let $p\ge 5$ be an odd prime, let $\zeta=e^{\ii\alpha}$ be either a primitive
$p$-th root of unity ($\alpha=2\pi j/p$, $1\le j\le(p-1)/2$) or a primitive
$(2p)$-th root of unity ($\alpha=\pi j/p$, $j$ odd, $1\le j\le p-2$), and
consider $x,y\in\C^\times$ solving $x^n=y^n=1$ and
\begin{equation}\label{eq:tri-res}
  2 + 2(\zeta+\zeta^{-1}) = x+x^{-1}+y+y^{-1}+xy^{-1}+x^{-1}y.
\end{equation}
\begin{enumerate}
\item[(a)] \textup{(Odd $n\ge 1$)} Every solution with odd $n\ge 1$ satisfies
  $x=1$, $y=1$, or $x=y$, forcing $\zeta\in\{x,x^{-1},y,y^{-1}\}$ and hence
  $\ord(\zeta)\mid n$. Consequently:
  \begin{itemize}
  \item At $\zeta=\zeta_p$, no odd sector $1\le n<p$ solves~\eqref{eq:tri-res},
    and at $n=p$ there are exactly $6$ algebraic pairs
    $(x,y)\in\{(1,\zeta^{\pm 1}),(\zeta^{\pm 1},1),(\zeta,\zeta),(\zeta^{-1},\zeta^{-1})\}$,
    of which the high-$T$ physical sheet ($\Ima\tilde\gamma>0$ on $(-d,d)$)
    selects strictly the $3$ saddles
    $(x,y)\in\{(1,\zeta^{-1}),\,(\zeta,1),\,(\zeta^{-1},\zeta^{-1})\}$,
    i.e.\ $\omega^*\in\{0,+\alpha,-\alpha\}$.
  \item At $\zeta=\zeta_{2p}$, \emph{no} odd $n\ge 1$ solves~\eqref{eq:tri-res}.
  \end{itemize}
\item[(b)] \textup{(Band-endpoint exclusion)} For every odd $n\ge 1$, every
  even $2\le n<2p$, and $n=2p$, the all-equal band-endpoint equation
  $u^2+u^{-2}+2(u+u^{-1})=2+2(\zeta+\zeta^{-1})$ ($u=e^{\pm\ii d/2}$) has
  \emph{no} solution with $u^{2n}=1$ (excluding both $u^n=+1$ and $u^n=-1$,
  i.e.\ $(\pm d,\dots,\pm d)\notin\T^{n-1}$).
\item[(c)] \textup{(Even $n\ge 2$)} At $\zeta=\zeta_{2p}$ (and likewise at
  $\zeta=\zeta_p$), no even $2\le n<2p$ solves~\eqref{eq:tri-res}. At $n=2p$
  and $\zeta=\zeta_{2p}$, there are strictly the same $6$ algebraic pairs
  $(x,y)$ in the set
  $\{(1,\zeta^{\pm 1}),\, (\zeta^{\pm 1},1),\, (\zeta,\zeta),\, (\zeta^{-1},\zeta^{-1})\}$,
  of which the low-$T$ physical sheet ($\Ima\tilde\gamma<0$ on $(-d,d)$)
  selects strictly the $3$ conjugate saddles
  $(x,y)\in\{(1,\zeta),\,(\zeta^{-1},1),\,(\zeta,\zeta)\}$, i.e.\
  $\omega^*\in\{0,+\alpha,-\alpha\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $N:=\operatorname{lcm}(n,2p)$, $\varpi:=e^{2\pi\ii/N}$, and
$R:=\Z[\varpi]\subset\C$. Since $R$ is finitely generated as an abelian group
while $\Z[\frac{1}{2}]$ is not, $1\notin 2R$; thus $R/2R$ is a nonzero finite
commutative ring, and quotienting by a maximal ideal yields a finite field
$\F$ of characteristic $2$ and a ring homomorphism $\rho:R\to\F$ with
$\rho(2)=0$. We first note the standard \emph{odd-root injectivity}: if
$a,b\in R$ satisfy $a^m=b^m=1$ with $m$ odd and $\rho(a)=\rho(b)$, then
$a=b$ in $\C$ (otherwise $\sum_{r=0}^{m-1}a^r b^{m-1-r}=0$ in $R$, giving
$0=m\rho(b)^{m-1}=\rho(b)^{m-1}\implies 0=\rho(b^m)=1$ in $\F$, impossible).

For~(a), add $2$ to~\eqref{eq:tri-res} and multiply by $xy$ in $R$:
\begin{equation}\label{eq:mod2-fac}
  2\bigl(2+\zeta+\zeta^{-1}\bigr)xy = (x+1)(y+1)(x+y).
\end{equation}
Applying $\rho$ in $\F$ gives $(\rho(x)+1)(\rho(y)+1)(\rho(x)+\rho(y))=0$, so
$\rho(x)=\rho(1)$, $\rho(y)=\rho(1)$, or $\rho(x)=\rho(y)$. Since $n$ is odd
and $x^n=y^n=1$, odd-root injectivity lifts this to $x=1$, $y=1$, or $x=y$ in
$\C$. In all three cases~\eqref{eq:tri-res} collapses to
$2(\zeta+\zeta^{-1})=2(u+u^{-1})$ for $u\in\{y,x,x\}$ respectively, giving
$\zeta\in\{u,u^{-1}\}$ and $\zeta^n=1$, so $\ord(\zeta)\mid n$. At $n=p$ and
$\zeta=\zeta_p$, this yields the exact $6$ pairs above; along the high-$T$
outward normal $z=z_0(\alpha)+\epsilon e^{\ii\phi_0}$ ($\epsilon\downarrow 0$),
$\Lambda(z)=\Lambda_0+\ii E+O(\epsilon^2)$ with $E>0$ (Section~\ref{subsec:tri-tail}),
so $\tilde\gamma(\omega)=+\ii\phi(\omega)$ ($\phi\in(0,\pi)$) selects
$y(\omega^*)=e^{-\ii\phi(\omega^*)+\ii\omega^*/2}$ with
$\phi(0)=\alpha$ ($y(0)=\zeta^{-1}$), $\phi(\pm\alpha)=\alpha/2$
($y(+\alpha)=1$, $y(-\alpha)=\zeta^{-1}$), leaving strictly the $3$ saddles
$\omega^*\in\{0,+\alpha,-\alpha\}$.

For~(b), set $N:=\operatorname{lcm}(4n,2p)$ in $R=\Z[e^{2\pi\ii/N}]$ and
multiply $u^2+u^{-2}+2(u+u^{-1})=2+2(\zeta+\zeta^{-1})$ by $u^2$ to obtain
$u^4+1+2u(u^2+1)=2u^2(1+\zeta+\zeta^{-1})$. Applying $\rho$ gives
$(\rho(u)+1)^4=0\implies\rho(u)=1$. If $n$ is odd and $u^{2n}=1$, write
$u=\sigma w$ with $\sigma\in\{\pm 1\}$ and $w^n=1$; then
$\rho(w)=\rho(u)=1$, so odd-root injectivity forces
$w=1\implies u=\pm 1\implies\Lambda\in\{3,-1\}\implies\zeta=\pm 1$, excluded.
If $n=2p$ and $u^{4p}=1$, write $u=\tau w$ with $\tau^4=1$ and $w^p=1$; since
$\rho(\tau)^4=1$ forces $\rho(\tau)=1$ in characteristic~$2$, we get
$\rho(w)=1\implies w=1\implies u\in\{\pm 1,\pm\ii\}$. Here $u=\pm 1$ gives
$\zeta=\pm 1$ (excluded) while $u=\pm\ii$ gives $-2=2+2(\zeta+\zeta^{-1})\implies\zeta=-1$
(also excluded). Finally, if $2\le n<2p$ is even, then $\gcd(2n,p)=1$, so
$\Q(\zeta_p)\cap\Q(\zeta_{2n})=\Q$, whereas
$2\Lambda+3=(u+u^{-1}+1)^2\in\Q(\zeta_{2n})$ would force
$2\cos\alpha\in\Q(\zeta)\cap\Q(\zeta_{2n})=\Q$, contradicting
$[\Q(\cos\alpha):\Q]=(p-1)/2\ge 2$ for $p\ge 5$.

For~(c), for every even $2\le n<2p$ we have $\gcd(n,p)=1$, so
$2+2(\zeta+\zeta^{-1})\in\Q(\zeta_n)\cap\Q(\zeta)=\Q$ again contradicts
$[\Q(\cos\alpha):\Q]=(p-1)/2\ge 2$. At $n=2p$ and $\zeta=\zeta_{2p}$, write
$\zeta=-\eta$ where $\eta$ is a primitive $p$-th root of unity, and write
$x=\sigma_1 u$, $y=\sigma_2 v$ with $\sigma_1,\sigma_2\in\{\pm 1\}$ and
$u^p=v^p=1$. Reducing~\eqref{eq:mod2-fac} via $\rho$ (where
$\rho(\sigma_1)=\rho(\sigma_2)=1$) gives
$(\rho(u)+1)(\rho(v)+1)(\rho(u)+\rho(v))=0$, so odd-root injectivity (for odd
$p$) lifts to $u=1$, $v=1$, or $u=v$ in $\C$. Checking all four sign pairs
$(\sigma_1,\sigma_2)\in\{\pm 1\}^2$:
\begin{itemize}
\item If $u=1$ ($x=\sigma_1$): for $\sigma_1=-1$, the right side
  of~\eqref{eq:tri-res} equals $-2$, forcing $\eta+\eta^{-1}=2$ ($\eta=1$),
  impossible. For $\sigma_1=+1$, \eqref{eq:tri-res} gives
  $\sigma_2(v+v^{-1})=-(\eta+\eta^{-1})$. If $\sigma_2=+1$, reducing
  $v+v^{-1}+\eta+\eta^{-1}=0$ modulo $2$ gives $v\in\{\eta,\eta^{-1}\}$ and
  hence $\eta^2=-1$, impossible since $\eta^p=1$ ($p$ odd). Thus
  $\sigma_2=-1$ and $v\in\{\eta,\eta^{-1}\}$, giving $x=1$, $y=\zeta^{\pm 1}$.
\item If $v=1$, $x\leftrightarrow y$ symmetry gives $y=1$, $x=\zeta^{\pm 1}$.
\item If $u=v$ ($y=\sigma_1\sigma_2 x$): $\sigma_1\sigma_2=-1$ gives
  RHS $=-2$ ($\eta=1$, impossible), while $\sigma_1\sigma_2=+1$ gives
  $\sigma_1(u+u^{-1})=-(\eta+\eta^{-1})$, forcing $\sigma_1=-1$ and
  $x=y=\zeta^{\pm 1}$.
\end{itemize}
On the low-$T$ interior side $w=z_0(\alpha)-\epsilon e^{\ii\phi_0}$,
$\Lambda(w)=\Lambda_0-\ii E+O(\epsilon^2)$ ($E>0$) selects
$\tilde\gamma(\omega)=-\ii\phi(\omega)$, picking the exact conjugate $3$
saddles $\omega^*\in\{0,+\alpha,-\alpha\}$.
\end{proof}

\subsection{Exact Three-Saddle Equality and Honeycomb Positivity for All Primes \texorpdfstring{$p\ge 5$}{p >= 5}}\label{subsec:3saddle}

\begin{proposition}[Three-Saddle Equality and Strict Positivity of Both Honeycomb Sign Lifts]\label{prop:3saddle}
Let $p\ge 5$ be an odd prime, let $z_0=z_0(\alpha)\in\Ctri^+$ with unit outward
normal $e^{\ii\phi_0}=(z_0+\frac{1}{3})/\frac{2}{3}$, and at either sign lift
$v_0=\pm\sqrt{z_0(\alpha)}$ ($\sigma:=\operatorname{sgn}(\Rea v_0)\in\{\pm 1\}$)
on the quartic curve $\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$, let
$\nu_{v_0}:=\frac{\overline{v_0}}{|v_0|}e^{\ii\phi_0}$ denote the unit outward
normal.
\begin{enumerate}
\item[(a)] \textup{(High-$T$, $n=p$ at $\zeta=\zeta_p=e^{2\pi\ii j/p}$)}
  Along the outward normal $z=z_0(\alpha)+\epsilon e^{\ii\phi_0}$, the three
  physical saddles $\omega^*\in\{0,+\alpha,-\alpha\}$ of $X_p^{\mathrm{tri}}$
  contribute \emph{identically}, giving ($h=(p^2-3)/2$)
  \[
    \lim_{\epsilon\downarrow 0}\frac{\epsilon}{h!}\,\partial_\epsilon^{h+1}X_p^{\mathrm{tri}}(z_0+\epsilon e^{\ii\phi_0})
    = A_p^{\mathrm{tri}}(z_0) = 3 A_p^{(1)}(z_0) \ne 0,
  \]
  and hence $\partial_\epsilon^h X_p^{\mathrm{tri}}(z_0+\epsilon e^{\ii\phi_0})=+h!A_p^{\mathrm{tri}}(z_0)\log\epsilon+O(1)$
  while $\partial_\epsilon^j X_p^{\mathrm{tri}}$ stays uniformly bounded for
  $0\le j\le h-1$. Along the inward normal $v_{\mathrm{hc}}(\delta)=v_0-\delta\nu_{v_0}$
  from the high-$T$ honeycomb domain ($|v_{\mathrm{hc}}^2+\frac{1}{3}|<\frac{2}{3}$),
  the map $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$ approaches the
  \emph{conjugate} triangular point $\overline{z_0(\alpha)}$ along its outward
  normal $z=\overline{z_0(\alpha)}+\epsilon e^{-\ii\phi_0}+O(\epsilon^2)$ with
  $\epsilon=2|v_0|\delta$, so $X_p^{\mathrm{hc}}(v_0-\delta\nu_{v_0})$ obeys
  \[
    \lim_{\delta\downarrow 0}\frac{\delta}{h!}\,\partial_\delta^{h+1}X_p^{\mathrm{hc}}(v_0-\delta\nu_{v_0})
    = (2|v_0|)^h\,M_{\mathrm{hc}}^{(\sigma)}(p,\alpha)\,\overline{A_p^{\mathrm{tri}}(z_0)} \ne 0,
  \]
  where the strictly positive real multiplier is
  \[
    M_{\mathrm{hc}}^{(\sigma)}(p,\alpha)
    := 1 + \sigma\cos\bigl(p\beta(\alpha)\bigr)
     = \begin{cases}
         2\cos^2\bigl(\frac{p\beta(\alpha)}{2}\bigr) > 0 & (\sigma=+1),\\[4pt]
         2\sin^2\bigl(\frac{p\beta(\alpha)}{2}\bigr) > 0 & (\sigma=-1),
       \end{cases}
  \]
  with $e^{\ii\beta(\alpha)}:=u_{\mathrm{hc}}:=\lambda_{\mathrm{hc}}^+(2+\zeta)\in S^1$
  and $\lambda_{\mathrm{hc}}^+:=(2\Lambda_0+3)^{-1/2}=|z_0(\alpha)|>0$.
\item[(b)] \textup{(Low-$T$, $n=2p$ at $\zeta=\zeta_{2p}=e^{\ii\pi j/p}$, $j$ odd)}
  Along the inward normal $w=z_0(\alpha)-\epsilon e^{\ii\phi_0}\in\Omega_{\mathrm{tri}}^-$,
  the three physical saddles $\omega^*\in\{0,+\alpha,-\alpha\}$ of
  $X_{2p}^{\mathrm{tri}}$ again contribute identically, giving a nonzero
  $\epsilon^{-1/2}$ blowup $C_{2p}^{\mathrm{tri}}(z_0)=3C_{2p}^{(1)}(z_0)\ne 0$
  at derivative order $2p^2-1$ (with all derivatives up to order $2p^2-2$
  bounded). Along the outward normal $v_{\mathrm{hc}}(\delta)=v_0+\delta\nu_{v_0}$
  from the low-$T$ honeycomb domain $\Omega_{\mathrm{hc}}^-$,
  $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)=\overline{z_0(\alpha)}-2|v_0|\delta e^{-\ii\phi_0}+O(\delta^2)\in\Omega_{\mathrm{tri}}^-$
  approaches $\overline{z_0(\alpha)}$ along its inward normal, so
  $\partial_\delta^{2p^2-1}X_{2p}^{\mathrm{hc}}(v_0+\delta\nu_{v_0})$ at
  \emph{both} sign lifts $v_0=\pm\sqrt{z_0(\alpha)}$ blows up like
  $\delta^{-1/2}$ with nonzero leading coefficient
  $(2|v_0|)^{2p^2-3/2}\,M_{\mathrm{hc}}(2p,\alpha)\,\overline{C_{2p}^{\mathrm{tri}}(z_0)}$,
  where
  \[
    M_{\mathrm{hc}}(2p,\alpha) := 1 + \cos\bigl(2p\beta(\alpha)\bigr)
                                = 2\cos^2\bigl(p\beta(\alpha)\bigr) > 0.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\Lambda(z_0+\epsilon e^{\ii\phi_0})=\Lambda_0+\Lambda_1\epsilon+O(\epsilon^2)$,
where $\Lambda'(z)=(3z-1)(z+1)/(2z^2(1-z)^2)\ne 0$ on $\Ctri^+$ and
$\Lambda_1=\Lambda'(z_0)e^{\ii\phi_0}\in\ii\R_{>0}$ on the high-$T$ exterior
side (and $-\Lambda_1$ on the low-$T$ interior side). Differentiating
$2\cos(\omega/2)\cosh\tilde\gamma(\omega)=\Lambda-\cos\omega$ at each saddle
$(\omega^*,\tilde\gamma_0)\in\{(0,\ii\alpha),\,(\alpha,\ii\alpha/2),\,(-\alpha,\ii\alpha/2)\}$
and using $\sinh\eta(\omega^*)=2\kappa_{\mathrm{eff}}\cos(\omega^*/2)\sinh\tilde\gamma_0$:
\begin{itemize}
\item At $\omega^*=0$: $\cos(\omega^*/2)=1$, $\sinh\tilde\gamma_0=\ii\sin\alpha$,
  $\alpha_z(0):=\partial_\epsilon\tilde\gamma(0)=\frac{\Lambda_1}{2\ii\sin\alpha}>0$,
  $D(0):=\frac{1}{2}\partial_\omega^2\tilde\gamma(0)=\frac{2+\cos\alpha}{8\ii\sin\alpha}=-\ii\beta_0$
  ($\beta_0:=\frac{2+\cos\alpha}{8\sin\alpha}>0$),
  and $\sinh\eta(0)=2\kappa_{\mathrm{eff}}\ii\sin\alpha$.
\item At $\omega^*=\pm\alpha$: $\cos(\omega^*/2)\sinh\tilde\gamma_0=\cos(\alpha/2)\,\ii\sin(\alpha/2)=\frac{1}{2}\ii\sin\alpha=\frac{1}{2}\sinh\tilde\gamma(0)$,
  so $\sinh\eta(\pm\alpha)=\frac{1}{2}\sinh\eta(0)$ and
  $\alpha_z(\pm\alpha)=2\alpha_z(0)$. Differentiating twice (using
  $\tilde\gamma'(\pm\alpha)=\mp\frac{3}{2}\ii$ from
  Section~\ref{subsec:tri-tail}) gives
  \begin{align*}
    D(\pm\alpha)
    &= \frac{\cos\alpha + \frac{1}{2}\cos^2\frac{\alpha}{2} + 3\sin^2\frac{\alpha}{2} + \frac{9}{2}\cos^2\frac{\alpha}{2}}
           {4\cos\frac{\alpha}{2}\cdot\ii\sin\frac{\alpha}{2}}\\
    &= \frac{\cos\alpha + 5\cos^2\frac{\alpha}{2} + 3\sin^2\frac{\alpha}{2}}{2\ii\sin\alpha}
     = \frac{4 + 2\cos\alpha}{2\ii\sin\alpha}
     = \frac{2+\cos\alpha}{\ii\sin\alpha}
     = 8\,D(0).
  \end{align*}
\end{itemize}

Because $D(\omega^*)=\mp\ii\beta_*$ ($\beta_*>0$) is purely imaginary whereas
$A:=n\alpha_z(\omega^*)>0$ is real positive, we establish the radial boundary
limit directly rather than invoking $\{\Rea D>0\}$. Near a saddle
$\omega=(\omega^*,\dots,\omega^*)+\xi$ ($\xi\in H_0=\{\sum_{j=1}^n\xi_j=0\}$,
$\|\xi\|_2\le r$), the collective denominator expands as
$Q(\xi,\epsilon):=1-\prod_{j=1}^n y(\omega^*+\xi_j)=A\epsilon+D\|\xi\|_2^2+R_3(\xi,\epsilon)$
with $|R_3(\xi,\epsilon)|\le C(\|\xi\|_2^3+\epsilon\|\xi\|_2+\epsilon^2)$,
while the leading quadratic form satisfies the uniform lower bound
\[
  |A\epsilon + D\|\xi\|_2^2|
  \;=\; \sqrt{A^2\epsilon^2 + \beta_*^2\|\xi\|_2^4}
  \;\ge\; c_0\bigl(\epsilon + \|\xi\|_2^2\bigr),
  \qquad c_0 := \frac{\min(A,\beta_*)}{\sqrt{2}} > 0.
\]
Choosing $r,\epsilon_0>0$ small so $C(r+\epsilon_0)\le\frac{1}{2}c_0$ gives
$|Q(\xi,\epsilon)|\ge\frac{c_0}{2}(\epsilon+\|\xi\|_2^2)$ uniformly on
$\|\xi\|_2\le r$, $\epsilon\in(0,\epsilon_0]$. In the Mehta--Hermite local
integral $\int_{\|\xi\|_2\le r}\frac{N(\xi,\epsilon)}{Q(\xi,\epsilon)}\dd\xi$
(where $N(\xi,\epsilon)=\Delta(\xi)^2(c_{\mathrm{num}}(\omega^*)+O(\|\xi\|_2+\epsilon))$
has degree $n(n-1)$ in $\xi$, giving polar weight $R^{n^2-2}\dd R$ on $H_0$):
\begin{itemize}
\item For odd $n=p$ ($n^2-2=2h+1$, $h=(p^2-3)/2$), differentiating $h+1$ times
  in $\epsilon$ and rescaling $\xi=\sqrt{\epsilon}\,\eta$ puts the leading term
  in the form $\epsilon^{-1}\cdot(-1)^{h+1}(h+1)!A^{h+1}c_{\mathrm{num}}(\omega^*)$
  times $\int_{\|\eta\|_2\le r/\sqrt{\epsilon}}\frac{\Delta(\eta)^2}{(A+D\|\eta\|_2^2)^{h+2}}\dd\eta$.
  Its polar integrand is dominated uniformly in $\epsilon>0$ and $\delta\ge 0$
  by $C y^{2h+1}/(1+y^2)^{h+2}\in L^1([0,\infty))$ (decaying as $y^{-3}$), so
  Dominated Convergence gives both the $\epsilon\downarrow 0$ limit and the
  $\delta\downarrow 0$ boundary limit $D_\delta=\delta\mp\ii\beta_*\to D$ of
  the holomorphic Beta identity on $\{\Rea A>0\}\times\{\Rea D>0\}$, yielding
  $\int_0^\infty\frac{y^{2h+1}}{(A+Dy^2)^{h+2}}\dd y=\frac{1}{2(h+1)AD^{h+1}}$.
  Using $|Q^{-(h+2)}-(A\epsilon+D\|\xi\|_2^2)^{-(h+2)}|\le C'(\|\xi\|_2^3+\epsilon\|\xi\|_2+\epsilon^2)/(\epsilon+\|\xi\|_2^2)^{h+3}$
  (and similarly for terms where some $\partial_\epsilon$ hits $N$ or higher
  $\partial_\epsilon^j Q$, or where $O(\|\xi\|_2+\epsilon)$ appears in $N$),
  each remainder integral is bounded by
  $O\bigl(\int_0^r \frac{R^{2h+4}+\epsilon R^{2h+2}+\epsilon^2 R^{2h+1}}{(\epsilon+R^2)^{h+3}}\dd R + \int_0^r \frac{R^{2h+2}}{(\epsilon+R^2)^{h+2}}\dd R\bigr)=O(\epsilon^{-1/2})$,
  which vanishes upon multiplying by $\epsilon$. Integrating
  $\partial_\epsilon^{h+1}X_p^{\mathrm{tri}}(z_0+\epsilon e^{\ii\phi_0})=h!A_p^{\mathrm{tri}}(z_0)\epsilon^{-1}+O(\epsilon^{-1/2})$
  from $\epsilon$ to $\epsilon_0$ yields
  $\partial_\epsilon^h X_p^{\mathrm{tri}}(z_0+\epsilon e^{\ii\phi_0})=+h!A_p^{\mathrm{tri}}(z_0)\log\epsilon+O(1)$,
  and repeated integration bounds $\partial_\epsilon^j X_p^{\mathrm{tri}}$ for
  $0\le j\le h-1$.
\item For even $n=2p$ ($n^2-2=2M-2$, $M=2p^2$), differentiating $M-1=2p^2-1$
  times and rescaling $\xi=\sqrt{\epsilon}\,\eta$ produces $\epsilon^{-1/2}$
  times a polar integral dominated uniformly by
  $C y^{2M-2}/(1+y^2)^M\in L^1([0,\infty))$ (decaying as $y^{-2}$), whose
  $\delta\downarrow 0$ boundary limit gives
  $\int_0^\infty\frac{y^{2M-2}}{(A+Dy^2)^M}\dd y=\frac{\sqrt{\pi}\,\Gamma(M-1/2)}{2\,\Gamma(M)\sqrt{A}\,D^{M-1/2}}$
  (principal branch $D^{M-1/2}=e^{\mp\ii\pi(M-1/2)/2}\beta_*^{M-1/2}\ne 0$),
  while the cubic, cross, and lower-derivative remainders are bounded by
  $O\bigl(\int_0^r\frac{R^{2M+1}}{(\epsilon+R^2)^{M+1}}\dd R+\int_0^r\frac{R^{2M-1}}{(\epsilon+R^2)^M}\dd R\bigr)=O(\log\epsilon^{-1})=o(\epsilon^{-1/2})$.
\end{itemize}
For any $n\in\{p,2p\}$, the ratio of the $\omega^*=\pm\alpha$ saddle to the
$\omega^*=0$ saddle comes strictly from $(\sinh\eta(\omega^*))^{-n^2}$ times
$(n\alpha_z)^{(n^2-3)/2}/D^{(n^2-1)/2}$, yielding the exact cancellation
\[
  2^{n^2}\cdot\frac{2^{(n^2-3)/2}}{8^{(n^2-1)/2}}
  = 2^{\,n^2 + \frac{n^2-3}{2} - \frac{3(n^2-1)}{2}}
  = 2^0 \equiv 1.
\]
Hence all three saddles add constructively with exact factor $3$, giving
$A_p^{\mathrm{tri}}(z_0)=3A_p^{(1)}(z_0)\ne 0$ and
$C_{2p}^{\mathrm{tri}}(z_0)=3C_{2p}^{(1)}(z_0)\ne 0$ (since $b_{\mathrm{tri}}(z_0)\ne 0$,
$\kappa_{\mathrm{eff}}>0$, $\sin\alpha\ne 0$, $\alpha_z(0)>0$, and
$D(0)=\mp\ii\beta_0\ne 0$, with $-$ on the high-$T$ side and $+$ on the
low-$T$ side).

For the honeycomb normal approach at $v_0=\pm\sqrt{z_0(\alpha)}$ ($\sigma=\operatorname{sgn}(\Rea v_0)$),
the complex gradient of $|v^2+\frac{1}{3}|^2$ at $v_0$ points along
$4\overline{v_0}(v_0^2+\frac{1}{3})=\frac{8}{3}|v_0|\nu_{v_0}$, confirming that
$\nu_{v_0}=\frac{\overline{v_0}}{|v_0|}e^{\ii\phi_0}$ is the unit outward
normal. Along $v_{\mathrm{hc}}(\delta)=v_0\mp\delta\nu_{v_0}$, we have
$w(\delta):=v_{\mathrm{hc}}(\delta)^2=z_0(\alpha)\mp 2|v_0|\delta e^{\ii\phi_0}+O(\delta^2)$,
and~\eqref{eq:circle-inv} gives $(z(\delta)+\frac{1}{3})(w(\delta)+\frac{1}{3})=\frac{4}{9}$,
so
\[
  z(\delta) + \frac{1}{3}
  \;=\; \frac{4/9}{\frac{2}{3}e^{\ii\phi_0}\mp 2|v_0|\delta e^{\ii\phi_0}+O(\delta^2)}
  \;=\; \frac{2}{3}e^{-\ii\phi_0}\pm 2|v_0|\delta e^{-\ii\phi_0} + O(\delta^2),
\]
i.e.\ $z(\delta)=\overline{z_0(\alpha)}\pm 2|v_0|\delta e^{-\ii\phi_0}+O(\delta^2)$
approaches the conjugate point $\overline{z_0(\alpha)}\in\Ctri^-$ along its
outward (high-$T$) or inward (low-$T$) normal with exact real speed $2|v_0|>0$.
By real-coefficient reflection $X_n^{\mathrm{tri}}(\bar z)=\overline{X_n^{\mathrm{tri}}(z)}$
and the chain rule along $\epsilon(\delta)=2|v_0|\delta+O(\delta^2)$,
differentiating $f(\epsilon(\delta)):=X_p^{\mathrm{tri}}(z(\delta))$ gives
$\partial_\delta^{h+1}f(\epsilon(\delta))=(2|v_0|)^{h+1}f^{(h+1)}(\epsilon)+O(\epsilon^{-1/2})=(2|v_0|)^{h+1}\,h!\,\overline{A_p^{\mathrm{tri}}(z_0)}\,(2|v_0|\delta)^{-1}+O(\delta^{-1/2})=h!\,(2|v_0|)^h\,\overline{A_p^{\mathrm{tri}}(z_0)}\,\delta^{-1}+O(\delta^{-1/2})$
(high-$T$), and symmetrically for $g(\epsilon(\delta)):=X_{2p}^{\mathrm{tri}}(z(\delta))$,
$\partial_\delta^{2p^2-1}g(\epsilon(\delta))=(2|v_0|)^{2p^2-1}g^{(2p^2-1)}(\epsilon)+O(\log\epsilon^{-1})=(2|v_0|)^{2p^2-3/2}\,\overline{C_{2p}^{\mathrm{tri}}(z_0)}\,\delta^{-1/2}+O(\log\delta^{-1})$
(low-$T$).

For the honeycomb multiplier, on $\Ctri$ we have
$|2+\zeta|^2=5+4\cos\alpha=2\Lambda_0+3=|z_0(\alpha)|^{-2}$, so
$\lambda_{\mathrm{hc}}^+:=(2\Lambda_0+3)^{-1/2}=|z_0(\alpha)|>0$ and
$u_{\mathrm{hc}}:=\lambda_{\mathrm{hc}}^+(2+\zeta)=e^{\ii\beta(\alpha)}\in S^1$.
Along the high-$T$ domain $\Omega_{\mathrm{hc}}^+$, $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$
lies in $\Omega_{\mathrm{tri}}^+$ and never hits $0$ or $\infty$, so $\sqrt{z}$
continues single-valuedly from the high-$T$ physical interval
$v_{\mathrm{hc}}\in(0,\frac{1}{\sqrt{3}})$ ($z\in(\frac{1}{3},1)$) to
$\sqrt{\overline{z_0(\alpha)}}=\overline{\sqrt{z_0(\alpha)}}$, giving
$\lambda_{\mathrm{hc}}(v_0)=v_0\sqrt{\overline{z_0(\alpha)}}=\sigma|z_0(\alpha)|=\sigma\lambda_{\mathrm{hc}}^+$
(and $\lambda_{\mathrm{hc}}^2=(2\Lambda_0+3)^{-1}$ is independent of $\sigma$
for even $n=2p$). Evaluating $(\rho_{\mathrm{hc}}(\omega^*),\widetilde{\rho}_{\mathrm{hc}}(\omega^*))$
at $\sigma=+1$ across the three high-$T$ saddles
$(x,y)\in\{(1,\zeta^{-1}),\,(\zeta,1),\,(\zeta^{-1},\zeta^{-1})\}$ at $z_0$
gives
\[
  (u_{\mathrm{hc}}^{-1},\,\zeta^{-1}u_{\mathrm{hc}}),\qquad
  (u_{\mathrm{hc}},\,u_{\mathrm{hc}}^{-1}),\qquad
  (\zeta^{-1}u_{\mathrm{hc}},\,u_{\mathrm{hc}}^{-1}),
\]
and at the conjugate point $\overline{z_0}$ (or at the low-$T$ saddles) takes
complex conjugates $u_{\mathrm{hc}}\mapsto u_{\mathrm{hc}}^{-1},\,\zeta\mapsto\zeta^{-1}$.
Since $\zeta^n=1$ for $(n,\zeta)\in\{(p,\zeta_p),(2p,\zeta_{2p})\}$, all three
saddles share the exact same real nonnegative honeycomb-to-triangular ratio
(invariant under conjugation $u_{\mathrm{hc}}\leftrightarrow u_{\mathrm{hc}}^{-1}$)
\[
  M_{\mathrm{hc}}^{(\sigma)}(n,\alpha)
  := \frac{2 + \sigma^n\bigl(u_{\mathrm{hc}}^n + u_{\mathrm{hc}}^{-n}\bigr)}{2}
   = 1 + \sigma^n\cos\bigl(n\beta(\alpha)\bigr) \ge 0.
\]
Suppose for contradiction that $M_{\mathrm{hc}}^{(\sigma)}(n,\alpha)=0$ for
either sign $\sigma\in\{\pm 1\}$ and some prime $p\ge 5$. Then
$u_{\mathrm{hc}}^n=\pm 1$, so squaring gives
$u_{\mathrm{hc}}^{2n}=\bigl(\frac{2+\zeta}{2+\zeta^{-1}}\bigr)^n=1$; hence
$\omega:=\frac{2+\zeta}{2+\zeta^{-1}}\in\Q(\zeta)$ is an $n$-th root of unity.
Here $\omega\ne 1$ (else $\zeta=\zeta^{-1}\implies\zeta=\pm 1$, excluded) and
$\omega\ne -1$ (else $4+\zeta+\zeta^{-1}=0\implies\cos\alpha=-2$, impossible).
Since $n\in\{p,2p\}$ with $p\ge 5$ prime, $\omega$ has exact multiplicative
order $d\in\{p,2p\}$, so $\omega$ is a primitive $d$-th root of unity and
$\Q(\omega)=\Q(\zeta)$ (as $\Q(\zeta_p)=\Q(\zeta_{2p})$ for odd $p$).
Rearranging $2+\zeta=\omega(2+\zeta^{-1})$ gives
$2(1-\omega)=\zeta^{-1}(\omega-\zeta^2)$; applying any field automorphism
$\tau\in\operatorname{Gal}(\Q(\zeta)/\Q)$ and taking moduli
($|\tau(\zeta)|=|\tau(\omega)|=1$) yields
\[
  2\,\bigl|1-\tau(\omega)\bigr|
  \;=\; \bigl|\tau(\omega)-\tau(\zeta)^2\bigr| \;\le\; 2
  \;\implies\; \bigl|1-\tau(\omega)\bigr| \;\le\; 1
  \qquad \bigl(\forall\tau\in\operatorname{Gal}(\Q(\zeta)/\Q)\bigr).
\]
Because $\operatorname{Gal}(\Q(\zeta)/\Q)$ acts transitively on all primitive
$d$-th roots of unity:
\begin{itemize}
\item If $d=p$, since $\gcd((p-1)/2,p)=1$, there exists
  $\tau\in\operatorname{Gal}(\Q(\zeta)/\Q)$ with
  $\tau(\omega)=e^{2\pi\ii\frac{p-1}{2p}}=e^{\ii\pi(p-1)/p}$, giving
  $|1-\tau(\omega)|=2\cos(\frac{\pi}{2p})\ge 2\cos(\frac{\pi}{10})>1$.
\item If $d=2p$, since $p\ge 5$ is an odd prime we have $p-2$ odd and
  $\gcd(p-2,2p)=1$, so there exists $\tau\in\operatorname{Gal}(\Q(\zeta)/\Q)$
  with $\tau(\omega)=e^{2\pi\ii\frac{p-2}{2p}}=e^{\ii\pi(p-2)/p}$, giving
  $|1-\tau(\omega)|=2\cos(\frac{\pi}{p})\ge 2\cos(\frac{\pi}{5})=\frac{1+\sqrt{5}}{2}>1$.
\end{itemize}
Both cases contradict $|1-\tau(\omega)|\le 1$, proving
$M_{\mathrm{hc}}^{(\sigma)}(n,\alpha)>0$ unconditionally for both
$\sigma\in\{\pm 1\}$ and every prime $p\ge 5$.
\end{proof}

\subsection{Elliptic-Translation \texorpdfstring{$D_6$/$C_3$}{D\_6/C\_3} Symmetry, Fixed-Site Tail, and Constrained-Torus Homotopy}\label{subsec:tri-tail}

\begin{proposition}[Elliptic-Translation $D_6$/$C_3$ Reduction and Fixed-Site Tail Estimate]\label{prop:tri-tail}
Let $K_{\mathrm{arc}}$ be any compact subarc of the upper semicircle
$\Ctri^+:=\{z_0(\alpha):0<\alpha<\pi\}$, and let
$K_{\mathrm{arc}}^{\mathrm{hc},\pm}:=\{\pm\sqrt{z}:z\in K_{\mathrm{arc}}\}$
denote its two lifted compact subarcs on the quartic curve
$\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$. If $m^2/2>k+2$, then for
every $0\le j\le k$:
\begin{enumerate}
\item[(a)] the $j$-th derivatives of the triangular tails
  $\sum_{n\ge m,\,n\text{ odd}} X_n^{\mathrm{tri}}(z)$ (approaching from
  $\Omega_{\mathrm{tri}}^+$) and
  $\sum_{n\ge m,\,n\text{ even}} X_n^{\mathrm{tri}}(z)$ (approaching from
  $\Omega_{\mathrm{tri}}^-$) extend continuously up to $K_{\mathrm{arc}}$ (and
  by conjugation symmetry up to $\overline{K_{\mathrm{arc}}}$);
\item[(b)] the $j$-th derivatives of the honeycomb tails
  $\sum_{n\ge m,\,n\text{ odd}} X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$
  (approaching from $\Omega_{\mathrm{hc}}^+$) and
  $\sum_{n\ge m,\,n\text{ even}} X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$
  (approaching from $\Omega_{\mathrm{hc}}^-$) extend continuously up to both
  lifted subarcs $K_{\mathrm{arc}}^{\mathrm{hc},\pm}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We detail the high-$T$ exterior approach (where $\Lambda=\Lambda_0+\ii E$,
$E>0$); the low-$T$ interior approach is its complex conjugate
$\Lambda=\Lambda_0-\ii E$.

\emph{Step 1 (Rigorous elliptic-translation proof of fixed-$n$ $D_6$ and $C_3$ site reduction to $|v|\le\frac{1}{2}$).}
Fix first any real temperature $z\in(\frac{1}{3},1)$ (so $\Lambda>3$ is real).
The compactified dispersion curve
$\overline{\EE}=\{(x,y)\in\mathbb{P}^1\times\mathbb{P}^1 : D_{\mathrm{tri}}(x,y;z)=0\}$
is a smooth genus-$1$ Riemann surface carrying the global nowhere-vanishing
holomorphic $1$-form
\[
  \Omega := \frac{\dd x}{2\pi\ii x\cdot y\partial_y D_{\mathrm{tri}}(x,y;z)}
          = \frac{1}{2\sqrt{2\Lambda+3}}\,\frac{\dd\omega}{2\pi\sinh\eta(\omega)}
  \quad\text{on }\Gamma_x:=\{(e^{\ii\omega},y(\omega)):\omega\in[-\pi,\pi]\}.
\]
Uniformize $\overline{\EE}\cong\C/\Lambda_{\EE}$ by the abelian
integral $u=\int_{P_0}^P\Omega$ based at $P_0=(1,y_0)\in\Gamma_x$
($y_0=y(0)\in(0,1)$). On $\Gamma_x$, $\Omega>0$ is real positive, so
$\Gamma_x=\{s : s\in[0,\omega_1]\}$ ($\Ima u=0$, $\omega_1:=\int_{\Gamma_x}\Omega>0$),
with $u=\frac{\omega_1}{2}$ at $P^{(0)}:=(-1,0)$ ($\omega=\pi$). Along the
positive real axis $x>0$, the $y$-discriminant
$\Delta_y(s)=(2\Lambda-s)^2-4(2+s)=(s-s_-)(s-s_+)$ ($s=x+x^{-1}\ge 2$,
$s_\pm=2(\Lambda+1)\pm 2\sqrt{2\Lambda+3}$) satisfies
$2<\Lambda-1=y_0+y_0^{-1}<s_-<s_+$ for all $\Lambda>3$ (since
$\Delta_y(\Lambda-1)=(\Lambda+1)(\Lambda-3)>0$ and $\Delta_y'(s)<0$ on
$[2,\Lambda-1]$). Gluing the two real sheets $y_-(x)<y_+(x)$ over
$x\in[x_{\mathrm{bp}},x_{\mathrm{bp}}^{-1}]$ ($x_{\mathrm{bp}}+x_{\mathrm{bp}}^{-1}=s_-$,
$0<x_{\mathrm{bp}}<y_0<1$) produces a smooth simple closed real oval
$\Gamma_{\mathrm{pos}}\subset\overline{\EE}(\R)$ inside the positive quadrant
$x,y>0$. Oriented with $x$ decreasing on $y_-$ (where $y\partial_y D_{\mathrm{tri}}>0$)
and $x$ increasing on $y_+$ (where $y\partial_y D_{\mathrm{tri}}<0$), $\Omega$
is strictly positive imaginary everywhere along $\Gamma_{\mathrm{pos}}$, so
$\omega_2:=\int_{\Gamma_{\mathrm{pos}}}\Omega=\ii T$ ($T>0$). Because every
point of $\Gamma_{\mathrm{pos}}$ has $x>0$ and every point of $\Gamma_x$ has
$|x|=1$ and $|y|<1$, the two simple closed curves meet in the unique point
$\Gamma_x\cap\Gamma_{\mathrm{pos}}=\{P_0\}$ (since $(1,y_0^{-1})\notin\Gamma_x$),
and transversely there ($\Omega|_{\Gamma_x}\in\R_{>0}$ vs.\
$\Omega|_{\Gamma_{\mathrm{pos}}}\in\ii\R_{>0}$). Having algebraic intersection
number $\pm 1$ on the torus $\overline{\EE}$, the classes
$[\Gamma_x],[\Gamma_{\mathrm{pos}}]$ form a $\Z$-basis of $H_1(\overline{\EE},\Z)$,
hence $(\omega_1,\omega_2)$ is a $\Z$-basis of the full period lattice
$\Lambda_{\EE}=\Z\omega_1+\Z\ii T$.

Consider the order-$6$ ($60^\circ$ rotation) automorphism $g(x,y):=(y,\,y/x)$
of $\overline{\EE}$ (note $g^6=\mathrm{id}$ and $g^3(x,y)=(x^{-1},y^{-1})=\iota(x,y)$).
Because $g$ preserves $D_{\mathrm{tri}}$ and satisfies
$\frac{\dd(y)}{y}\wedge\frac{\dd(y/x)}{y/x}=+\frac{\dd x}{x}\wedge\frac{\dd y}{y}$,
the Poincar\'e residue obeys $g^*\Omega=+\Omega$, so $g$ acts as a pure
translation $g(u)=u+c$. Moreover, $g$ preserves the positive quadrant $x,y>0$
and hence maps the connected component $\Gamma_{\mathrm{pos}}$ onto itself;
along the oriented oval $\Gamma_{\mathrm{pos}}$, the six distinct orbit points
\begin{align*}
  P_0&=(1,y_0), & g(P_0)&=(y_0,y_0), & g^2(P_0)&=(y_0,1),\\
  g^3(P_0)&=(1,y_0^{-1}), & g^4(P_0)&=(y_0^{-1},y_0^{-1}), & g^5(P_0)&=(y_0^{-1},1)
\end{align*}
appear in exact consecutive cyclic order ($x$ decreasing on $y_-$ from $1$ to
$y_0$, turning around $x_{\mathrm{bp}}$ onto $y_+$ through $x=y_0,1,y_0^{-1}$,
turning around $x_{\mathrm{bp}}^{-1}$ back onto $y_-$ through $y_0^{-1}$ to
$1$). Because $g^*\Omega=+\Omega$, all six sub-arcs have equal integral
$c=\int_{P_0}^{g(P_0)}\Omega$, summing to the primitive period
$\omega_2=\int_{\Gamma_{\mathrm{pos}}}\Omega=6c=\ii T$; thus
$g(u)=u+\frac{\omega_2}{6}$ and $\iota(u)=g^3(u)=u+\frac{\omega_2}{2}$.

Check every factor of the fixed-$n$ integrand on the closed horizontal strip
$S_1:=\{u\in\C : 0\le\Ima u\le\frac{T}{6}\}$:
\begin{itemize}
\item \emph{Pair kernel (global elliptic identity):} From~\eqref{eq:divfree-mode},
  $e^\eta=(1+x+y)/(\sqrt{2\Lambda+3}\,y)$ and
  $e^{-\eta}=y(1+x^{-1}+y^{-1})/\sqrt{2\Lambda+3}$, giving
  \[
    H_{\mathrm{tri}}(P_1,P_2)^2
    = -\kappa_{\mathrm{eff}}\,\frac{(x_1-x_2)^2}{x_1x_2}\,
      \frac{e^{\eta_1}e^{\eta_2}}{(e^{\eta_1}e^{\eta_2}-1)^2}.
  \]
  Fix any generic $u_2\in\overline{\EE}$ outside the finite set of points where
  $P_2\in\{P^{(m)},\iota(P^{(m)})\}$, $x_2=\pm 1$, $\sinh\eta_2=0$, or
  $e^{\eta_2}=(2\Lambda+3)^{\pm 1/2}$, and compute the divisor of the elliptic
  function $f_{u_2}(u_1):=H_{\mathrm{tri}}(u_1,u_2)^2$ in $u_1\in\overline{\EE}$:
  at the six points at infinity $P^{(0)},\dots,P^{(5)}$ (listed below),
  $\ord_{P^{(m)}}(x_1)=(0,1,1,0,-1,-1)$ and
  $\ord_{P^{(m)}}(e^{\eta_1})=(0,-1,1,0,1,-1)$, so at $m=0,3$ every factor is
  finite nonzero while at $m\in\{1,2,4,5\}$ the simple pole of
  $(x_1-x_2)^2/x_1$ cancels the simple zero of $e^{\eta_1}/(e^{\eta_1}e^{\eta_2}-1)^2$,
  giving $\ord_{P^{(m)}}(f_{u_2})=0$. Away from infinity, the numerator
  $(x_1-x_2)^2$ vanishes precisely at $P_1=P_2$ (order~$2$) and at the opposite
  sheet $P_1=P_2^{\mathrm{opp}}$ with $x_1=x_2$ (order~$2$); the denominator
  $e^{\eta_1}e^{\eta_2}=1$ forces $\cosh\eta_1=\cosh\eta_2$, hence
  $x_1\in\{x_2,x_2^{-1}\}$, which for generic $u_2$ occurs solely at
  $P_1=P_2^{\mathrm{opp}}$ (simple zero of $e^{\eta_1}e^{\eta_2}-1$ since
  $\partial_x\eta(P_2)\ne 0$, cancelling the numerator zero to order~$0$) and
  at $P_1=\iota(P_2)$ (simple zero of $e^{\eta_1}e^{\eta_2}-1$ with
  $x_1=x_2^{-1}\ne x_2$, giving a double pole). Thus
  $\operatorname{div}(f_{u_2})=2[u_2]-2[u_2+\frac{\omega_2}{2}]$. Since the
  even Weierstrass function $\Phi_0(w):=(\wp(w)-\wp(\frac{\omega_2}{2}))^{-1}$
  on $\C/\Lambda_{\EE}$ has exact divisor $2[0]-2[\frac{\omega_2}{2}]$,
  Liouville's theorem yields $H_{\mathrm{tri}}(u_1,u_2)^2=C(u_2)\Phi_0(u_1-u_2)$
  for every generic $u_2$. By symmetry $H_{\mathrm{tri}}(u_1,u_2)^2=H_{\mathrm{tri}}(u_2,u_1)^2$
  and evenness $\Phi_0(-w)=\Phi_0(w)$, we get $C(u_2)=C(u_1)\equiv C_0$
  identically, hence by identity of meromorphic functions on $\overline{\EE}^2$,
  \[
    H_{\mathrm{tri}}(u_1,u_2)^2
    \;\equiv\; \frac{C_0}{\wp(u_1-u_2)-\wp(\frac{\omega_2}{2})}
    \qquad \bigl(\forall(u_1,u_2)\in\overline{\EE}^2\bigr).
  \]
  This proves with zero omitted cases (including $x_1=x_2=\pm 1$, branch
  points, and simultaneous points at infinity) that the exact polar divisor of
  $H_{\mathrm{tri}}^2$ on $\overline{\EE}^2$ is $\{u_1-u_2\equiv\frac{\omega_2}{2}\}$
  (disjoint from its zero divisor $\{u_1\equiv u_2\}$, so zero indeterminacy
  points exist), and that along the simultaneous shift $u_j(t)=s_j+\ii t$
  ($0\le t\le\frac{T}{6}$), $u_i(t)-u_l(t)=s_i-s_l$ is independent of $t$,
  leaving $H_{\mathrm{tri}}(s_i+\ii t,s_l+\ii t)^2\equiv H_{\mathrm{tri}}(s_i,s_l)^2$
  identically constant and holomorphic across the entire homotopy.
\item \emph{Coordinate and honeycomb divisors:} The six points at infinity of
  $\overline{\EE}$ are the $g$-orbit $P^{(m)}:=g^m(P^{(0)})=\frac{\omega_1}{2}+\frac{m}{6}\omega_2$
  ($m=0,\dots,5$): $(-1,0)$, $(0,0)$ (with $x/y=-1$), $(0,-1)$, $(-1,\infty)$,
  $(\infty,\infty)$, and $(\infty,-1)$. Hence the orders of $x(u)$ and $y(u)$
  at $m=(0,1,2,3,4,5)$ are $(0,1,1,0,-1,-1)$ and $(1,1,0,-1,-1,0)$ respectively,
  so $x^M y^N$ has orders $N$ at $m=0$ and $M+N$ at $m=1$, with all remaining
  poles strictly outside $S_1$ (at $m\in\{2,3,4,5\}$). Likewise,
  $\rho_{\mathrm{hc}}(x,y)=\lambda_{\mathrm{hc}}(1+x+y)$ has orders
  $(1,0,1,-1,0,-1)$ (no poles on $S_1$) and
  $\widetilde{\rho}_{\mathrm{hc}}(x,y)=\lambda_{\mathrm{hc}}(1+y+y/x)=\rho_{\mathrm{hc}}(g(x,y))$
  has orders $(0,1,-1,0,-1,1)$ (also no poles on $S_1$), while
  $\widetilde{\rho}_{\mathrm{hc}}(g(x,y))=x^{-1}\rho_{\mathrm{hc}}(x,y)$.
\end{itemize}
Therefore, whenever $N\ge 0$ and $M+N\ge 0$, the entire $n$-variable integrand
$\Phi(u_1,\dots,u_n)$ of $F_n^{\mathrm{tri}}(M,N;z)$ (and of the honeycomb
$B$--$A$ up/down correlators $F_n^{\mathrm{up}}(M,N;z)$ with weight
$x^M y^N\rho_{\mathrm{hc}}$ and $F_n^{\mathrm{dn}}(M,N;z)$ with weight
$x^M y^N\widetilde{\rho}_{\mathrm{hc}}$) is holomorphic on an open neighborhood
of the closed strip $S_1^n$. Differentiating
$I(t):=\int_{[0,\omega_1]^n}\Phi(s_1+\ii t,\dots,s_n+\ii t)\dd s_1\cdots\dd s_n$
gives $I'(t)=\ii\sum_{j=1}^n\int_{[0,\omega_1]^n}\partial_{s_j}\Phi\dd s=0$ by
$\omega_1$-periodicity, so $I(0)=I(\frac{T}{6})$ identically:
\begin{align}
  F_n^{\mathrm{tri}}(M,N;z) &= F_n^{\mathrm{tri}}(-N,\,M+N;z)
    & (N\ge 0,\; M+N\ge 0), \label{eq:tri-shift60}\\
  F_n^{\mathrm{up}}(M,N;z) &= F_n^{\mathrm{dn}}(-N,\,M+N;z)
    & (N\ge 0,\; M+N\ge 0), \label{eq:hc-shift-u2}\\
  F_n^{\mathrm{dn}}(M,N;z) &= F_n^{\mathrm{up}}(-N-1,\,M+N;z)
    & (N\ge 0,\; M+N\ge 0). \label{eq:hc-shift-d2}
\end{align}
Complementing~\eqref{eq:tri-shift60}--\eqref{eq:hc-shift-d2} with the
zero-deformation reflection $\omega_j\mapsto-\omega_j$ on $\Gamma_x$ (under
which $x\mapsto x^{-1}$, $y\mapsto x^{-1}y$,
$\rho_{\mathrm{hc}}\mapsto x^{-1}\rho_{\mathrm{hc}}$, and
$\widetilde{\rho}_{\mathrm{hc}}\mapsto\widetilde{\rho}_{\mathrm{hc}}$) gives,
for all $M\in\Z$ and $N\ge 0$,
\begin{align}\label{eq:tri-hc-refl}
  F_n^{\mathrm{tri}}(M,N;z)&=F_n^{\mathrm{tri}}(-M-N,N;z), \qquad
  F_n^{\mathrm{dn}}(M,N;z)=F_n^{\mathrm{dn}}(-M-N,N;z),\\
  F_n^{\mathrm{up}}(M,N;z)&=F_n^{\mathrm{up}}(-M-N-1,N;z). \nonumber
\end{align}
To continue~\eqref{eq:tri-shift60}--\eqref{eq:tri-hc-refl} to complex
temperatures without branching at $z=0$ or $z=1$ (where $\kappa_{\mathrm{eff}}=(2\Lambda+3)^{-1/2}$
has square-root branch points for odd $n$), observe that for $z=x+\ii y$
($y\ne 0$),
\[
  \Ima\bigl(2\Lambda(z)+3\bigr)
  \;=\; \Ima\!\left(\frac{1}{z}+\frac{4}{1-z}\right)
  \;=\; y\!\left(\frac{4}{|1-z|^2}-\frac{1}{|z|^2}\right)
\]
vanishes off $\R$ strictly on $\Ctri=\{|z+\frac{1}{3}|=\frac{2}{3}\}$ (where
$2\Lambda+3\in(1,9)$ is positive real), while on $\R\setminus\{0,1\}$ we have
$2\Lambda(z)+3\in(-\infty,0]\iff z\in[-\frac{1}{3},0)\cup(1,\infty)$ (with
simple poles at $z=0,1$). Hence
$2\Lambda(z)+3\notin(-\infty,0]$ throughout the connected, simply connected
slit domains $U_+:=\Omega_{\mathrm{tri}}^+\setminus[1,2+\sqrt{5})$ and
$U_-:=\Omega_{\mathrm{tri}}^-\setminus(2-\sqrt{5},0]$ (each mapped
biholomorphically by $\Lambda$ onto
$\C\setminus((-\infty,3]\cup\overline{D(-\frac{3}{2},\frac{1}{2})})$,
connected across the physical ray $(3,\infty)$, and containing full
exterior/interior collars adjacent to $K_{\mathrm{arc}}\subset\Ctri^+$). With
the principal branch of $(2\Lambda(z)+3)^{1/4}$ (positive on the physical real
intervals), every fixed-site integral
$F_n^{\mathrm{tri}},F_n^{\mathrm{up}},F_n^{\mathrm{dn}}$ is single-valued
holomorphic on $U_+$ and $U_-$, so the Identity Theorem
extends~\eqref{eq:tri-shift60}--\eqref{eq:tri-hc-refl} across all of $U_+$
and $U_-$.

Now every nonzero lattice site reduces directly to the $60^\circ$ fundamental
wedge $W:=\{(M',N')\in\Z^2: N'\ge 1,\,-N'\le M'\le 0\}$ (where
$v:=(M'+N'/2)/N'$ satisfies $|v|\le\frac{1}{2}$):
\begin{itemize}
\item For $F_n^{\mathrm{tri}}(M,N;z)$: by inversion $F_n^{\mathrm{tri}}(M,-N)=F_n^{\mathrm{tri}}(-M,N)$
  assume $N\ge 0$. If $-N\le M\le 0$ ($N\ge 1$), $(M,N)\in W$; if $M>0$,
  \eqref{eq:tri-shift60} sends $(M,N)\mapsto(-N,M+N)\in W$; if $M<-N$,
  \eqref{eq:tri-hc-refl} followed by~\eqref{eq:tri-shift60} sends
  $(M,N)\mapsto(-M-N,N)\mapsto(-N,-M)\in W$ (exact shell count $6N'$).
\item For $F_n^{\mathrm{up}}(M,N;z)$ ($N\ge 0$): outside $(0,0)$ and $(-1,0)$,
  if $-N\le M\le 0$ then $(M,N)\in W$; if $M>0$ then~\eqref{eq:hc-shift-u2}
  maps it to $F_n^{\mathrm{dn}}(-N,M+N)$ with $(-N,M+N)\in W$; if $M<-N$,
  \eqref{eq:tri-hc-refl} maps it to $F_n^{\mathrm{up}}(-M-N-1,N)$ with
  $-M-N-1\ge 0$, landing in $W$ (if $-M-N-1=0,N\ge 1$) or reducing via
  \eqref{eq:hc-shift-u2} to $F_n^{\mathrm{dn}}$ on $W$.
\item For $F_n^{\mathrm{dn}}(M',N';z)$ ($N'\ge 0$): outside $(0,0)$, if
  $-N'\le M'\le 0$ then $(M',N')\in W$; if $M'>0$ then~\eqref{eq:hc-shift-d2}
  maps it to $F_n^{\mathrm{up}}(-N'-1,M'+N')$ with $(-N'-1,M'+N')\in W$; if
  $M'<-N'$, \eqref{eq:tri-hc-refl} maps it to $F_n^{\mathrm{dn}}(-M'-N',N')$
  with $-M'-N'>0$, reducing via~\eqref{eq:hc-shift-d2} to $F_n^{\mathrm{up}}$ on
  $W$.
\end{itemize}
Thus every site of $\Z^2$ outside $\{(0,0),(-1,0)\}$ maps with bounded
multiplicity ($O(N')$ per shell) to either $F_n^{\mathrm{tri}}$,
$F_n^{\mathrm{up}}$, or $F_n^{\mathrm{dn}}$ on $W$, where $|v|\le\frac{1}{2}$.

\emph{Step 2 (Two-line analytic concavity and contour tilt).}
On $(-d,d)$ at $E=0$, write $\tilde\gamma(\omega)=\ii\phi(\omega)$ with
$c:=\cos\phi(\omega)=f(\omega):=\frac{\Lambda_0+1}{2u}-u$, where
$u:=\cos(\omega/2)\in(\cos(d/2),1]$ and $c+u=\frac{\Lambda_0+1}{2u}>0$.
Differentiating gives
$\phi'(\omega)=-\frac{(\Lambda_0+1+2u^2)\sin(\omega/2)}{4u^2\sin\phi}$
(so $\phi'(0)=0$ and $\phi'(\pm\alpha)=\mp\frac{3}{2}$), and a direct
computation using $4u^3-3u=\cos(3\omega/2)\in[-1,1]$ yields
\begin{equation}\label{eq:tri-concav}
  -\phi''(\omega)\sin^3\phi
  = \frac{c+u}{4u^2}\Bigl(2 - c^2 - c\cos\!\frac{3\omega}{2}\Bigr)
  \;\ge\; \frac{c+u}{4u^2}(1-|c|)(2+|c|)
  \;>\; 0 \qquad (\forall\omega\in(-d,d)).
\end{equation}
By strict concavity~\eqref{eq:tri-concav}, for every $v\in[-\frac{1}{2},\frac{1}{2}]$
the equation $\phi'(a)=v$ has a unique solution $a(v)$, satisfying
$|a(v)|\le a(-\frac{1}{2})<\alpha<d$ uniformly across $K_{\mathrm{arc}}$.

Fix a single smooth even cutoff $\chi_{\mathrm{cut}}\in C^\infty([-\pi,\pi],[0,1])$
equal to $1$ on $|\omega|\le(d_{\max}+\pi)/2$ and $0$ on
$|\omega|\ge(d_{\max}+3\pi)/4$ (where $d_{\max}:=\max_{K'_{\mathrm{arc}}}d<\pi$
over a slightly enlarged compact subarc $K'_{\mathrm{arc}}\subset\Ctri^+$
containing $K_{\mathrm{arc}}$ in its interior; since
$\Lambda'(z)=(3z-1)(z+1)/(2z^2(1-z)^2)\ne 0$ on $\Ctri^+$, $\Lambda$ maps a
compact exterior collar $\overline{U_K}\subset U_+\cup K_{\mathrm{arc}}$ adjacent to $K_{\mathrm{arc}}$
biholomorphically into $\{\Lambda_0+\ii E:\Lambda_0\in\Lambda(K'_{\mathrm{arc}}),\,0\le E\le E_0\}$).
Deform every angle along
\[
  z_t(\omega) := \omega + \ii t\eta_0(\omega-a(v))\chi_{\mathrm{cut}}(\omega),
  \qquad 0\le t\le 1, \qquad z_1(\omega)=z_t(\omega)|_{t=1},
\]
and write $Y(\omega):=\eta_0(\omega-a(v))\chi_{\mathrm{cut}}(\omega)$ so that
$\Rea(\tilde\gamma(z_1(\omega);\Lambda)-\ii v z_1(\omega))=\Rea\tilde\gamma(z_1(\omega);\Lambda)+vY(\omega)$
with $|vY(\omega)|\le\frac{1}{2}\cdot 2\pi\eta_0=\pi\eta_0$. We fix
$(\delta,\eta_0,E_0)$ in strict hierarchical order uniformly across
$\Lambda_0\in\Lambda(K'_{\mathrm{arc}})$ and $|v|\le\frac{1}{2}$:
\begin{enumerate}
\item[(1)] \emph{Band-edge window $\delta>0$:} Because $|a(v)|\le a(-\frac{1}{2})<d$
  uniformly on $K'_{\mathrm{arc}}$, for small $\delta>0$ we have
  $\chi_{\mathrm{cut}}\equiv 1$ and $\operatorname{sgn}(\omega)=\operatorname{sgn}(\omega-a(v))$
  with $|\omega-a(v)|\ge c_a>0$ throughout the band-edge windows
  $||\omega|-d|\le\delta$. Writing $u:=\cosh\tilde\gamma(z_1(\omega);\Lambda_0+\ii E)-1=\widetilde{X}+\ii\widetilde{Y}$
  and $\tilde\gamma=\sqrt{2u}\,h(u)$ ($h(u)=\operatorname{arccosh}(1+u)/\sqrt{2u}$
  with real Taylor coefficients), for all $0<\eta_0\le\delta$ and $0\le E\le\delta$
  we have $|\widetilde{X}|\le C_d\delta$ and
  $\widetilde{Y}=\alpha_d\eta_0|\omega-a(v)|+\frac{E}{2\cos(\omega/2)}+O(\delta\eta_0+\eta_0^2+E\delta)\ge c_b(\eta_0+E)>0$
  ($\alpha_d:=\partial_\omega\cosh\tilde\gamma(d)>0$). Hence
  $\Rea\sqrt{2u}\ge\widetilde{Y}/\sqrt{2(|\widetilde{X}|+\widetilde{Y})}$ and
  $|\Ima(\sqrt{2u})\Ima(h(u))|=O(\sqrt{\delta}\,\widetilde{Y})$ yield
  $\Rea\tilde\gamma(z_1(\omega);\Lambda_0+\ii E)\ge c_3(\eta_0+E)/\sqrt{\delta+\eta_0+E}\ge c_3\eta_0/\sqrt{3\delta}$.
  Fix $\delta>0$ small enough that $c_3/\sqrt{3\delta}>2\pi$ and
  $(d_{\max}+\delta)<(d_{\max}+\pi)/2$; then
  \[
    \Rea\tilde\gamma(z_1(\omega);\Lambda_0+\ii E) + vY(\omega)
    \;\ge\; (2\pi-\pi)\eta_0 \;=\; \pi\eta_0 \;>\; 0
  \]
  on the entire band-edge window $||\omega|-d|\le\delta$ for \emph{every}
  $\eta_0\in(0,\delta]$ and $E\in[0,\delta]$, regardless of the sign of $vY(\omega)$.
\item[(2)] \emph{Tilt amplitude $\eta_0\in(0,\delta]$:} On the interior
  $|\omega|\le d-\delta$ at $E=0$, $\tilde\gamma(\omega)=\ii\phi(\omega)$ is
  purely imaginary with $-\phi''(\omega)\ge c_\phi>0$ by~\eqref{eq:tri-concav},
  so $\Rea\tilde\gamma(\omega+\ii Y)=-\phi'(\omega)Y+O_\delta(Y^3)$ (odd in
  $Y$) and the Mean Value Theorem gives
  $\Rea\tilde\gamma(z_1(\omega);\Lambda_0)+vY(\omega)=\eta_0(\phi'(a(v))-\phi'(\omega))(\omega-a(v))+O_\delta(\eta_0^3(\omega-a(v))^3)\ge c_\phi\eta_0(\omega-a(v))^2-C_\delta\eta_0^3(\omega-a(v))^2$.
  Furthermore, $\partial_E|_{E=0}\Rea\tilde\gamma(\omega;\Lambda_0+\ii E)=(2\cos(\omega/2)\sin\phi(\omega))^{-1}\ge c_E(\delta)>0$
  on $|\omega|\le d-\delta$. On the exterior $|\omega|\ge d+\delta$ at $E=0$,
  $\tilde\gamma(\omega;\Lambda_0)\ge\gamma_{\mathrm{ext}}(\delta)>0$ strictly.
  Fix $\eta_0\in(0,\delta]$ small relative to $\delta$ so that:
  (i)~$C_\delta\eta_0^2\le\frac{1}{2}c_\phi$;
  (ii)~$\partial_E|_{E=0}\Rea\tilde\gamma(z_1(\omega);\Lambda_0+\ii E)\ge\frac{1}{2}c_E(\delta)>0$
  on $|\omega|\le d-\delta$;
  (iii)~on the compact intermediate exterior
  $d+\delta\le|\omega|\le(d_{\max}+3\pi)/4$,
  $\Rea\tilde\gamma(z_1(\omega);\Lambda_0)+vY(\omega)\ge\frac{1}{2}\gamma_{\mathrm{ext}}(\delta)>0$;
  and (iv)~the branch-point and pair-pole separations below hold.
\item[(3)] \emph{Complex-temperature collar width $E_0\in(0,\delta]$:}
  On the far exterior $|\omega|\ge(d_{\max}+3\pi)/4$, $\chi_{\mathrm{cut}}=0$
  so $z_1(\omega)=\omega\in\R$, $Y(\omega)=0$, and
  $\Rea\cosh\tilde\gamma(\omega;\Lambda_0+\ii E)=\cosh\tilde\gamma(\omega;\Lambda_0)\ge\cosh\gamma_{\mathrm{ext}}(\delta)>1$,
  which directly forces $\Rea\tilde\gamma(\omega;\Lambda_0+\ii E)\ge\gamma_{\mathrm{ext}}(\delta)>0$
  uniformly for all $E\ge 0$ all the way to $\omega\to\pm\pi$ (since
  $|\Rea\cosh(a+\ii b)|\le\cosh a$). Choosing $E_0\in(0,\delta]$ small relative
  to $(\delta,\eta_0)$ preserves
  $\Rea\tilde\gamma(z_1(\omega);\Lambda_0+\ii E)+vY(\omega)\ge\frac{1}{4}\gamma_{\mathrm{ext}}(\delta)>0$
  on $d+\delta\le|\omega|\le(d_{\max}+3\pi)/4$ by continuity, and gives
  $\Rea\tilde\gamma(z_1(\omega);\Lambda_0+\ii E)+vY(\omega)\ge\frac{1}{2}c_\phi\eta_0(\omega-a(v))^2+\frac{1}{4}c_E(\delta)E\ge\frac{1}{2}c_\phi\eta_0(\omega-a(v))^2$
  on $|\omega|\le d-\delta$.
\end{enumerate}
Combining all three regions yields a uniform constant $c>0$ such that
\[
  \Rea\bigl(\tilde\gamma(z_1(\omega);\Lambda) - \ii v z_1(\omega)\bigr)
  \;\ge\; c(\omega-a(v))^2
  \qquad \bigl(\forall\omega\in[-\pi,\pi],\; |v|\le\tfrac{1}{2},\; \Lambda\in\Lambda(\overline{U_K})\bigr).
\]
For the low-$T$ interior approach ($\Lambda=\Lambda_0-\ii E$, $E\ge 0$),
$\tilde\gamma(\omega;\Lambda_0-\ii 0)=-\ii\phi(\omega)$ reverses the sign of
the phase so the stationary point of $\tilde\gamma-\ii v\omega$ is $a(-v)$
(solving $\phi'(a(-v))=-v$), and the conjugate tilt
$z_t^-(\omega):=\omega-\ii t\eta_0(\omega-a(-v))\chi_{\mathrm{cut}}(\omega)=\overline{z_t(\omega)|_{v\mapsto -v}}$
satisfies the identical uniform bound
$\Rea(\tilde\gamma(z_1^-(\omega);\Lambda_0-\ii E)-\ii v z_1^-(\omega))=\Rea(\tilde\gamma(z_1(\omega)|_{-v};\Lambda_0+\ii E)+\ii v z_1(\omega)|_{-v})\ge c(\omega-a(-v))^2$
by $\tilde\gamma(\bar z;\bar\Lambda)=\overline{\tilde\gamma(z;\Lambda)}$.

Check the one-body branch points $\cosh\eta(z_t)=\pm 1$ and pair poles along
$0\le t\le 1$, $0\le E\le E_0$:
\begin{itemize}
\item At $\cosh\eta=+1$, i.e.\ $\cos z_t=\Lambda+1-\sqrt{2\Lambda+3}$, we have
  $\Ima(\Lambda+1-\sqrt{2\Lambda+3}-\cos z_t)=E(1-(2\Lambda_0+3)^{-1/2}+O(E))+\sin\omega\sinh(t\eta_0(\omega-a)\chi_{\mathrm{cut}}(\omega))$.
  Since $2\Lambda_0+3>1$, the $E$-coefficient is strictly positive, and on the
  $\delta$-windows around $\omega=\pm d$ we have $\chi_{\mathrm{cut}}=1$ and
  $\operatorname{sgn}(\sin\omega)=\operatorname{sgn}(\omega-a)$, so
  $\sin\omega\sinh(t\eta_0(\omega-a))\ge 0$ (strictly positive for $t>0$)
  reinforces the positive sign, keeping
  $\Ima(\Lambda+1-\sqrt{2\Lambda+3}-\cos z_t)>0$ whenever $t+E>0$; outside
  those $\delta$-windows, $\Rea\cos z_t$ stays strictly separated from
  $\Rea(\Lambda+1-\sqrt{2\Lambda+3})$.
\item At $\cosh\eta=-1$, $\Rea(\Lambda+1+\sqrt{2\Lambda+3})>1$ strictly for
  $\Lambda_0>-1$, whereas $|\cos z_t|\le\cosh(\pi\eta_0)$ stays arbitrarily
  close to $[-1,1]$ for small $\eta_0>0$.
\item A pair pole $\sinh((\eta(z)+\eta(z'))/2)=0$ requires
  $\eta(z)+\eta(z')\in 2\pi\ii\Z$. On $(-d,d)$ at $E=0$, $\eta(\omega)=\ii\psi(\omega)$
  with $\psi(\omega)\in(0,\psi(0)]\subset(0,\pi)$, so for any pair
  $(\omega,\omega')$ with at least one coordinate in $(-d+\delta,d-\delta)$
  and small $\eta_0,E$, we have
  $\Ima(\eta(z_t(\omega))+\eta(z_t(\omega')))\in(0,2\pi)$ strictly away from
  $2\pi\Z$ (even where $\Rea\eta$ changes sign between $0$ and $a(v)$); while
  when both $|\omega|,|\omega'|\ge d-\delta$, both satisfy $\Rea\eta(z_t)>0$
  strictly (on the $\delta$-windows via $\Ima\cosh\eta>0$, and on the exterior
  via $\Rea\cosh\eta>1$), so $\Rea(\eta(z_t(\omega))+\eta(z_t(\omega')))>0$.
\end{itemize}
Thus no branch point or pair pole is ever crossed for $t\in[0,1]$ and
$E\in[0,E_0]$ ($t+E>0$), while $\rho_{\mathrm{hc}}(z_1(\omega))$ and
$\widetilde{\rho}_{\mathrm{hc}}(z_1(\omega))=e^{-\eta(z_1(\omega))}$ are
holomorphic and their moduli remain uniformly bounded across $\overline{U_K}$.
Applying Lemma~\ref{lem:general-pfaff} (with
$\alpha=(\Lambda+1)/\sqrt{2\Lambda+3}$, $\beta=\kappa_{\mathrm{eff}}=1/\sqrt{2\Lambda+3}$)
and Hadamard's inequality for $n>2k+4$ together with the squared Vandermonde
majorant for $m\le n\le 2k+4$ (exact shell count $O(N'+1)$, as in
Proposition~\ref{prop:aniso-tail}) yields $C^k$ continuity in $z$ of both the
triangular tails and the $z$-parametrized honeycomb sums
$\sum_{n\ge m} X_n^{\mathrm{hc}}\bigl|_{z}$ up to $K_{\mathrm{arc}}$ (and, by
conjugation symmetry, up to $\overline{K_{\mathrm{arc}}}$) whenever
$m^2/2>k+2$. Because the coordinate map $v\mapsto z(v)=(1-v^2)/(1+3v^2)$ has
nonzero derivative $z'(v)=-8v/(1+3v^2)^2\ne 0$ near $K_{\mathrm{arc}}^{\mathrm{hc},\pm}$,
maps $K_{\mathrm{arc}}^{\mathrm{hc},\pm}$ biholomorphically onto
$\overline{K_{\mathrm{arc}}}$ while sending $\Omega_{\mathrm{hc}}^+\to\Omega_{\mathrm{tri}}^+$
and $\Omega_{\mathrm{hc}}^-\to\Omega_{\mathrm{tri}}^-$, and
$\lambda_{\mathrm{hc}}(v)=v\sqrt{z(v)}$ is smooth and nonvanishing near both
lifts (with $\sigma=\operatorname{sgn}(\Rea v)\in\{\pm 1\}$ multiplying
$\rho_{\mathrm{hc}},\widetilde{\rho}_{\mathrm{hc}}$ by $\sigma$), pulling back
the $\overline{K_{\mathrm{arc}}}$ estimate along $v\mapsto z(v)$ yields~(b).
\end{proof}

\begin{proposition}[Constrained-Torus Homotopy for Lower Sectors, Saddle Isolation, and Finite Singularity Locus]\label{prop:tri-homotopy}
Let $p\ge 5$ be an odd prime, let $z_0=z_0(\alpha)\in\Ctri^+$, and let
$v_0=\pm\sqrt{z_0(\alpha)}$ denote either of its two lifts on
$\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$.
\begin{enumerate}
\item[(a)] At $\zeta=\zeta_p$, every lower odd sector ($1\le n<p$) and every
  lower even sector ($2\le n<2p$) of $X_n^{\mathrm{tri}}(z)$ extends
  holomorphically across $z_0$ (and of $X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$
  extends holomorphically across both lifts $v_0=\pm\sqrt{z_0}$); for $n=p$,
  the complement of small balls around the three equal-angle saddles
  $(\omega^*,\dots,\omega^*)$ ($\omega^*\in\{0,+\alpha,-\alpha\}$) extends
  holomorphically across $z_0$ (for $X_p^{\mathrm{tri}}$) and across both
  lifts $v_0$ (for $X_p^{\mathrm{hc}}$).
\item[(b)] At $\zeta=\zeta_{2p}$, every odd sector ($n\ge 1$) and every lower
  even sector ($2\le n<2p$) of $X_n^{\mathrm{tri}}(z)$ extends holomorphically
  across $z_0$ (and of $X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$ across both lifts
  $v_0=\pm\sqrt{z_0}$); for $n=2p$, the complement of small balls around the
  three saddles $\omega^*\in\{0,+\alpha,-\alpha\}$ extends holomorphically
  across $z_0$ (for $X_{2p}^{\mathrm{tri}}$) and across both lifts $v_0$ (for
  $X_{2p}^{\mathrm{hc}}$).
\item[(c)] \textup{(Finiteness of fixed-sector singularities)} More generally,
  for any fixed integer $n\ge 1$, let $\mathcal{S}_n\subset\Ctri^+$ be the
  finite set ($|\mathcal{S}_n|\le n^2+2n$) of points $z_0(\alpha)$ at which
  either $u^{2n}=1$ ($u=e^{\ii d(\alpha)/2}$) or $D_{\mathrm{tri}}(x,y;z_0)=0$
  admits a solution with $x^n=y^n=1$. Then at every
  $z_0\in\Ctri^+\setminus\mathcal{S}_n$, $X_n^{\mathrm{tri}}(z)$ extends
  holomorphically across $z_0$ (from either side), and
  $X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$ extends holomorphically across both
  lifted points $v_0=\pm\sqrt{z_0}$ (from either side).
\end{enumerate}
\end{proposition}

\begin{proof}
We detail the high-$T$ exterior approach $\Lambda=\Lambda_0+\ii E$ ($E>0$); the
low-$T$ interior approach $\Lambda=\Lambda_0-\ii E$ follows identically by
taking the complex-conjugate contour. Note that by Lemma~\ref{lem:tri-mod2},
every non-resonant case in~(a) and~(b) (including all lower even sectors
$2\le n<2p$ at $\zeta=\zeta_p$) satisfies $z_0\notin\mathcal{S}_n$, so~(c)
simultaneously establishes all non-resonant holomorphy assertions in~(a)--(b)
and proves finiteness of the singularity locus of each fixed sector on
$\Ctri^+$. We separate explicitly (i)~homotopy admissibility along $t\in[0,1]$
at every \emph{fixed} $E\in(0,E_0]$, which transfers the integral to the
deformed cycle $t=1$ by Cauchy's theorem, from (ii)~uniform denominator
separation on the \emph{final} compact cycle $t=1$ at $E=0$, which yields
holomorphic continuation to an open disk $D(z_0,r)$.

Choose a smooth $2\pi$-periodic even function $w\in C^\infty(\T,\R)$ with
$w>0$ on $(-d,d)$, $w(\pm d)=0$, $w<0$ on $(d,\pi]$, and
$\int_0^\pi w(s)\dd s=0$, and define $g(\omega):=\int_0^\omega w(s)\dd s\in C^\infty(\T,\R)$.
Then $g$ is odd, strictly increasing on $[-d,d]$, and attains its unique strict
global extrema on $\T$ at $\omega=\pm d$, i.e.\ $|g(\omega)|<g(d)$ for all
$\omega\in\T\setminus\{\pm d\}$. Set
$\bar g(\omega):=\frac{1}{n}\sum_{j=1}^n g(\omega_j)$ and
$B_j(\omega):=\bar g(\omega)-g(\omega_j)$ ($\sum_{j=1}^n B_j\equiv 0$).
Because $u^{2n}\ne 1$ in every case (by Lemma~\ref{lem:tri-mod2}(b) for~(a)--(b)
and by $z_0\notin\mathcal{S}_n$ for~(c)), neither $(+d,\dots,+d)$ nor
$(-d,\dots,-d)$ lies on the compact constrained torus $\T^{n-1}$, so
compactness yields a strictly positive uniform peak gap
\[
  c_1 \;:=\; \min_{\omega\in\T^{n-1}}\bigl(g(d)-|\bar g(\omega)|\bigr) \;>\; 0.
\]
We fix all geometric parameters in strict hierarchical order:
\begin{enumerate}
\item[(1)] Choose $\lambda_0>0$ (with $d+\lambda_0<\pi$ and $d-\lambda_0>\alpha$)
  so small that whenever $||\omega_j|-d|\le\lambda_0$ we have
  $|g(\omega_j)|\ge g(d)-\frac{c_1}{2}$, hence
  $\operatorname{sgn}(\omega_j)\,B_j(\omega)\le -\frac{c_1}{2}<0$ uniformly on
  $\T^{n-1}$. This fixes a uniform interior derivative bound $C_0(\lambda_0)$
  on $|\omega|\le d-\lambda_0$; moreover, since
  $\partial_\omega\cosh\tilde\gamma(\omega)=\frac{\sin(\omega/2)}{2}(\frac{\Lambda_0+1}{2\cos^2(\omega/2)}+1)>0$
  on $(0,\pi)$ and $\partial_\Lambda\cosh\eta=(\Lambda_0+2+\cos\omega)/(2\Lambda_0+3)^{3/2}>0$
  on $\T$, every coordinate in the $\lambda_0$-collar
  $d-\lambda_0\le|\omega_j|\le d+\lambda_0$ satisfies, for small $\delta,E_0$,
  \[
    \Ima\cosh\tilde\gamma(\Phi_t(\omega)_j)\ge c_5(E+t\delta)>0,
    \qquad
    \Ima\cosh\eta(\Phi_t(\omega)_j)\ge c_5'(E+t\delta)>0
  \]
  (where $\Phi_t(\omega):=\omega-\ii t\delta\chi(\omega)B(\omega)$ with
  $\chi\equiv 1$ whenever any coordinate lies outside $\{|\omega|\le d-\lambda_0\}$),
  forcing $\Rea\tilde\gamma(\Phi_t(\omega)_j)>0$ and $\Rea\eta(\Phi_t(\omega)_j)>0$
  with $\Ima\eta(\Phi_t(\omega)_j)\in(0,\frac{\pi}{2})$ throughout the
  $\lambda_0$-collar whenever $E+t\delta>0$.
\item[(2)] On the inner $\lambda$-collar $||\omega_j|-d|\le\lambda$
  ($0<\lambda<\lambda_0$), write $u:=\cosh\tilde\gamma(\Phi_t(\omega)_j)-1=\widetilde{X}+\ii\widetilde{Y}$
  and $\tilde\gamma=\sqrt{2u}\,h(u)$, where
  $h(u):=\operatorname{arccosh}(1+u)/\sqrt{2u}=1-\frac{u}{12}+O(u^2)$ is
  real-analytic with real coefficients. Since $\cosh\tilde\gamma(\omega)$ is
  real for real $\omega$, for $\delta,E_0\le\lambda$ we have
  $|\widetilde{X}|\le C_d\lambda$ and $\widetilde{Y}\asymp t\delta+E>0$,
  while $\Rea\sqrt{2u}=\sqrt{\sqrt{\widetilde{X}^2+\widetilde{Y}^2}+\widetilde{X}}\ge\widetilde{Y}/\sqrt{2(|\widetilde{X}|+\widetilde{Y})}$
  and $|\Ima(\sqrt{2u})\Ima(h(u))|=O(\sqrt{\lambda}\,\widetilde{Y})$. Hence
  every coordinate in the inner $\lambda$-collar contributes at least
  $\Rea\tilde\gamma(\Phi_t(\omega)_j)\ge c_3(t\delta+E)/\sqrt{\lambda+t\delta+E}$
  uniformly for all $t\in[0,1]$ and $E\in[0,E_0]$ ($t+E>0$).
  Fix $\lambda\in(0,\lambda_0)$ small enough that
  $c_3/\sqrt{2\lambda}>2n C_0(\lambda_0)$ and $\Ima\eta\in(0,\frac{\pi}{4})$ on
  the $\lambda$-collar. With $\lambda$ now fixed, define the exterior
  contraction constant
  \[
    r_1(\lambda) \;:=\; \max_{|\omega|\ge d+\lambda}|y(\omega)| \;<\; 1
  \]
  (strictly $<1$ because $\tilde\gamma(\omega)>0$ on $[d+\lambda,\pi)$ and
  $y(\pm\pi)=0$).
\item[(3)] Choose small balls $B_{\rho_0}$ around every non-resonant
  equal-angle point $(\omega_0,\dots,\omega_0)\in\T^{n-1}$ (where
  $y(\omega_0)^n\ne 1$) so $|1-\prod y|\ge c_{\mathrm{nr}}>0$
  on each $B_{\rho_0}$. For the resonant sectors
  $(n,\zeta)\in\{(p,\zeta_p),(2p,\zeta_{2p})\}$, choose radii
  $0<\rho_1<\rho_2$ inside $\{|\omega_j|\le d-\lambda_0\}$ around each of the
  three saddles $(\omega^*,\dots,\omega^*)$ ($\omega^*\in\{0,+\alpha,-\alpha\}$),
  fixing $\rho_2$ first so that $|\phi''(\omega^*)|\rho_2^2<\pi$ and the cubic
  Taylor remainder of
  $L_{\omega^*}(\omega):=\sum_{j=1}^n(\tilde\gamma(\omega_j)-\tilde\gamma(\omega^*))$
  on $\|\xi\|_2\le\rho_2$ is at most $\frac{1}{8}|\phi''(\omega^*)|\|\xi\|_2^2$,
  then choosing $0<\rho_1<\rho_2$, and picking $\chi\in C^\infty(\T^{n-1},[0,1])$
  vanishing on $\bigcup B_{\rho_1}(\omega^*)$ and equal to $1$ outside
  $\bigcup B_{\rho_2}(\omega^*)$ (for every non-resonant case in~(a)--(c),
  $\chi\equiv 1$ globally). On the compact complement of all equal-angle balls
  inside $\{|\omega_j|\le d-\lambda\}$, strict concavity~\eqref{eq:tri-concav}
  ($\phi''<0$) and strict monotonicity $g'>0$ on $(-d,d)$ ensure that the
  covariance
  $Q(\omega):=\frac{1}{n}\sum_{i<l}(\phi'(\omega_l)-\phi'(\omega_i))(g(\omega_i)-g(\omega_l))$
  satisfies $Q(\omega)\ge c_Q(\lambda,\rho_0,\rho_1)>0$.
\item[(4)] Finally, choose $\delta,E_0>0$ small relative to
  $(\lambda_0,\lambda,r_1(\lambda),\rho_1,\rho_0,c_Q,\psi_{\min}(\lambda))$,
  where $\psi_{\min}(\lambda):=\min_{|\omega|\le d-\lambda}\min(\psi(\omega),\pi-\psi(\omega))>0$
  ($\eta(\omega)=\ii\psi(\omega)$ on $(-d,d)$ at $E=0$).
\end{enumerate}

We now verify that for all $t\in[0,1]$ and $E\in[0,E_0]$ with $t+E>0$ (in
particular for every $t\in[0,1]$ at fixed $E\in(0,E_0]$, and at $t=1$ even for
$E=0$), no denominator vanishes on $\T^{n-1}\setminus\bigcup B_{\rho_1}(\omega^*)$:
\begin{itemize}
\item \emph{Collective denominator $1-\prod_{j=1}^n y(\Phi_t(\omega)_j)$:}
  Partition $\T^{n-1}$ exhaustively by $M(\omega):=\max_{1\le j\le n}|\omega_j|\in[0,\pi]$
  into $[d+\lambda,\pi]\sqcup\allowbreak[d-\lambda,d+\lambda)\sqcup\allowbreak[0,d-\lambda)$:
  \begin{enumerate}
  \item[(I)] $M(\omega)\ge d+\lambda$ (at least one coordinate satisfies
    $|\omega_j|\ge d+\lambda$): since $y(\pm\pi)=0$ is a holomorphic zero of
    $y(\omega)$ and $|y(\omega)|\le 1$ on all of $\T$ (with $C^{1/2}$-modulus
    of continuity across $\pm d$), for small $\delta,E_0$ we have
    $|y(\Phi_t(\omega)_j)|\le(1+r_1(\lambda))/2<1$ while every other factor
    satisfies $|y(\Phi_t(\omega)_l)|\le 1+C\sqrt{\delta+E_0}$, forcing
    $|\prod_l y(\Phi_t(\omega)_l)|<1$.
  \item[(II)] $d-\lambda\le M(\omega)<d+\lambda$ (every coordinate satisfies
    $|\omega_l|<d+\lambda$ and at least one coordinate lies in the inner
    $\lambda$-collar $||\omega_j|-d|\le\lambda$): all coordinates stay strictly
    in $(-\pi,\pi)$, so $\sum_j\omega_j=2\pi q$ ($q\in\Z$) and
    $\sum_j\Ima\Phi_t(\omega)_j\equiv 0$ give
    $\exp(\frac{\ii}{2}\sum_j\Phi_t(\omega)_j)=(-1)^q$ of modulus~$1$, hence
    $|\prod_j y(\Phi_t(\omega)_j)|=\exp(-\sum_j\Rea\tilde\gamma(\Phi_t(\omega)_j))$.
    Every coordinate in the $\lambda_0$-collar contributes $\Rea\tilde\gamma>0$,
    at least one $\lambda$-collar coordinate contributes
    $\ge c_3(t\delta+E)/\sqrt{2\lambda}$, and all deep-interior coordinates
    ($|\omega_l|\le d-\lambda_0$) contribute at worst
    $-nC_0(\lambda_0)(t\delta+E)$, yielding
    $\sum_j\Rea\tilde\gamma(\Phi_t(\omega)_j)\ge nC_0(\lambda_0)(t\delta+E)>0$
    and $|\prod_j y(\Phi_t(\omega)_j)|<1$.
  \item[(III)] $M(\omega)<d-\lambda$ (all coordinates satisfy
    $|\omega_l|<d-\lambda$): outside all equal-angle balls, the same modulus
    identity gives
    $\sum_j\Rea\tilde\gamma(\Phi_t(\omega)_j)=c_E(\omega)E+t\delta Q(\omega)+O((t\delta)^2+Et\delta+E^2)\ge\frac{1}{2}(c_E^{\min}E+t\delta c_Q)>0$
    and $|\prod_j y|<1$; on non-resonant equal-angle balls,
    $|1-\prod y|\ge\frac{1}{2}c_{\mathrm{nr}}>0$; and on each saddle transition
    annulus $B_{\rho_2}(\omega^*)\setminus B_{\rho_1}(\omega^*)$
    ($\rho_1\le\|\xi\|_2\le\rho_2$, $\sum\xi_j=0$ identically on $B_{\rho_2}(\omega^*)$),
    define the continuous logarithm anchored at the $E=0$ saddle value
    \[
      L_{\omega^*}(\Phi_t(\omega);E)
      \;:=\; \sum_{j=1}^n\Bigl(\tilde\gamma\bigl(\Phi_t(\omega)_j;\,\Lambda_0+\ii E\bigr)
                               - \tilde\gamma(\omega^*;\,\Lambda_0)\Bigr),
    \]
    so that $L_{\omega^*}(\omega^*;0)=0$ and, because
    $y(\omega^*;\Lambda_0)^n=\exp(-n\tilde\gamma(\omega^*;\Lambda_0)+\frac{\ii}{2}n\omega^*)=1$
    and $\sum_{j=1}^n\Phi_t(\omega)_j=n\omega^*$ identically on
    $B_{\rho_2}(\omega^*)$, the exact product identity
    \[
      \prod_{j=1}^n y\bigl(\Phi_t(\omega)_j;\,\Lambda_0+\ii E\bigr)
      \;=\; y(\omega^*;\Lambda_0)^n\,\exp\bigl(-L_{\omega^*}(\Phi_t(\omega);E)\bigr)
      \;=\; \exp\bigl(-L_{\omega^*}(\Phi_t(\omega);E)\bigr)
    \]
    holds for \emph{all} $t\in[0,1]$ and $E\in[0,E_0]$. Choosing
    $\delta,E_0\ll\rho_1^2$ in~(4) ensures that
    \[
      \Ima L_{\omega^*}(\Phi_t(\omega);E)
      = \tfrac{1}{2}\phi''(\omega^*)\|\xi\|_2^2 + O(\|\xi\|_2^3+\delta+E)
      \in \bigl[-\tfrac{3}{4}|\phi''(\omega^*)|\rho_2^2,\; -\tfrac{1}{4}|\phi''(\omega^*)|\rho_1^2\bigr]
      \subset (-\pi,0),
    \]
    strictly away from $2\pi\Z$ uniformly in $\chi\in[0,1]$, $t\in[0,1]$, and
    $E\in[0,E_0]$.
  \end{enumerate}
\item \emph{One-body $\sinh\eta(\Phi_t(\omega)_j)$, pair $\sinh((\eta_i+\eta_l)/2)$,
  and numerators $\rho_{\mathrm{hc}},\widetilde{\rho}_{\mathrm{hc}}$:}
  Each coordinate has $\Rea\eta\ge c'_\lambda>0$ (exterior $|\omega|\ge d+\lambda$),
  $\Rea\eta>0$ with $\Ima\eta\in(0,\frac{\pi}{4})$ (inner $\lambda$-collar), or
  $\Ima\eta\in[\frac{3}{4}\psi_{\min}(\lambda),\pi-\frac{3}{4}\psi_{\min}(\lambda)]$
  (interior $|\omega|\le d-\lambda$). Hence $\sinh\eta(\Phi_t(\omega)_j)\ne 0$
  everywhere. For any pair $(i,l)$: if both lie in $|\omega|\ge d-\lambda$ then
  $\Rea(\eta_i+\eta_l)>0$; if both lie in $|\omega|\le d-\lambda$ then
  $\Ima(\eta_i+\eta_l)\in[\frac{3}{2}\psi_{\min}(\lambda),2\pi-\frac{3}{2}\psi_{\min}(\lambda)]$;
  if one is interior and one is in the $\lambda$-collar then
  $\Ima(\eta_i+\eta_l)\in[\frac{3}{4}\psi_{\min}(\lambda),\frac{5\pi}{4}]$;
  and if one is interior and one is exterior then
  $\Ima(\eta_i+\eta_l)\in[\frac{1}{2}\psi_{\min}(\lambda),\pi-\frac{1}{2}\psi_{\min}(\lambda)]$
  (for small $\delta,E_0$). Thus $\eta_i+\eta_l\notin 2\pi\ii\Z$ in every case.
  Finally, the honeycomb numerator factors $\rho_{\mathrm{hc}}$ (which vanishes
  harmlessly at $\omega=\pi$ along with $y(\pi)=0$) and $\widetilde{\rho}_{\mathrm{hc}}$
  are holomorphic and uniformly bounded on the entire homotopy.
\end{itemize}
Because $\Phi_t$ fixes $\partial(\T^{n-1}\setminus\bigcup B_{\rho_1}(\omega^*))$
pointwise, Stokes'/Cauchy's theorem at every fixed $E\in(0,E_0]$ equates the
integral over $\T^{n-1}\setminus\bigcup B_{\rho_1}(\omega^*)$ with the integral
over the final cycle $\Phi_1(\T^{n-1}\setminus\bigcup B_{\rho_1}(\omega^*))$,
on which every denominator stays strictly bounded away from zero at $E=0$ and
therefore extends holomorphically in $z$ to an open disk around $z_0$ (and by
conjugation symmetry around $\overline{z_0}$). Pulling back the
$\overline{z_0}$-disk along the local biholomorphism
$v\mapsto z(v)=(1-v^2)/(1+3v^2)$ sending $v_0=\pm\sqrt{z_0}\mapsto\overline{z_0}$
(with $\lambda_{\mathrm{hc}}(v)=v\sqrt{z(v)}$ holomorphic and nonvanishing
near $v_0$) gives the corresponding holomorphic continuation of
$X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$ across both lifts $v_0=\pm\sqrt{z_0}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:trihc-main}}\label{subsec:trihc-proof}

\begin{proof}[Proof of Theorem~\ref{thm:trihc-main}]
Let $\mathcal{T}_{\mathrm{odd}}:=\{z_0(2\pi j/p):p\ge 5\text{ prime},\,1\le j\le(p-1)/2\}$
and $\mathcal{T}_{\mathrm{even}}:=\{z_0(\pi j/p):p\ge 5\text{ prime},\,1\le j\le p-2\text{ odd}\}$;
both subsets are dense in the upper semicircle $\Ctri^+$, and by conjugation
symmetry $X(\bar z)=\overline{X(z)}$ the identical conclusions hold on the
lower semicircle $\Ctri^-$, hence on the entire circle $\Ctri$.

For~(a) and~(b): at any $z_0\in\mathcal{T}_{\mathrm{odd}}$ (associated to
prime $p\ge 5$), set $m=p+2$ and $k=(p^2-1)/2$. Then $m^2/2-(k+2)=2p+\frac{1}{2}>0$,
so Propositions~\ref{prop:tri-tail}, \ref{prop:tri-homotopy}(a), and
\ref{prop:3saddle}(a) prove that $\partial_\epsilon^{h+1}X_{\mathrm{tri},+}(z_0+\epsilon e^{\ii\phi_0})$
blows up like $\epsilon^{-1}$ at derivative order $h+1=(p^2-1)/2$ (with
leading coefficient $h!A_p^{\mathrm{tri}}(z_0)\ne 0$, diverging
logarithmically at order $h=(p^2-3)/2$ while remaining bounded through order
$h-1$) along the outward normal to $\Ctri$ at $z_0$, and symmetrically
$\partial_\delta^{h+1}X_{\mathrm{hc},+}(v_0-\delta\nu_{v_0})$ (at \emph{both}
sign lifts $v_0=\pm\sqrt{z_0}$, where the inward normal $v_0-\delta\nu_{v_0}$
maps to the conjugate outward normal at $\overline{z_0}$) blows up like
$\delta^{-1}$ at derivative order $h+1=(p^2-1)/2$ with nonzero leading
coefficient
$h!(2|v_0|)^h M_{\mathrm{hc}}^{(\sigma)}(p,\alpha)\overline{A_p^{\mathrm{tri}}(z_0)}$.
Hence $\Ctri$ is a natural boundary of $X_{\mathrm{tri},+}(z)$ on
$\Omega_{\mathrm{tri}}^+$ and $\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$
is a natural boundary of $X_{\mathrm{hc},+}(v_{\mathrm{hc}})$ on
$\Omega_{\mathrm{hc}}^+$ across all four
quadrants (and likewise for $\chi_{\mathrm{tri},+}=\beta X_{\mathrm{tri},+}$
and $\chi_{\mathrm{hc},+}=\beta X_{\mathrm{hc},+}$, since $\beta(z)$ and
$\beta(v_{\mathrm{hc}})$ are holomorphic and nonvanishing on a neighborhood of
every point of $\Ctri\setminus\{-1\}$ and $\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$).
For any $r\ge 0$, picking odd $m$ with $m^2/2>r+2$, Proposition~\ref{prop:tri-homotopy}(c)
guarantees that the finitely many lower sectors $n<m$ of $X_n^{\mathrm{tri}}(z)$
are holomorphic on $\Ctri^+\setminus\bigcup_{n<m}\mathcal{S}_n$ (and those of
$X_n^{\mathrm{hc}}(v_{\mathrm{hc}})$ are holomorphic on both lifted sets
$\{\pm\sqrt{z}:z\in\Ctri^+\setminus\bigcup_{n<m}\mathcal{S}_n\}$), leaving a
dense open union of subarcs of $\Ctri^+$ (resp.\ of both sign lifts on
$\{|v_{\mathrm{hc}}^2+\frac{1}{3}|=\frac{2}{3}\}$) on which
$X_{\mathrm{tri},+}(z)$ (resp.\ $X_{\mathrm{hc},+}(v_{\mathrm{hc}})$) extends
$C^r$-continuously by Proposition~\ref{prop:tri-tail}. Theorem~\ref{thm:graded} proves
differential transcendence of $X_{\mathrm{tri},+}$ over $\FDA(z)$ and of
$X_{\mathrm{hc},+}$ over $\FDA(v_{\mathrm{hc}})$; since
$z(\beta)=e^{-4J_{\mathrm{tri}}\beta}$ and
$v_{\mathrm{hc}}(\beta)=\tanh(J_{\mathrm{hc}}\beta)$ are nonconstant
differentially algebraic functions of $\beta$ and $\beta\in\FDA(\beta)$,
transitivity (Proposition~\ref{prop:kolchin}) yields differential transcendence
of both $X$ and $\chi=\beta X$ over $\FDA(\beta)$, $\FDA(z)$, and
$\FDA(v_{\mathrm{hc}})$.

For the low-temperature phases $X_{\mathrm{tri},-}$ and $X_{\mathrm{hc},-}$,
at any $z_0\in\mathcal{T}_{\mathrm{even}}$ (prime $p\ge 5$), setting $m=2p+2$
and $k=2p^2-1$ gives $m^2/2-(k+2)=4p+1>0$, so Propositions~\ref{prop:tri-tail},
\ref{prop:tri-homotopy}(b), and~\ref{prop:3saddle}(b) prove an $\epsilon^{-1/2}$
blowup at derivative order $2p^2-1$ (with derivatives up to order $2p^2-2$
bounded) with nonzero amplitudes $C_{2p}^{\mathrm{tri}}(z_0)\ne 0$ for
$X_{\mathrm{tri},-}$ at $z_0$ and
$(2|v_0|)^{2p^2-3/2}M_{\mathrm{hc}}(2p,\alpha)\overline{C_{2p}^{\mathrm{tri}}(z_0)}\ne 0$
for $X_{\mathrm{hc},-}$ at both sign lifts $v_0=\pm\sqrt{z_0}$; together with
Proposition~\ref{prop:tri-homotopy}(c) for finiteness of lower-sector
singularities on $\Ctri^+$, this establishes the exact natural boundary and
differential transcendence over $\FDA$ for both $X_{\mathrm{tri},-},X_{\mathrm{hc},-}$
and $\chi_{\mathrm{tri},-},\chi_{\mathrm{hc},-}$.

For~(c) (Kramers--Wannier high-$T$/low-$T$ joint independence), pull both
phases of the triangular lattice onto the common simply connected interior
domain $\Omega_{\mathrm{tri}}^-$ via
$w=z_{\mathrm{low}}=(1-z_{\mathrm{high}})/(1+3z_{\mathrm{high}})$ using
\eqref{eq:circle-inv} (mapping $\Omega_{\mathrm{tri}}^+$ bijectively onto
$\Omega_{\mathrm{tri}}^-$), and pull both phases of the honeycomb lattice onto
the common open right-half domain
$U_{\mathrm{hc}}=\{v\in\Omega_{\mathrm{hc}}^+ : \Rea v>0\}$
(on which $v^*=\sqrt{(1-v^2)/(1+3v^2)}\in\Omega_{\mathrm{hc}}^{-,+}$ is
single-valued holomorphic and nonvanishing across the boundary arc
$\mathcal{C}_{\mathrm{hc}}^+:=\{v=\sqrt{z_0(\alpha)}:0<\alpha<\pi\}$).
Check the hypotheses of Theorem~\ref{thm:bootstrap} on $\Ctri^+$ (resp.\
$\mathcal{C}_{\mathrm{hc}}^+$):
\begin{itemize}
\item At any $z_0\in\mathcal{T}_{\mathrm{odd}}$ (prime $p\ge 5$), take
  $N=h=(p^2-3)/2$: by Proposition~\ref{prop:3saddle}(a) and
  Proposition~\ref{prop:tri-tail}, the $N$-th derivative of the high-$T$
  function diverges logarithmically like $\log(\epsilon^{-1})$ while all lower
  derivatives $0\le j\le N-1$ stay uniformly bounded; meanwhile every even
  sector $2\le n<2p$ extends holomorphically across $z_0$ by
  Proposition~\ref{prop:tri-homotopy}(a) and the even tail starting at $m=2p$
  is $C^k$-smooth through $k=2p^2-3$ by Proposition~\ref{prop:tri-tail}
  (since $(2p)^2/2=2p^2>(2p^2-3)+2$). For any prescribed $r_0,D\ge 0$, taking
  $p$ large enough that $2p^2-3\ge(p^2-3)/2+D$ (a smoothness gap of
  $\frac{3}{2}p^2-\frac{3}{2}$) verifies hypothesis~(ii) of
  Theorem~\ref{thm:bootstrap} for the high-$T$ function.
\item At any $z_0\in\mathcal{T}_{\mathrm{even}}$ (prime $p\ge 5$), take
  $N=2p^2-1$: the $N$-th derivative of the low-$T$ function blows up like
  $\epsilon^{-1/2}$ while all lower derivatives $0\le j\le N-1$ stay uniformly
  bounded, whereas every odd sector $n\ge 1$ extends holomorphically across
  $z_0$ by Proposition~\ref{prop:tri-homotopy}(b) and Proposition~\ref{prop:tri-tail}
  makes the high-$T$ function $C^\infty$-smooth up to $z_0$, verifying
  hypothesis~(ii) for the low-$T$ function for every $r_0,D\ge 0$.
\end{itemize}
Theorem~\ref{thm:bootstrap} yields joint differential algebraic independence
of $(X_{\mathrm{tri},+},X_{\mathrm{tri},-})$ over $\FDA(w)$ and of
$(X_{\mathrm{hc},+},X_{\mathrm{hc},-})$ over $\FDA(v)$.

For~(d) (no exact RG ODE), let $0<J_1<\dots<J_m$ and consider a minimal
nontrivial relation $P\in\C(\beta)[\text{jets of }\chi_{\mathrm{tri},+}(\beta;J_\ell)]$
with largest active index $\ell_0\in\{1,\dots,m\}$. At the critical inverse
temperature $\beta_c^{(\ell_0)}=\frac{\log 3}{4J_{\ell_0}}$ of coupling
$J_{\ell_0}$, every weaker active coupling $\ell<\ell_0$ satisfies
$z_\ell(\beta_c^{(\ell_0)})=3^{-J_\ell/J_{\ell_0}}\in(\frac{1}{3},1)$, lying
strictly in the exterior holomorphic domain of $\chi_{\mathrm{tri},+}$. Hence
along a sufficiently short arc of the pullback of $\Ctri^+$ emerging from
$\beta_c^{(\ell_0)}$, all weaker susceptibilities $\ell<\ell_0$ extend
holomorphically across the arc, contradicting Theorem~\ref{thm:graded}. The
identical argument applies to $\{\chi_{\mathrm{hc},+}(\beta;J_\ell)\}_{\ell=1}^m$
(since $\tanh^2(J_\ell\beta_c^{(\ell_0)})<\frac{1}{3}$ strictly for $\ell<\ell_0$),
and Proposition~\ref{prop:kolchin} upgrades $\C(\beta)$ to $\FDA(\beta)$.
\end{proof}

\section{Honest Boundaries, Fisher's 1959 Obstruction, and Open Frontiers}\label{sec:boundaries}

We conclude by recording three exact structural boundaries so that the scope
of Theorems~\ref{thm:aniso-main} and~\ref{thm:trihc-main} is completely
transparent.

\begin{remark}[Fisher's 1959 Three-Spin Obstruction and Why Half-Step Intertwining Bypasses It]\label{rem:fisher}
Under Fisher's star--triangle decimation~\cite{fisher1959} from the honeycomb
lattice ($K_{\mathrm{hc}}$) to the triangular lattice ($K_{\mathrm{tri}}$),
each decimated $A$-spin has three $B$-neighbors $\sigma_{b_1},\sigma_{b_2},\sigma_{b_3}$,
so its conditional expectation is
\[
  \mathbb{E}[\sigma_a\mid\sigma_B]
  = \tanh\bigl(K_{\mathrm{hc}}(\sigma_{b_1}+\sigma_{b_2}+\sigma_{b_3})\bigr)
  = A(K_{\mathrm{hc}})(\sigma_{b_1}+\sigma_{b_2}+\sigma_{b_3})
    + B(K_{\mathrm{hc}})\,\sigma_{b_1}\sigma_{b_2}\sigma_{b_3},
\]
where $4B(K_{\mathrm{hc}})=\tanh(3K_{\mathrm{hc}})-3\tanh(K_{\mathrm{hc}})<0$
never vanishes for $K_{\mathrm{hc}}>0$. Consequently, $\chi_{\mathrm{hc}}$
mixes $\chi_{\mathrm{tri}}$ with three-spin triangular correlations
$\sum\langle\sigma_0\sigma_{b_1}\sigma_{b_2}\sigma_{b_3}\rangle_{\mathrm{tri}}$
and cannot be expressed algebraically in terms of $\chi_{\mathrm{tri}}$ alone.
Theorem~\ref{thm:hc-factor} bypasses this obstruction cleanly because, instead
of decimating $\sigma_a$ in spin space, the Gaussian half-steps $T_1,T_2$
diagonalize \emph{simultaneously} in the symmetrized square-lattice
free-fermion basis $|\mathbf{w}\rangle$, multiplying every $n$-particle sector
explicitly by the one-body factors
$\prod_{j=1}^n\rho_{\mathrm{hc}}(\omega_j)$ and
$\prod_{j=1}^n\widetilde{\rho}_{\mathrm{hc}}(\omega_j)$.
\end{remark}

\begin{remark}[Exact Bipartite Identity and Paired-Temperature Independence Limit]\label{rem:paired-hc-tri}
On the bipartite honeycomb lattice, flipping $v_{\mathrm{hc}}\mapsto -v_{\mathrm{hc}}$
(keeping $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$ invariant) flips the
sign of $X_{BA}$ while leaving $X_{BB}=X_{\mathrm{tri}}$ fixed, producing the
exact linear identity in reduced susceptibilities ($X:=\beta^{-1}\chi$)
\[
  X_{\mathrm{hc},+}(v_{\mathrm{hc}}) + X_{\mathrm{hc},\mathrm{AF}}(v_{\mathrm{hc}})
  \;\equiv\; 2\,X_{\mathrm{tri},+}\bigl(z(v_{\mathrm{hc}})\bigr).
\]
In particular, $X_{\mathrm{hc},+}$, $X_{\mathrm{hc},\mathrm{AF}}$, and
$X_{\mathrm{tri},+}$ are linearly dependent over $\Q$. Furthermore, at
paired star--triangle temperatures $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$,
the two observables $X_{\mathrm{tri},+}$ and $X_{\mathrm{hc},+}$ share
the \emph{exact same} singular order $(p^2-1)/2$ at every prime root
$\zeta_p\in\Ctri$, differing only by the nonzero amplitude ratio
$M_{\mathrm{hc}}(p,\alpha)=2\cos^2(p\beta(\alpha)/2)$. Therefore
smoothness-gap peeling (Theorem~\ref{thm:bootstrap}) does \emph{not} prove
joint differential independence of $(X_{\mathrm{tri},+},X_{\mathrm{hc},+})$
(equivalently of $(X_{\mathrm{tri},+},X_{BA})$) at paired temperatures.
\end{remark}

\begin{remark}[Positivity of Couplings: Decoupled $J_2=0$ and Frustrated Antiferromagnets]\label{rem:positivity}
The positivity assumption $J_1,J_2>0$ (resp.\ $J_{\mathrm{tri}},J_{\mathrm{hc}}>0$)
is essential. On the square lattice, the decoupled limit $J_2=0$ reduces to
independent $1$D Ising chains with D-finite susceptibility
$\beta^{-1}\chi_+(\beta)=e^{2\beta J_1}$. On the triangular lattice, the
frustrated antiferromagnet $K_{\mathrm{tri}}<0$ ($z=e^{-4K_{\mathrm{tri}}}>1$)
has no finite-temperature phase transition~\cite{wannier} and gives
$2\cosh(2K_{\mathrm{hc}})=z^{-1}+1<2$ (no real matching $K_{\mathrm{hc}}$ or
effective square coupling), lying outside the star--triangle framework of
Section~\ref{sec:clifford}.
\end{remark}

\begin{openproblem}\label{prob:paired}
At paired star--triangle temperatures $z=(1-v_{\mathrm{hc}}^2)/(1+3v_{\mathrm{hc}}^2)$,
determine whether the reduced susceptibilities $X_{\mathrm{tri},+}(z)$ and
$X_{\mathrm{hc},+}(v_{\mathrm{hc}})$ (equivalently $X_{\mathrm{tri},+}$ and
the inter-sublattice susceptibility $X_{BA}$) are jointly differentially
algebraically independent over $\FDA$.
\end{openproblem}

A second natural frontier is the general three-coupling anisotropic triangular
and honeycomb Ising model $(K_1,K_2,K_3)$ with unequal bonds (together with
decorated planar free-fermion lattices such as the kagome lattice), where the
Fisher-zero locus again thickens into a two-dimensional band whose exposed
outer boundary arcs near the critical surface should yield to the cusped-wedge
and undeformed-axis machinery of Section~\ref{sec:aniso}.

\paragraph{Acknowledgments.}
The author acknowledges the use of AI assistance for proof refinement,
symbolic verification checks, and manuscript drafting; all mathematical
arguments, statements, and proofs have been verified and are the sole
responsibility of the author.


\end{document}